%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newpxtext}                 
\usepackage{newpxmath}                 
\usepackage[scaled=0.90]{FiraSans}     

\usepackage[letterspace=80]{microtype}

\usepackage[letterpaper,left=1.15in,right=1.15in,top=1.1in,bottom=1.15in,headsep=0.32in,footskip=0.45in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{1A1F2B}
\definecolor{navy}{HTML}{1F3A63}         
\definecolor{refcool}{HTML}{2C5AA0}      
\definecolor{citewarm}{HTML}{B5403B}     
\definecolor{muted}{HTML}{6B6A66}        
\definecolor{rulegray}{HTML}{D3D6DC}
\definecolor{thmback}{HTML}{F2F6FC}
\definecolor{lemback}{HTML}{F5F6F8}
\definecolor{lembar}{HTML}{6B7A90}
\definecolor{absback}{HTML}{F7F8FA}

\usepackage{graphicx,booktabs,array,tabularx,multicol}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=0pt,topsep=3pt,partopsep=0pt}
\usepackage[font=small,labelfont={sf,bf,color=navy},labelsep=period,skip=6pt]{caption}
\usepackage[numbers,square,sort&compress]{natbib}

\usepackage[most]{tcolorbox}
\usepackage{titlesec,titletoc}
\usepackage{fancyhdr}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta,calc,fit,backgrounds}

\titleformat{\section}{\sffamily\Large\bfseries\color{navy}}{\textcolor{refcool}{\thesection}}{0.7em}{}
\titlespacing*{\section}{0pt}{3.2ex plus 1ex minus .2ex}{1.5ex plus .2ex}
\titleformat{\subsection}{\sffamily\large\bfseries\color{navy}}{\textcolor{refcool}{\thesubsection}}{0.6em}{}
\titlespacing*{\subsection}{0pt}{2.4ex plus .8ex minus .2ex}{1.0ex plus .2ex}
\titleformat{\subsubsection}{\sffamily\normalsize\bfseries\color{navy}}{\textcolor{refcool}{\thesubsubsection}}{0.5em}{}
\titleformat{\paragraph}[runin]{\sffamily\bfseries\color{navy}}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{1.4ex plus .5ex minus .2ex}{0.55em}

\titlecontents{section}[2.0em]{\addvspace{0.6pt}\sffamily\fontsize{8.4}{10.2}\selectfont}
  {\contentslabel[\textcolor{refcool}{\bfseries\thecontentslabel}]{2.0em}}{\hspace*{-2.0em}}
  {\titlerule*[0.6pc]{\textcolor{rulegray}{.}}\contentspage}

\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\sffamily\footnotesize\color{muted}\thepage}}

\newtheoremstyle{boxed}{0pt}{0pt}{\itshape}{}{\sffamily\bfseries\color{navy}}{.}{0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ \textmd{(#3)}}}
\newtheoremstyle{boxedrm}{0pt}{0pt}{\normalfont}{}{\sffamily\bfseries\color{navy}}{.}{0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ \textmd{(#3)}}}
\theoremstyle{boxed}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{fact}[theorem]{Fact}

\theoremstyle{boxedrm}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}

\newtheorem{problem}[theorem]{Problem}

\tcbset{thmbox/.style={enhanced,breakable,frame hidden,sharp corners,boxrule=0pt,
  left=8pt,right=8pt,top=5pt,bottom=5pt,before skip=9pt,after skip=9pt}}
\tcbset{coolbox/.style={thmbox,colback=thmback,borderline west={2.4pt}{0pt}{refcool}}}
\tcbset{slatebox/.style={thmbox,colback=lemback,borderline west={2.4pt}{0pt}{lembar}}}
\tcbset{warmbox/.style={thmbox,colback=white,borderline west={2.4pt}{0pt}{citewarm}}}
\tcbset{linebox/.style={blanker,breakable,left=8pt,before skip=7pt,after skip=7pt,borderline west={1pt}{0pt}{rulegray}}}
\tcolorboxenvironment{theorem}{coolbox}
\tcolorboxenvironment{proposition}{coolbox}
\tcolorboxenvironment{corollary}{coolbox}
\tcolorboxenvironment{conjecture}{coolbox}
\tcolorboxenvironment{lemma}{slatebox}
\tcolorboxenvironment{claim}{slatebox}
\tcolorboxenvironment{fact}{slatebox}
\tcolorboxenvironment{observation}{slatebox}
\tcolorboxenvironment{definition}{warmbox}
\tcolorboxenvironment{assumption}{warmbox}
\tcolorboxenvironment{remark}{linebox}
\tcolorboxenvironment{example}{linebox}
\tcolorboxenvironment{problem}{linebox}
\tcolorboxenvironment{question}{linebox}

\makeatletter
\renewenvironment{proof}[1][\proofname]{\par\pushQED{\qed}\normalfont\topsep6\p@\@plus6\p@\relax
  \trivlist\item[\hskip\labelsep{\sffamily\bfseries\color{navy}#1.}]\ignorespaces}{\popQED\endtrivlist\@endpefalse}
\makeatother

\makeatletter
\newcommand{\RCA}{\mathsf{RCA}_0}
\newcommand{\WKL}{\mathsf{WKL}_0}
\newcommand{\ACA}{\mathsf{ACA}_0}
\newcommand{\ATR}{\mathsf{ATR}_0}
\newcommand{\PiCA}{\Pi^1_1\text{-}\mathsf{CA}_0}

\newcommand{\FAN}{\mathsf{FAN}}

\newcommand{\lev}{\leq_{\mathrm{W}}}
\newcommand{\slev}{\leq_{\mathrm{sW}}}
\newcommand{\eqv}{\equiv_{\mathrm{W}}}
\newcommand{\seqv}{\equiv_{\mathrm{sW}}}
\newcommand{\pr}[1]{\mathsf{#1}}
\newcommand{\LPO}{\pr{LPO}}
\newcommand{\LLPO}{\pr{LLPO}}
\newcommand{\lm}{\pr{lim}}
\newcommand{\WKLp}{\pr{WKL}}
\newcommand{\IVT}{\pr{IVT}}
\newcommand{\MCT}{\pr{MCT}}
\newcommand{\CC}{\pr{CC}}
\newcommand{\XC}{\pr{XC}}
\newcommand{\Cch}{\pr{C}}
\newcommand{\CMin}{\pr{CMin}}
\newcommand{\GDL}{\pr{GDLim}}
\newcommand{\BFT}{\pr{BFT}}
\newcommand{\KKT}{\pr{KKT}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Hil}{\mathcal{H}}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\argmin}{\operatorname*{argmin}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\diam}{\operatorname{diam}}

\newcommand{\eps}{\varepsilon}
\newcommand{\iter}[2]{#1^{(#2)}}
\newcommand{\defeq}{\mathrel{:=}}

\newcommand{\PLS}{\mathsf{PLS}}
\newcommand{\PPAD}{\mathsf{PPAD}}
\newcommand{\CLS}{\mathsf{CLS}}
\newcommand{\TFNP}{\mathsf{TFNP}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PPA}{\mathsf{PPA}}
\newcommand{\PPADS}{\mathsf{PPADS}}
\makeatother

\usepackage[colorlinks=true,linkcolor=refcool,citecolor=citewarm,urlcolor=refcool,
  pdftitle={The Logical Anatomy of Optimization},pdfauthor={Xiaoyu Li},pdfsubject={Reverse Mathematics, Proof Mining, and the Price of Convergence},pdfkeywords={reverse mathematics, Weihrauch complexity, proof mining, convex optimization, gradient descent, metastability, duality, bounded arithmetic}]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\crefname{appendix}{Appendix}{Appendices}
\crefname{problem}{Open Problem}{Open Problems}
\crefname{fact}{Fact}{Facts}

\begin{document}
\thispagestyle{first}

\noindent{\color{refcool}\rule{\linewidth}{2.2pt}}\par\vspace{7pt}
\noindent{\sffamily\footnotesize\color{muted}\lsstyle PREPRINT\quad\textbullet\quad October 2026}\par\vspace{8pt}
\noindent{\sffamily\bfseries\fontsize{23}{28}\selectfont\color{navy}The Logical Anatomy of Optimization\par}\vspace{7pt}
\noindent{\sffamily\large\color{citewarm}Reverse Mathematics, Proof Mining, and the Price of Convergence\par}\vspace{12pt}
\noindent\begin{tabular*}{\linewidth}{@{}l@{}}
{\sffamily\bfseries\color{ink}Xiaoyu Li} \\[1pt]
{\small University of New South Wales} \\[1pt]
{\sffamily\footnotesize\href{mailto:xiaoyulics@gmail.com}{\color{muted}xiaoyulics@gmail.com}}
\end{tabular*}

\vspace{10pt}

\begin{tcolorbox}[enhanced,colback=absback,frame hidden,sharp corners,boxrule=0pt,
  borderline west={3pt}{0pt}{refcool},left=11pt,right=11pt,top=7pt,bottom=7pt]
{\sffamily\bfseries\footnotesize\color{navy}\lsstyle ABSTRACT}\par\vspace{3pt}
\small Optimization theory proves three kinds of theorems: that optimal points exist, that algorithms converge to them,
and that optimality can be certified by duality. We measure how much mathematics each kind needs, using reverse
mathematics, Weihrauch complexity and proof mining, and assemble the answers, old and new, into one map stated in
the language of optimization. Compactness makes existence cost weak K\H{o}nig's lemma, but convexity (and, format by
format, tameness) makes it cheap: we show that $\RCA$ proves that convex functions on $[0,1]$ attain their minima
(and on $[0,1]^n$, for each fixed $n$, given a modulus of uniform continuity), and that $\RCA$ proves linear
programming duality and the minimax theorem for real data of every size. Convergence costs more: it follows from
results of Kohlenbach and Neumann that convergence of gradient descent for convex smooth functions on $\R$ is
equivalent to $\ACA$. We explain this by a selection principle: what costs is the particular minimizer the algorithm
selects, and uniqueness or an error bound removes the cost. Below convergence lies finitary information. Gradient
descent in $\R^d$ has at most $2C_dD/\eps$ fluctuations of size $\eps$, with $C_d$ depending only on $d$, which yields
rates of metastability; no such bound is dimension-free, by the span-restriction argument behind performance
estimation; and the limits of gradient descent on computable instances have d.c.e.\ coordinates, a proper subclass of
the limit-computable reals. The map also covers Ekeland's variational principle (up to $\PiCA$), separation theorems,
K\H{o}nig duality ($\ATR$), proof-mined rates for fixed-point iterations, and the feasible world, where local search
captures the $\NP$ search problems provably total in $T^1_2$ and approximate stationary points of smooth functions are
complete for $\CLS=\PPAD\cap\PLS$. We close with five principles and open problems.\par
\vspace{4pt}{\sffamily\footnotesize\color{navy}\textbf{Keywords:}}\ {\footnotesize reverse mathematics, Weihrauch complexity, proof mining, convex optimization, gradient descent, metastability, duality, bounded arithmetic}
\end{tcolorbox}

\vspace{2pt}
\begin{tcolorbox}[enhanced,colback=white,colframe=rulegray,boxrule=0.5pt,arc=2pt,left=10pt,right=10pt,top=5pt,bottom=4pt]
{\sffamily\bfseries\footnotesize\color{navy}\lsstyle CONTENTS}\par
\setlength{\multicolsep}{4pt plus 1pt minus 1pt}\begin{multicols}{2}
{\hypersetup{linkcolor=ink}\makeatletter\@starttoc{toc}\makeatother}
\end{multicols}
\end{tcolorbox}
\suppressfloats[t]
\clearpage

\input{intro}
\input{prelim}
\input{existence}
\input{convergence}

\input{proofmining}
\input{duality}
\input{feasible}
\input{synthesis}


\clearpage
\appendix
\crefalias{section}{appendix}\crefalias{subsection}{subappendix}\crefalias{subsubsection}{subsubappendix}
\addtocontents{toc}{\protect\addvspace{5pt}\protect\noindent{\protect\sffamily\protect\small\protect\bfseries\protect\color{muted}Appendix}\protect\par}
\noindent{\color{refcool}\rule{\linewidth}{1.6pt}}\par\vspace{8pt}
\noindent{\sffamily\bfseries\LARGE\color{navy}Appendix}\par\vspace{3pt}
\noindent{\sffamily\small\color{muted}The Logical Anatomy of Optimization}\par\vspace{6pt}
\noindent{\color{rulegray}\rule{\linewidth}{0.5pt}}\par\vspace{4pt}
\suppressfloats[t]
\input{appendix}
\input{appendix_lp}

\end{document}

%% file: intro.tex
\section{Introduction}\label{sec:intro}

Optimization theory proves three kinds of theorems. \emph{Existence} theorems say that an optimal point exists:
a continuous function on a compact set attains its minimum; a coercive lower semicontinuous convex functional on
a Hilbert space has a minimizer. \emph{Convergence} theorems say that an algorithm reaches one: gradient descent,
the proximal point method, the Krasnosel'ski\u{\i}--Mann and Halpern iterations. \emph{Certification} theorems
say that optimality can be verified: Lagrange and Fenchel duality, separating hyperplanes, the minimax theorem,
K\H{o}nig's theorem and max-flow/min-cut. Optimizers know that these three kinds of statements behave differently.
Existence is cheap to state and often cheap to prove; convergence comes with rates for some quantities and not for
others; certificates are finite objects in finite dimensions and delicate ones in infinite dimensions.

This paper makes the difference precise, using three rulers from mathematical logic:
\begin{itemize}[nosep]
  \item \emph{reverse mathematics} \cite{Simpson2009SOSOA,Hirschfeldt2014,DzhafarovMummert2022}, which measures the
  set-existence axioms a theorem needs;
  \item \emph{Weihrauch complexity} \cite{BrattkaGherardiPauly2021}, which measures how hard it is to compute a
  witness uniformly in the data;
  \item \emph{proof mining} \cite{Kohlenbach2008APT}, which extracts the quantitative content (rates, bounds,
  metastability) that a proof implicitly carries.
\end{itemize}
Each ruler has been applied to optimization before, often deeply. The extreme value theorem is the textbook
example of a statement equivalent to weak K\H{o}nig's lemma. Proof mining began partly in Chebyshev approximation
\cite{Kohlenbach1993Chebycheff} and has produced explicit rates for Krasnosel'ski\u{\i}--Mann, Halpern, proximal
point and other Fej\'er-type methods of convex optimization \cite{Kohlenbach2019ICM}. Neumann classified fixed-point problems for nonexpansive maps in the Weihrauch
lattice \cite{Neumann2015LMCS}, Kohlenbach calibrated moduli of regularity in reverse mathematics
\cite{Kohlenbach2019Moduli}, Fern\'andez-Duque, Shafer and Yokoyama calibrated Ekeland's variational principle
\cite{FernandezDuqueShaferYokoyama2020}, and bounded arithmetic characterized local search \cite{BK94}. But these
results are scattered over several literatures that rarely cite each other, and they are stated in languages
that optimizers do not use. What has been missing is a single map on which the three kinds of theorems can be
compared, in the language of optimization, together with an explanation of the patterns on the map. This paper
provides both, and proves new results where the map had holes.

\input{fig_map}

\paragraph{The map.}
\Cref{fig:map} places the main principles of optimization in the hierarchy of subsystems of second-order
arithmetic. Three patterns stand out, and each is the subject of a part of the paper.

\begin{enumerate}[leftmargin=1.5em]
\item \emph{Convexity and tameness collapse existence} (\cref{sec:existence}). A continuous function on $[0,1]$
attains its maximum; this is equivalent to $\WKL$, and there are computable functions with no computable maximizer.
A \emph{convex} function on $[0,1]$ attains its minimum provably in $\RCA$, and so does a convex function on
$[0,1]^n$ that comes with a modulus of uniform continuity (\cref{thm:convex-rca}); every computable convex function
has a computable minimizer, and convex minimization is Weihrauch equivalent to convex choice
(\cref{prop:cmin-weihrauch}). Existence of optima for polynomial problems of fixed format is provable in $\RCA$ by
Tarski transfer (\cref{prop:tarski}). At the other end, Ekeland's variational principle, the engine of modern
variational analysis, is equivalent to $\PiCA$ in its general forms (\cref{fact:beyond}).
\item \emph{Convergence costs a jump, because convergence selects} (\cref{sec:convergence}). Already in dimension
one, convergence of gradient descent for convex $L$-smooth functions is equivalent to $\ACA$, the strength of the
monotone convergence theorem (\cref{thm:A}, implicit in work of Kohlenbach and Neumann). The reason is not that
minimizers are hard to find, but that the algorithm commits to a particular one, in dimension one the projection of
its starting point onto the solution set, and this selection is as hard as the halting problem; anchored methods make
the same choice in every dimension (\cref{thm:D}). Uniqueness and
error bounds remove the cost (\cref{thm:B}). Between rates and convergence, the iterates of gradient descent carry a
dimension-dependent but otherwise uniform bound on fluctuations (\cref{thm:E}), and in dimension at least two the
coordinates of their limits on computable instances are exactly the d.c.e.\ reals (\cref{thm:F}).
\item \emph{Duality climbs the hierarchy with the infinitary content of the certificate} (\cref{sec:duality}).
Finite linear programming duality is provable in $\RCA$ (\cref{thm:lp-rca}); separation and Hahn--Banach are
equivalent to $\WKL$, and strict separation from a separably closed set to $\ACA$; K\H{o}nig's duality theorem for
countable bipartite graphs is equivalent to $\ATR$, and the extended forms of K\H{o}nig's and Menger's theorems reach
$\PiCA$.
\end{enumerate}

Two further parts complete the picture. \Cref{sec:proofmining} is a guide to proof mining in optimization and
explains, through Kohlenbach's metatheorems, why dimension-free complexity bounds are so common in convex
optimization: they are what proofs that never use compactness of the ambient space must produce.
\Cref{sec:feasible} turns to the finite world, where bounded arithmetic plays the role of second-order arithmetic:
the $\NP$ search problems provably total in $T^1_2$ are exactly those reducible to local search problems
\cite{BK94}, finding approximate stationary points of smooth functions (equivalently, approximate fixed points of
gradient descent) is complete for $\CLS=\PPAD\cap\PLS$ \cite{FGHS21}, and cutting planes, branch-and-cut and
sum-of-squares are proof systems.

\paragraph{What is new.}
The paper is partly a survey and partly a research article. The survey part restates known calibrations in the
language of optimization, with precise references; in particular \cref{thm:A,thm:D,thm:B} are known in substance from
the work of Kohlenbach, L\'opez-Acedo, Nicolae and Neumann. \Cref{tab:new} lists the results that we prove, with the
nearest prior result for each, as far as we could determine it. The two that we regard as genuinely new theorems are
\cref{thm:convex-rca}(a) and \cref{thm:lp-rca}; the others are observations or corollaries whose interest lies in the
connections they make.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.3\linewidth}@{}}
\toprule
Result & Nearest prior work & What is added \\
\midrule
\Cref{thm:convex-rca}(a): $\RCA$ proves that convex functions on $[0,1]$ attain their minima &
informal remark of Friedman \cite{Friedman2009FOMConstructiveAnalysis}; $\IVT$ and the mean value theorem in $\RCA$
\cite{Simpson2009SOSOA,HardinVelleman2001MVT} & a proof, without any modulus hypothesis \\
\Cref{thm:convex-rca}(b): the same on $[0,1]^n$, given a modulus & computable points of convex sets
\cite{LeRouxZiegler2008} & reduction to dimension one; the modulus is the remaining gap (\cref{prob:uniform-n}) \\
\Cref{thm:lp-rca}: LP duality and minimax in $\RCA$, all sizes & Farkas $\Leftrightarrow\LPO$ in BISH
\cite{BergerSvindland2022Farkas}; Weihrauch degree of linear inequalities \cite{Pauly2010Nash} & the sign-pattern
argument; uniform in the size \\
\Cref{prop:tarski}: Tarski transfer & folklore (the reals of $\RCA$ form a real closed field) & optimization
corollaries for fixed formats \\
\Cref{prop:cmin-weihrauch}: $\CMin_n\seqv\XC_n$ & implicit in Neumann's constructions \cite{Neumann2015LMCS} & explicit
statement and a direct proof \\
\Cref{prop:kkt1}: $\KKT_1\seqv\IVT$ & $\BFT_1\seqv\IVT$ \cite{BrattkaLeRouxMillerPauly2019,Neumann2015LMCS} & the
exact KKT problem; \cref{prob:kkt} \\
\Cref{thm:E}: fluctuations and dimension & path-length bounds
\cite{DaniilidisDavidDurandCartagenaLemenant2015,GuptaBalakrishnanRamdas2021,BohmDaniilidis2022Ubiquitous}; norm
non-convergence in $\ell^2$ \cite{BauschkeMatouskovaReich2004Projection} & proof-mining reading; finite-dimensional
lower bound; comparison with generic bounds \\
\Cref{thm:F}: limits of gradient descent & \cite{AmbosSpiesWeihrauchZheng2000WeaklyComputable,
ZhengRettingerBarmpalias2005hMonotonically,Neumann2015LMCS} & the characterization for gradient descent \\
\bottomrule
\end{tabularx}
\caption{Results proved in this paper and their nearest predecessors.}
\label{tab:new}
\end{table}

\paragraph{Five principles.}
The results suggest five principles, which we state informally and revisit in \cref{sec:synthesis}.
\begin{enumerate}[label=\textbf{P\arabic*.},nosep,leftmargin=2.2em]
\item \emph{Convexity and tameness substitute for compactness.} They lower the cost of existence from $\WKL$ to
$\RCA$ (for convex functions: in dimension one, and in each fixed dimension given a modulus of uniform continuity;
for polynomial problems: format by format), in classical reverse mathematics as in Bishop's constructive mathematics.
\item \emph{Selection is the price of convergence.} Gradient descent (in dimension one) and anchored methods (in every
dimension) choose a particular minimizer, the projection of the starting point or anchor, and this choice is
$\lm$-hard even when finding some minimizer is non-uniformly computable.
\item \emph{Uniqueness and regularity are computational resources.} A modulus of uniqueness or regularity is
exactly the datum that turns convergence into a rate.
\item \emph{Bounds on values are cheap, convergence of iterates is not.} The uniform rates for function values and
gradients follow from finitely many inequalities and have $\Pi^0_1$ proofs; convergence of iterates is a $\Pi^0_3$
statement and comes, in general, only with metastability. (This is a heuristic, not a theorem: logical form alone does
not decide whether a bound exists.)
\item \emph{Dimension is the price of compactness.} Bounds extracted from proofs that use compactness of the space
depend on its dimension, and for gradient descent this dependence is unavoidable.
\end{enumerate}

\paragraph{Organization.}
\Cref{sec:prelim} introduces the logical toolkit for optimizers and the convex toolkit for logicians.
\Cref{sec:existence,sec:convergence} treat existence and convergence, \cref{sec:proofmining} proof mining,
\cref{sec:duality} duality, and \cref{sec:feasible} the feasible world. \Cref{sec:synthesis} collects the principles
and open problems. \Cref{app:formal} records formalization details, \cref{app:experiments} the computations behind
\cref{fig:specker}, and \cref{app:lp} the full proof of \cref{thm:lp-rca}.

\paragraph{AI disclosure.}
This paper was written with Claude Opus~5.5 (Anthropic), working as an agent in Claude Code. The author
posed the question of how reverse mathematics bears on optimization. Claude chose the results, proved them, wrote
the text and drew the figures. Separate Claude agents searched the literature, checked the citations against their
sources, attacked the new results and reviewed the paper as referees, and the paper was revised to address their
findings. The constructions behind \cref{fig:specker} and the staircase bound were checked numerically. No part of
this paper is formally verified. The author is responsible for the content.

%% file: fig_map.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  sys/.style={font=\small, anchor=east, inner sep=2pt},
  item/.style={draw=#1!55!black, fill=#1!7, rounded corners=2pt, inner sep=2pt, align=center,
               text width=4.15cm, minimum height=0.74cm,
               execute at begin node={\hyphenpenalty=10000\relax}},
  item/.default=gray,
  new/.style={item=orange, line width=0.8pt},
  bound/.style={item, dashed},
  head/.style={font=\footnotesize\itshape, text=black!70, anchor=south},
  band/.style={fill=black!3, draw=none},
]
\def\yR{0}\def\yW{1.9}\def\yA{3.75}\def\yT{5.6}\def\yP{7.0}
\def\xE{2.75}\def\xC{7.15}\def\xD{11.55}
\fill[band] (0.45,\yR-0.95) rectangle (13.75,\yR+0.95);
\fill[band] (0.45,\yA-0.95) rectangle (13.75,\yA+0.95);
\fill[band] (0.45,\yP-0.5) rectangle (13.75,\yP+0.5);
\node[sys] at (0.4,\yR) {$\RCA$};
\node[sys] at (0.4,\yW) {$\WKL$};
\node[sys] at (0.4,\yA) {$\ACA$};
\node[sys] at (0.4,\yT) {$\ATR$};
\node[sys] at (0.4,\yP) {$\PiCA$};
\node[head] at (\xE,7.55) {existence};
\node[head] at (\xC,7.55) {convergence \& selection};
\node[head] at (\xD,7.55) {duality \& combinatorics};
\node[new]  at (\xE,\yR+0.45) {convex minimization on $[0,1]$;\\ on $[0,1]^n$ given a modulus};
\node[item] at (\xE,\yR-0.45) {IVT; polynomial optimization\\ of fixed format (folklore)};
\node[item] at (\xC,\yR+0.45) {rates for $f(x_k)$ and $\nabla f(x_k)$};
\node[item] at (\xC,\yR-0.45) {rates from moduli of\\ uniqueness or regularity};
\node[new]  at (\xD,\yR+0.45) {LP duality and minimax,\\ all sizes};
\node[item] at (\xD,\yR-0.45) {matroid bases\\ (greedy algorithm)};
\node[item] at (\xE,\yW) {extreme value theorem;\\ Brouwer; Peano};
\node[item] at (\xD,\yW) {Hahn--Banach; separation of\\ open convex sets; Dilworth};
\node[item] at (\xE,\yA+0.45) {Bolzano--Weierstrass; lsc\\ minima; Hilbert projections};
\node[item] at (\xE,\yA-0.45) {existence of moduli\\ of regularity};
\node[item] at (\xC,\yA+0.45) {gradient descent, PPA, KM\\ converge (on $\R$)};
\node[bound] at (\xC,\yA-0.45) {Halpern, Tikhonov: projection\\ selection (implies $\ACA$)};
\node[item] at (\xD,\yA+0.45) {strict separation from a\\ separably closed set ($\R^2$)};
\node[item] at (\xD,\yA-0.45) {Hall (locally finite); shortest\\ paths; minimum spanning trees};
\node[item]  at (\xD,\yT+0.4) {K\H{o}nig duality\\ (countable bipartite graphs)};
\node[bound] at (\xD,\yT-0.4) {Menger: at least $\ATR$,\\ exact strength open};
\node[item] at (\xE,\yT) {Caristi for Borel maps\\ (strictly between $\ATR$ and $\PiCA$)};
\node[item] at (\xE,\yP) {Ekeland's variational principle};
\node[item] at (\xD,\yP) {extended K\H{o}nig and\\ Menger theorems};
\draw[-{Latex[length=1.8mm]}, thick, orange!70!black] (\xE,\yW-0.4) -- (\xE,\yR+0.85)
   node[midway, right, font=\scriptsize\itshape, text=orange!50!black] {convexity, tameness};
\draw[-{Latex[length=1.8mm]}, thick, blue!60!black] (\xC,\yR+0.85) -- (\xC,\yA-0.85)
   node[midway, right, font=\scriptsize\itshape, text=blue!50!black, align=left] {from values\\ to iterates};
\end{tikzpicture}
\caption{The map. Principles of optimization placed at the subsystem of second-order arithmetic to which they are
equivalent over $\RCA$ (in the bottom row: provable in $\RCA$). Solid boxes are equivalences or provability results,
dashed boxes are one-sided bounds, and orange boxes are results proved in this paper (\cref{thm:convex-rca,thm:lp-rca}).
The Weihrauch counterparts of the rows are, roughly: non-uniformly computable problems such as $\IVT$ and $\XC_n$
($\RCA$), closed choice $\Cch_{[0,1]}\seqv\WKLp$ ($\WKL$), and $\lm$ ($\ACA$). Several placements depend on how sets
and functions are coded; see the text for exact statements and sources.}
\label{fig:map}
\end{figure}

%% file: prelim.tex
\section{Two toolkits}\label{sec:prelim}

This section is written for two audiences. \Cref{subsec:rm,subsec:weihrauch,subsec:pm} introduce the logical
tools for readers from optimization; \cref{subsec:convex} fixes the convex-analytic facts used throughout for
readers from logic. Experts can skip either part.

\subsection{Reverse mathematics}\label{subsec:rm}

Reverse mathematics, initiated by Friedman \cite{Friedman1975} and developed by Simpson and many others
\cite{Simpson2009SOSOA,Hirschfeldt2014,DzhafarovMummert2022}, asks which set-existence axioms are needed to prove a
given theorem of ordinary mathematics. The setting is second-order arithmetic: variables range over natural
numbers and over sets of natural numbers, and every structure of interest (a real number, a continuous function,
a separable metric or Banach space, a countable graph) is coded by a set of naturals. Theorems are compared over
a weak base theory, and the remarkable empirical fact is that most theorems are either provable in the base
theory or \emph{equivalent} to one of four stronger systems. These five systems are:

\begin{description}[nosep,leftmargin=1.2em,font=\normalfont\itshape]
\item[$\RCA$] (recursive comprehension): $\Delta^0_1$ comprehension and $\Sigma^0_1$ induction. Its minimal
$\omega$-model consists of the computable sets; it formalizes computable mathematics with classical logic.
\item[$\WKL$] $\RCA$ plus weak K\H{o}nig's lemma: every infinite binary tree has an infinite path. This is the
compactness of Cantor space and of $[0,1]$.
\item[$\ACA$] arithmetical comprehension. Over $\RCA$ it is equivalent to the existence of the range of every
one-to-one function, i.e.\ to the existence of the halting set relative to any set
\cite[Lemma III.1.3]{Simpson2009SOSOA}. Its minimal $\omega$-model consists of the arithmetical sets.
\item[$\ATR$] arithmetical transfinite recursion: arithmetical comprehension iterated along any countable
well-ordering.
\item[$\PiCA$] $\Pi^1_1$ comprehension: the existence of the hyperjump.
\end{description}
Each system proves the previous one, and none proves the next. Real numbers are coded by fast Cauchy sequences
of rationals, and continuous functions between complete separable metric spaces by countable sets of
``neighbourhood conditions'' \cite[II.6]{Simpson2009SOSOA}. Statements of the form $x\le y$ or $f(x)\le c$ about
reals are $\Pi^0_1$, and strict inequalities are $\Sigma^0_1$; this simple fact controls much of what follows.

\subsection{Computable analysis and Weihrauch complexity}\label{subsec:weihrauch}

Reverse mathematics measures the axioms a theorem needs; computable analysis
\cite{Weihrauch2000,BrattkaHertlingWeihrauch2008} measures how hard its existential quantifier is to witness.
A real $x$ is \emph{computable} if a machine can output rational approximations with error $2^{-n}$ on input $n$;
\emph{left-c.e.}\ (resp.\ \emph{right-c.e.}) if it is the supremum (infimum) of a computable sequence of
rationals; \emph{d.c.e.}\ if it is a difference of two left-c.e.\ reals (these are called weakly computable in
\cite{AmbosSpiesWeihrauchZheng2000WeaklyComputable}; we avoid that name, which has other meanings in the Weihrauch
literature); and \emph{limit computable} ($\Delta^0_2$) if it is the limit of a
computable sequence of rationals. The computable reals are exactly those that are both left-c.e.\ and
right-c.e., and
$\{\text{left-c.e.}\}\cup\{\text{right-c.e.}\}\subsetneq\{\text{d.c.e.}\}\subsetneq
\{\text{limit computable}\}$ \cite{AmbosSpiesWeihrauchZheng2000WeaklyComputable}.
A closed set $A\subseteq[0,1]^n$ is \emph{co-c.e.}\ if its complement is the union of a computable sequence of
rational open boxes; this is the information about $A$ that is available when $A$ is the solution set of a
computable optimization problem.

Weihrauch reducibility \cite{BrattkaGherardiPauly2021} compares computational problems, viewed as multivalued
maps from instances to solutions. A problem $P$ is \emph{Weihrauch reducible} to $Q$, written $P\lev Q$, if
there are computable maps $\Phi,\Psi$ such that for every instance $p$ of $P$, $\Phi(p)$ is an instance of $Q$
and $\Psi(p,q)$ is a solution of $p$ whenever $q$ is a solution of $\Phi(p)$; for \emph{strong} reducibility
$\slev$, $\Psi$ has no access to $p$. The problems used in this paper are the following.
\begin{itemize}[nosep]
  \item $\lm$: given a convergent sequence in Baire space (or in $\R$), output its limit. It is the
  Weihrauch counterpart of $\ACA$ (more precisely, of a single Turing jump).
  \item $\MCT$: given a nondecreasing sequence in $[0,1]$, output its supremum. $\MCT\seqv\lm$
  \cite[Fact 11.26]{BrattkaGherardiMarcone2012}.
  \item $\Cch_X$ (closed choice): given a nonempty co-c.e.\ closed $A\subseteq X$, output a point of $A$.
  $\Cch_{[0,1]}\seqv\WKLp$, and finding a maximizer of a continuous function on $[0,1]$ is strongly equivalent
  to it \cite[Theorems 7.23 and 8.3]{BrattkaGherardiPauly2021}, \cite{Brattka2016Historical}.
  \item $\CC_X$ (connected choice) and $\XC_n$ (convex choice): $\Cch_X$ restricted to connected sets, resp.\ to
  convex subsets of $[0,1]^n$. Since the closed connected and the closed convex subsets of $[0,1]$ are the closed
  intervals, $\XC_1=\CC_{[0,1]}\seqv\IVT$ \cite[Theorem 6.2]{BrattkaGherardi2011BSL},
  \cite[Theorem 7.34]{BrattkaGherardiPauly2021}. The hierarchy $\XC_n$ was studied by Le Roux and Pauly
  \cite{LeRouxPauly2015LMCS} and Kihara and Pauly \cite{KiharaPauly2019TAMC}.
\end{itemize}
A problem is \emph{non-uniformly computable} if every computable instance has a computable solution. $\IVT$ and
all $\XC_n$ have this property; $\WKLp$ and $\lm$ do not.

\subsection{Proof mining}\label{subsec:pm}

Proof mining, in Kohlenbach's formulation \cite{Kohlenbach2008APT,Kohlenbach2019ICM}, extracts explicit
quantitative information from proofs that do not visibly contain it. Its tools are proof interpretations
(G\"odel's functional interpretation, Kreisel's no-counterexample interpretation, and their monotone variants),
and its guarantees are \emph{logical metatheorems} \cite{Kohlenbach2005TAMS,GerhardyKohlenbach2008TAMS}: if
a statement of the form $\forall x\,\exists n\,A(x,n)$, with $A$ suitably restricted and $x$ ranging over a
(possibly abstract) metric, normed or Hilbert space, is provable in a suitable formal system, then there is a
computable bound on $n$ that depends only on \emph{majorants} of the data (norm bounds, Lipschitz constants,
moduli), not on the data themselves, and not on the space.

Convergence is not of this form. ``$(x_k)$ is Cauchy'' reads
$\forall\eps\,\exists n\,\forall i,j\ge n\;\norm{x_i-x_j}\le\eps$, a $\Pi^0_3$ statement (the matrix
$\norm{x_i-x_j}\le\eps$ is $\Pi^0_1$), and a rate of
convergence (a bound on $n$) is in general not computable. Its no-counterexample interpretation is
\emph{metastability}, popularized by Tao \cite{Tao2008ETDS}: for every $\eps>0$ and $F\colon\N\to\N$ there is $n$
with $\norm{x_i-x_j}<\eps$ for $i,j\in[n,n+F(n)]$. This is $\forall\exists$ in form, and metatheorems produce
rates of metastability $\Phi(\eps,F)$ that are uniform in the above sense. Between rates and metastability lie
bounds on \emph{fluctuations} (see \cref{subsec:fluct}) and \emph{learnability with bounded mind changes}
\cite{AvigadRute2015,KohlenbachSafarik2014}. Two further notions recur:
a \emph{modulus of uniqueness} for $F$ with unique zero $x^\ast$ is a $\delta$ with
$\abs{F(x)}<\delta(\eps)\Rightarrow\norm{x-x^\ast}<\eps$ \cite{Kohlenbach1993Chebycheff};
a \emph{modulus of regularity} is a $\rho$ with $\abs{F(x)}<\rho(\eps)\Rightarrow\dist(x,F^{-1}(0))<\eps$
\cite{KohlenbachLopezAcedoNicolae2019}.

\subsection{Convex toolkit}\label{subsec:convex}

\begin{definition}\label{def:pair}
Let $\Hil$ be $\R^d$ or a separable Hilbert space and $L>0$. A \emph{convex $L$-smooth pair} is a pair of
continuous maps $f\colon\Hil\to\R$, $g\colon\Hil\to\Hil$ such that for all $x,y\in\Hil$
\begin{equation}\label{eq:pair}
  f(x)+\ip{g(x)}{y-x}\;\le\; f(y)\;\le\; f(x)+\ip{g(x)}{y-x}+\tfrac L2\norm{y-x}^2 .
\end{equation}
\end{definition}

Classically, \eqref{eq:pair} holds if and only if $f$ is convex and differentiable with $\nabla f=g$ and $g$ is
$L$-Lipschitz \cite[Theorem 2.1.5]{Nesterov2004}. In second-order arithmetic, \eqref{eq:pair} quantifies over reals,
but by continuity it is equivalent, provably in $\RCA$, to the same inequalities for all rational points, a
$\Pi^0_1$ condition on the codes; no theory of derivatives is needed. We write $S=\argmin f$ and $f^\ast=\inf f$, and
study \emph{gradient descent with step $1/L$}:
\begin{equation}\label{eq:gd}
  x_{k+1} = x_k - \tfrac1L\, g(x_k).
\end{equation}
When $S\neq\emptyset$ we write $D=\dist(x_0,S)$; in statements meant for $\RCA$, where this distance need not exist
as a real, we use $\norm{x_0-z}$ for some $z\in S$ instead.

\begin{lemma}\label{lem:basic}
Let $(f,g)$ be a convex $L$-smooth pair and let $(x_k)$ follow \eqref{eq:gd}. Then:
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
  \item $f(x_{k+1})\le f(x_k)-\frac1{2L}\norm{g(x_k)}^2$;
  \item for every $z$: $\norm{x_{k+1}-z}^2\le\norm{x_k-z}^2+\frac2L\big(f(z)-f(x_{k+1})\big)$;
  \item if $z\in S$, then $\sum_{j=1}^k(f(x_j)-f^\ast)\le\frac L2\norm{x_0-z}^2$ and
  $f(x_k)-f^\ast\le L\norm{x_0-z}^2/(2k)$;
  \item $\norm{x_{k+1}-x_k}$ is non-increasing, and $\norm{g(x_k)}\le 2L\norm{x_0-z}/(k-1)$ for $z\in S$ and
  $k\ge 2$.
\end{enumerate}
Items (a) and (b) hold, with $1/L$ replaced by $t_k$, for variable steps $t_k\in(0,1/L]$. Each item is provable in
$\RCA$.
\end{lemma}

\begin{proof}
(a) is the right inequality of \eqref{eq:pair} with $x=x_k$, $y=x_{k+1}$. For (b), expand
$\norm{x_{k+1}-z}^2=\norm{x_k-z}^2-\frac2L\ip{g(x_k)}{x_k-z}+\frac1{L^2}\norm{g(x_k)}^2$, bound the middle term
with the left inequality of \eqref{eq:pair}, $\ip{g(x_k)}{x_k-z}\ge f(x_k)-f(z)$, and the last term with (a).
For (c), take $z\in S$ in (b), sum, and use that $f(x_j)$ is non-increasing. For (d), \eqref{eq:pair} implies co-coercivity,
$\ip{g(x)-g(y)}{x-y}\ge\frac1L\norm{g(x)-g(y)}^2$ (apply the right inequality of \eqref{eq:pair} to
$y\mapsto f(y)-\ip{g(x)}{y}$ as in \cite[Theorem 2.1.5]{Nesterov2004}), so $I-g/L$ is nonexpansive and the
steps do not grow. With $m=\lceil k/2\rceil$, (a) and (c) then give
$(k-m)\norm{g(x_{k-1})}^2/(2L)\le f(x_m)-f^\ast\le L\norm{x_0-z}^2/(2m)$, and $m(k-m)\ge(k-1)^2/4$.
In $\RCA$, each item is a $\Pi^0_1$ statement about reals proved by $\Pi^0_1$ induction on $k$.
\end{proof}

Taking $z$ in $S$ in (b) shows that the iterates are \emph{Fej\'er monotone} with respect to $S$:
$\norm{x_{k+1}-z}\le\norm{x_k-z}$ for every $z\in S$. Taking $z$ to be a later iterate gives the
self-contraction property of \cref{lem:selfcontracted}.

%% file: existence.tex
\section{Existence: what it costs to have a minimizer}\label{sec:existence}

The first question an optimizer asks is whether the problem has a solution. The classical answer is
compactness. This section shows that compactness is expensive, and that the two structural assumptions that
optimization relies on most, convexity and semialgebraic tameness, make it unnecessary: convexity in dimension one,
and in each fixed dimension once a modulus of uniform continuity is given; tameness format by format.

\subsection{The baseline: compactness costs weak K\H{o}nig's lemma}\label{subsec:compactness}

\begin{fact}\label{fact:evt}
\leavevmode
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
\item Over $\RCA$, $\WKL$ is equivalent to the maximum principle: every continuous $f\colon[0,1]\to\R$ attains its
supremum \textup{\cite[Theorem I.10.3 and \S IV.2]{Simpson2009SOSOA}}. Each of ``every such $f$ is bounded'' and
``every such $f$ is uniformly continuous'' is also equivalent to $\WKL$.
\item Finding a maximizer of $f\in C[0,1]$ is strongly Weihrauch equivalent to $\Cch_{[0,1]}\seqv\WKLp$
\textup{\cite{Brattka2016Historical}, \cite[Theorem 8.3]{BrattkaGherardiPauly2021}}. There is a computable
$f\colon[0,1]\to\R$ that attains its maximum only at non-computable points (Lacombe; Specker
\cite{Specker1959}).
\item Brouwer's fixed point theorem for $[0,1]^n$, $n\ge2$, is equivalent to $\WKL$
\textup{\cite{ShiojiTanaka1990}} and to $\WKLp$ in the Weihrauch lattice \textup{\cite{BrattkaLeRouxMillerPauly2019}};
for $n=1$ it is provable in $\RCA$ and Weihrauch equivalent to $\IVT$. Peano's existence theorem for ordinary differential
equations is equivalent to $\WKL$, while the existence of Osgood's \emph{maximal} solution is equivalent to $\ACA$
\textup{\cite{Simpson1984}}.
\end{enumerate}
\end{fact}

Item (c) already shows a pattern that will recur: existence of \emph{some} solution costs $\WKL$, while
existence of a solution that is \emph{extremal} among all solutions (a selection) costs $\ACA$.

\subsection{Convexity collapses the cost}\label{subsec:convex-existence}

For convex functions the situation changes completely. The minimizers of a convex function form a convex
set, and convex sets are much easier to hit than arbitrary closed sets.

\begin{theorem}\label{thm:convex-rca}
\leavevmode
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
  \item $\RCA$ proves that every convex continuous function $f\colon[0,1]\to\R$ attains its minimum.
  \item For each standard $n\ge1$, $\RCA$ proves that every convex function $f\colon[0,1]^n\to\R$ with a modulus
  of uniform continuity attains its minimum.
\end{enumerate}
\end{theorem}

Here ``for each standard $n$'' means that there is a separate proof for each concrete number $n=1,2,3,\dots$; the
statement with $n$ as a variable is \cref{prob:uniform-n}. Compare with \cref{fact:evt}(a): in dimension one,
convexity drops the logical cost from $\WKL$ to $\RCA$. In dimension $n\ge2$ the modulus in (b) is a genuine
hypothesis: for general continuous functions its existence is equivalent to $\WKL$, and whether convexity alone
provides it is part of \cref{prob:uniform-n}. What (b) shows is that, once a modulus is available, convexity removes
every other use of compactness. Friedman remarked informally that maximum principles become provable in $\RCA$ under
``geometric'' hypotheses of this kind \cite{Friedman2009FOMConstructiveAnalysis}; we did not find a published proof.
A sibling result is that the mean value theorem holds in $\RCA$ \cite{HardinVelleman2001MVT}.

\begin{proof}
(a) \emph{A modulus.} Let $f$ be convex and continuous on $[0,1]$. Convexity gives $f\le M_+\defeq
\max(f(0),f(1))$ and $f(x)\ge2f(\frac12)-f(1-x)\ge2f(\frac12)-M_+$, so we can fix a rational
$M\ge\max(1,\,2(M_+-f(\frac12)))$, which bounds the oscillation of $f$. By the three-chord inequality, $f$ is
$(M/\delta)$-Lipschitz on $[\delta,1-\delta]$. The code of $f$ (in the sense of \cite[II.6]{Simpson2009SOSOA})
contains, for every $\eps$, a neighbourhood condition witnessing continuity at $0$; searching for it gives a
radius $r_0(\eps)$ with $\abs{f(x)-f(0)}<\eps$ for $x\in[0,r_0(\eps)]$, and similarly $r_1(\eps)$ at $1$. Given
$\eps$, put $\delta=\min(\frac12,r_0(\eps/2),r_1(\eps/2))$ and $\eta=\min(\delta/2,\eps\delta/(2M))$, and let
$\abs{x-y}<\eta$. If $\min(x,y)<\delta/2$, both points lie in $[0,\delta]$ and $\abs{f(x)-f(y)}<\eps$ by
continuity at $0$; the case $\max(x,y)>1-\delta/2$ is symmetric; otherwise both points lie in
$[\delta/2,1-\delta/2]$, where $f$ is $(2M/\delta)$-Lipschitz, and again $\abs{f(x)-f(y)}<\eps$. So $f$ has a
modulus of uniform continuity, and $m=\inf f$ exists.

\emph{A minimizer.} We argue by cases; the case distinction is classical logic, not comprehension.
If $f(q)=m$ for some rational $q$, we are done. Otherwise $f(q)>m$ for every rational $q$. For rational $q$
consider the $\Sigma^0_1$ statements
\[
  R(q):\ \exists r\in\Q\cap(q,1]\; f(r)<f(q),\qquad
  \Lambda(q):\ \exists r\in\Q\cap[0,q)\; f(r)<f(q).
\]
At least one holds, because $f(q)>m=\inf_{r\in\Q}f(r)$. They cannot both hold, because $r_1<q<r_2$ with
$f(r_1),f(r_2)<f(q)$ contradicts convexity. So $\{q:R(q)\}$ exists by $\Delta^0_1$ comprehension, and bisection
($l_0=0$, $u_0=1$; replace $l$ by the midpoint $c$ if $R(c)$, otherwise replace $u$ by $c$) gives nested
intervals with $R(l_k)$ and $\Lambda(u_k)$; note that $R(0)$ and $\Lambda(1)$ hold. Let $x$ be the common limit.
If $f(x)>m$, pick a rational $r$ with $f(r)<f(x)$, say $r>x$. For large $k$ we have $u_k<r$, and $\Lambda(u_k)$
gives $r'<u_k$ with $f(r')<f(u_k)$; convexity on $[r',r]$ gives $f(u_k)\le\max(f(r'),f(r))$, hence
$f(u_k)\le f(r)$, and in the limit $f(x)\le f(r)<f(x)$, a contradiction. The case $r<x$ is symmetric.

(b) By induction on the standard number $n$. Write points of $[0,1]^n$ as $(t,y)$ with $t\in[0,1]$. The function
$\varphi(t)=\inf_{y\in[0,1]^{n-1}}f(t,y)$ exists in $\RCA$ (it is computed from the modulus $\omega$ of $f$ by
finite grids), has modulus $\eps\mapsto\omega(\eps/2)$, and is convex, because partial minimization preserves
convexity. By (a), $\varphi$ attains its minimum at some $t^\ast$, and $\varphi(t^\ast)=\inf f$. The function
$f(t^\ast,\cdot)$ is convex on $[0,1]^{n-1}$ with modulus $\omega$, so by the induction hypothesis it attains its
minimum at some $y^\ast$, and $f(t^\ast,y^\ast)=\varphi(t^\ast)=\inf f$.
\end{proof}

The proof of (a) is the classical proof that the intermediate value theorem holds in $\RCA$
\cite[II.6.6]{Simpson2009SOSOA}, transplanted from sign changes to slopes. It is non-uniform in an essential way:
whether some rational is a minimizer cannot be decided from $f$. The uniform content is measured by Weihrauch
reducibility, and here the answer can be read off from Neumann's work on fixed points of nonexpansive maps.

\begin{proposition}\label{prop:cmin-weihrauch}
Let $\CMin_n$ be the problem of finding a minimizer of a convex $f\in C([0,1]^n)$. Then $\CMin_n\seqv\XC_n$
for every $n\ge1$; in particular $\CMin_1\seqv\CC_{[0,1]}\seqv\IVT$. Consequently the problems $\CMin_n$ form a
strictly increasing chain below $\WKLp$, and every computable convex function on $[0,1]^n$ has a computable
minimizer.
\end{proposition}

\begin{proof}
($\CMin_n\slev\XC_n$.) From $f$ one computes $m=\min f$, and $\argmin f=\{x:f(x)\le m\}$ is co-c.e.\ closed,
uniformly: its complement is the union of the rational boxes $B$ with $\min_{\bar B}f>m$, which can be
enumerated. It is nonempty and convex.

($\XC_n\slev\CMin_n$.) This direction is implicit in Neumann's proof that convex choice reduces to the
Browder--G\"ohde--Kirk fixed point problem \cite[Theorem 5.1]{Neumann2015LMCS}: his map
$g=\sum_k2^{-k-1}P_{h_k}$, a weighted average of projections onto half-spaces with intersection $A$, equals
$I-\nabla\Phi$ for the convex $1$-smooth function $\Phi=\sum_k2^{-k-1}\frac12\dist(\cdot,h_k)^2$, whose minimizers
are exactly the points of $A$. For completeness we give a direct construction. Let $A\subseteq[0,1]^n$ be
nonempty, closed and convex, given by an enumeration $U_0,U_1,\dots$ of rational open boxes with union
$[0,1]^n\setminus A$. The set $K_s=[0,1]^n\setminus(U_0\cup\dots\cup U_s)$ is a finite union of closed, possibly
degenerate, rational boxes (cut every axis at all box end points), so $P_s=\conv K_s$ is the convex hull of
finitely many rational points. The $P_s$ decrease and contain $A$. They also shrink to $A$: given $\delta>0$,
compactness gives $s$ with $K_s\subseteq A_\delta\defeq\{x:\dist(x,A)\le\delta\}$, and since $A_\delta$ is
convex, $P_s\subseteq A_\delta$. Let
\[
  f(x)=\sum_{s\ge0}2^{-s-1}\dist(x,P_s).
\]
Each summand is convex and $1$-Lipschitz, and the distance from a rational point to a rational polytope is
computable exactly (it solves a convex quadratic program with rational data), so $f$ is computable, uniformly in
the enumeration. Moreover $f\ge0$ and $f(x)=0$ iff $x\in\bigcap_sP_s=A$, so every minimizer of $f$ lies in $A$.

The remaining statements are known facts about convex choice: $\XC_1=\CC_{[0,1]}\seqv\IVT$
\cite[Theorem 6.2]{BrattkaGherardi2011BSL}, \cite[Theorem 7.34]{BrattkaGherardiPauly2021};
$\XC_n<_{\mathrm W}\XC_{n+1}$ \cite{LeRouxPauly2015LMCS}; and every nonempty co-c.e.\ closed convex subset of
$\R^n$ contains a computable point \cite[Theorem 5.2]{LeRouxZiegler2008}. For a computable convex $f$ on
$[0,1]^n$, the last statement also follows from \cref{thm:convex-rca}(b): such an $f$ has a computable modulus of
uniform continuity, so (b) applies in the $\omega$-model of computable sets, whose reals are the computable reals.
\end{proof}

The first-order optimality condition behaves in the same way. We record it here, although it is the computable
counterpart of the problem studied in \cref{subsec:cls}.

\input{feasible_kkt}

\subsection{Tameness collapses the cost too}\label{subsec:tame}

A second structural assumption makes compactness unnecessary for a completely different reason. Polynomial and
semialgebraic optimization problems of fixed format are statements of first-order real algebra, and Tarski's
theorem turns them into consequences of finitely many algebraic axioms, each of which $\RCA$ can verify.

\begin{proposition}[Tarski transfer; folklore]\label{prop:tarski}
Let $\theta$ be a sentence in the first-order language of ordered rings that is true in $\R$. Then $\RCA$
proves $\theta$, with its quantifiers interpreted over the coded real numbers. In particular, for each standard
$n$ and $d$, $\RCA$ proves:
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
\item every polynomial of degree at most $d$ in $n$ variables attains its minimum on $[0,1]^n$, and, for each
standard $k$, on every nonempty bounded set defined by at most $k$ non-strict polynomial inequalities of degree at
most $d$;
\item linear programming duality, and von Neumann's minimax theorem, for real data of size $m\times n$, for each
standard $m$;
\item every finite game with at most $n$ players and $n$ pure strategies each has a mixed Nash equilibrium.
\end{enumerate}
\end{proposition}

\begin{proof}
The theory $\mathrm{RCF}$ of real closed fields is complete \cite{Tarski1951}, so $\mathrm{RCF}\vdash\theta$.
A formal derivation uses finitely many axioms of $\mathrm{RCF}$: the ordered field axioms, the existence of square
roots of non-negative elements, and the existence of roots of polynomials of finitely many odd degrees. $\RCA$
proves each of these for its real numbers (the last two by the intermediate value theorem, which holds in $\RCA$
\cite[II.6.6]{Simpson2009SOSOA}). Equality of reals is a congruence for $+$, $\times$ and $<$ provably in $\RCA$,
so the derivation can be replayed in $\RCA$ with first-order quantifiers read as quantifiers over codes of reals.
Statements (a)--(c), for fixed sizes, are first-order sentences true in $\R$.
\end{proof}

The proposition is a meta-theorem: it gives one proof for each format, and says nothing about the statements
with $n$ and $d$ as variables, which are not first-order sentences. For linear programming we prove the uniform
statement in \cref{thm:lp-rca}; for polynomials and games the uniform question is open
(\cref{prob:uniform-n}). The fact behind the proposition, that the reals of $\RCA$ form a real closed field, is
standard; we record the optimization corollaries because they show that tameness, like convexity, replaces a
compactness argument, here by a finite algebraic one.

\subsection{Uniqueness}\label{subsec:uniqueness}

Uniqueness makes solutions computable. A unique point of a co-c.e.\ closed subset of a computably compact space is
computable, uniformly in the set \cite[Corollary 8.9]{BrattkaGherardi2011BSL}; so a continuous function on
$[0,1]^n$ with a unique minimizer has a computable minimizer, uniformly. In reverse mathematics the situation is
more delicate: $\WKL$ proves that a function with at most one zero has a modulus of uniqueness, and already for
Lipschitz functions on $[0,1]$ with exactly one zero the \emph{uniform} uniqueness statement implies $\WKL$
\cite[Theorem 4.1]{Kohlenbach2019Moduli}. In Bishop's constructive mathematics, the existence of minima of
uniformly continuous functions with at most one minimum point is equivalent to the fan theorem
\cite{BergerIshihara2005,BergerBridgesSchuster2006}, and for quasi-convex functions it is provable outright
\cite{BergerSvindland2019UniqueMin}. Uniqueness is also the classical source of explicit rates, through
Kohlenbach's moduli of uniqueness \cite{Kohlenbach1993Chebycheff}; we return to this in
\cref{subsec:regularity,subsec:approx}.

\subsection{Beyond compact spaces and continuous functions}\label{subsec:beyond}

Optimization in infinite dimensions, with lower semicontinuous objectives or with constraints given only by
negative information, climbs the hierarchy quickly.

\begin{fact}\label{fact:beyond}
Over $\RCA$:
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
\item \emph{Lower semicontinuity.} ``Every lower semicontinuous $f\colon[0,1]\to[0,\infty)$ attains its
minimum'' is equivalent to $\ACA$, for lower semicontinuous functions coded by labelled rational balls as in
\cite{FernandezDuqueShaferYokoyama2020} (combine Theorem 8.2, Proposition 9.3 and Lemma 7.2 there); the calibration
depends on this coding.
\item \emph{Projections.} The existence of the orthogonal projection onto every closed subspace (the closure of
the span of a sequence) of a separable Hilbert space is equivalent to $\ACA$; the existence of the distance
$d(x,M)$ is equivalent to the existence of the projection $P_Mx$, provably in $\RCA$
\cite[Theorems 12.3 and 12.5]{AvigadSimic2006}. The existence of the norm of every bounded linear functional,
which is the optimal value $\sup_{\norm x\le1}\abs{f(x)}$, and the Riesz representation theorem are each
equivalent to $\ACA$ \cite[Theorem 13.4]{AvigadSimic2006}.
\item \emph{Ekeland's variational principle} \cite{Ekeland1974}. For a lower semicontinuous potential $f$ on a
complete separable metric space, the principle has a weak (``free'') form, asserting $\eps$-critical points, and
a strong (``localized'') form, asserting them below a given point. Fern\'andez-Duque, Shafer and Yokoyama
\cite[Section 11]{FernandezDuqueShaferYokoyama2020} prove: the free form for continuous $f$ on compact spaces is
equivalent to $\WKL$; weakening the localized form in exactly two of the three ways (free, compact space,
continuous $f$), or restricting it to compact spaces alone, gives $\ACA$; and the free form, the localized form, and even the localized form for continuous
functions are equivalent to $\PiCA$.
\item \emph{Caristi's fixed point theorem}, a close relative of Ekeland's principle, is equivalent to $\WKL$ or
$\ACA$ in restricted forms, and for Baire or Borel maps to the transfinite leftmost path principle $\mathsf{TLPP}_0$,
which lies strictly between $\ATR$ and $\PiCA$ \cite{FernandezDuqueShaferTowsnerYokoyama2023,Towsner2013,PengYamazaki2017}.
\item \emph{Games.} $\ACA$ proves that every continuous game on compact spaces has a mixed Nash equilibrium, and
weak compactness of probability measures on compact spaces is equivalent to $\ACA$
\cite{PengPengYamazaki2023}.
\end{enumerate}
\end{fact}

Item (c) is the most striking calibration in the area. The localized Ekeland principle for \emph{continuous}
functions is, in the authors' words, the first statement about continuous functions stemming from analysis that is
equivalent to $\PiCA$. Since Ekeland's principle is the engine of much of modern variational analysis (existence of
approximate minimizers with sharp optimality conditions, subdifferential calculus, the Bishop--Phelps theorem), its
strength is a measure of how far variational analysis is from the predicative mathematics of $\ACA$. Item (b)
shows a phenomenon that we meet again in \cref{thm:B}: for strictly convex problems, the optimal \emph{value}
determines the optimal \emph{point} effectively.

\subsection{The constructive picture}\label{subsec:constructive}

Bishop-style constructive mathematics measures the same theorems by intuitionistic logic and omniscience
principles, and its results run parallel to the ones above. That every uniformly continuous positive function on
$[0,1]$ has a positive infimum is a well-known equivalent of a form of Brouwer's fan theorem (it fails in recursive
mathematics \cite{JulianRichman1984}; see \cite{BergerSvindland2018Fan} and its references); for quasi-convex
functions on compact convex subsets of $\R^n$ this is provable without the fan theorem
\cite{BergerSvindland2016Infima}, and convexity yields a ``convex fan theorem'' (co-convex bars are uniform)
\cite{BergerSvindland2018Fan}. A separating hyperplane theorem for convex sets and the fundamental theorem of asset
pricing are each equivalent to Markov's principle \cite{BergerSvindland2016FTAP}, and Farkas' lemma as an exclusive
alternative is equivalent to $\LPO$, although enough of it survives to give constructive versions of linear
programming optimality criteria and of the minimax theorem \cite{BergerSvindland2022Farkas}. The common moral is
principle P1 of the introduction: convexity does the work that compactness, or omniscience, does in general.

%% file: feasible_kkt.tex
\begin{proposition}\label{prop:kkt1}
Let $\KKT_n$ be the problem: given $f\in C^1([0,1]^n)$ together with its gradient, find $x\in[0,1]^n$ with
$x=P_{[0,1]^n}(x-\nabla f(x))$, i.e.\ a Karush--Kuhn--Tucker point of $\min_{[0,1]^n}f$. Then
$\KKT_1\seqv\IVT$, and $\KKT_n\slev\BFT_n$ for all $n$.
\end{proposition}

\begin{proof}
$\KKT_n\slev\BFT_n$: the KKT points are the fixed points of the continuous self-map
$x\mapsto P_{[0,1]^n}(x-\nabla f(x))$ of the cube.
$\KKT_1\slev\IVT$: the function $G(x)=x-P_{[0,1]}(x-f'(x))$ is continuous with $G(0)\le0\le G(1)$, and its
zeros are the KKT points. Extend $G$ linearly to $[-1,2]$ with $G(-1)=-1$ and $G(2)=1$; the extension is negative
on $[-1,0)$, positive on $(1,2]$, and changes sign strictly, so $\IVT$ applies.
$\IVT\slev\KKT_1$: given $h$ with $h(0)<0<h(1)$, let $f(x)=\int_0^xh$. Then $0$ and $1$ are not KKT points
($f'(0)<0$, $f'(1)>0$), and the interior KKT points are the zeros of $h$.
\end{proof}

So in dimension one the exact KKT problem is as easy as finding a zero, and every computable instance has a
computable solution. Since $\BFT_n\seqv\WKLp$ for $n\ge2$ \cite{BrattkaLeRouxMillerPauly2019}, while gradient fields
are very special vector fields, it is natural to ask whether $\KKT_n$ is strictly below $\BFT_n$ in higher
dimensions, as $\CLS$ is (conjecturally) strictly below $\PPAD$ in the finite world. This is \cref{prob:kkt}.

%% file: convergence.tex
\section{Convergence: what it costs to get there}\label{sec:convergence}

\Cref{sec:existence} showed that for convex problems the \emph{existence} of a minimizer is almost free.
This section shows that \emph{convergence to} a minimizer is not. The main character is the plainest algorithm
there is: gradient descent \eqref{eq:gd} with constant step $1/L$ on a convex $L$-smooth function. Every optimizer
knows that it converges to a minimizer when one exists (in finite dimensions; weakly in Hilbert space), and that
$f(x_k)-f^\ast\le LD^2/(2k)$ with $D=\dist(x_0,\argmin f)$. The contrast between these two statements is the
subject of this section. The rate for $f(x_k)-f^\ast$ is \emph{uniform}: it depends only on $L$, $D$ and $k$. For
the iterates themselves there is no rate depending only on $L$, $D$ and $\eps$, and, as we shall see, not even a
computable one in general.

The first three results below are known in substance. Their key constructions and arguments are due to
Kohlenbach \cite{Kohlenbach2019Moduli}, to Kohlenbach, L\'opez-Acedo and Nicolae
\cite{KohlenbachLopezAcedoNicolae2019} and to Neumann \cite{Neumann2015LMCS}, who work with moduli of regularity
and with Picard and Krasnosel'ski\u{\i}--Mann iterations of firmly nonexpansive maps; the formulation as convergence
theorems for gradient descent and anchored methods, and some of the reversals (for instance the one for the Tikhonov
path), are ours. In one dimension firmly nonexpansive maps are \emph{exactly} the gradient-descent maps:
$T\colon\R\to\R$ is firmly nonexpansive if and only if it is nondecreasing and $1$-Lipschitz, if and only if $T=I-\frac1Lf'$ for a convex $f$ with
$L$-Lipschitz derivative. We restate these three results in the language of optimization because their meaning for
optimization
is the point of this paper, and we give short proofs, since the one-dimensional instance makes the mechanism
transparent.

\subsection{Gradient descent is arithmetical comprehension}\label{subsec:gd-aca}

\begin{theorem}[Kohlenbach; Neumann]\label{thm:A}
Over $\RCA$ the following are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
  \item $\ACA$.
  \item For every $d\ge1$, every convex $L$-smooth pair $(f,g)$ on $\R^d$ that has a minimizer, and every
  $x_0\in\R^d$, the gradient-descent sequence \eqref{eq:gd} converges.
  \item Statement \textup{(2)} for $d=1$.
  \item For every nondecreasing nonexpansive $T\colon\R\to\R$ that has a fixed point and every $x_0$, the
  Picard sequence $(T^k x_0)_k$ converges.
\end{enumerate}
Moreover, the limit problem $\GDL_d\colon(f,g,L,x_0)\mapsto\lim_kx_k$ satisfies $\GDL_d\seqv\lm$ for every
$d\ge1$.
\end{theorem}

The reversal (3)$\Rightarrow$(1) is contained in Kohlenbach's proof that moduli of regularity require $\ACA$
\cite[proof of Theorem 4.4]{Kohlenbach2019Moduli}, which uses the map $\frac12(I+T)$ for the map $T$ below, that
is, gradient descent on the same function with step $1/4$; the Weihrauch statement
for Krasnosel'ski\u{\i} and Krasnosel'ski\u{\i}--Mann iterations on $[0,1]$ is \cite[Proposition 3.20 and
Corollary 3.18]{Neumann2015LMCS}. The function that drives all the lower bounds in this section is
\begin{equation}\label{eq:fy}
  f_y(x)=\sum_{s\ge0}2^{-s-1}\big((y_s-x)_+\big)^2+\big((x-1)_+\big)^2 ,
\end{equation}
built from a nondecreasing sequence $(y_s)$ in $[0,1]$. It is convex and $C^1$ with
$f_y'(x)=-\sum_s2^{-s}(y_s-x)_++2(x-1)_+$, which is $2$-Lipschitz, and $\argmin f_y=[\alpha,1]$ with
$\alpha=\sup_sy_s$. All of $f_y$ is computable from the data, but the late data enter the gradient with weight
$2^{-s}$: gradient descent feels a jump that occurs at stage $s$ only through a pull of order $2^{-s}$. This is
why no computable rate can exist.

\begin{proof}
\emph{(1)$\Rightarrow$(2).} Work in $\ACA$. Fix a minimizer $z$. By \cref{lem:basic}(b) the distances
$\norm{x_k-z}$ do not increase, so the sequence is bounded. By the Bolzano--Weierstrass theorem, which holds in
$\ACA$ \cite[III.2]{Simpson2009SOSOA}, a subsequence $x_{k_i}$ converges to some $\bar x$. By \cref{lem:basic}(c),
$f(x_k)\to f(z)$, so $f(\bar x)=f(z)$ by continuity and $\bar x$ is a minimizer. By \cref{lem:basic}(b) with
$z=\bar x$, the distances $\norm{x_k-\bar x}$ do not increase and have $\liminf 0$, hence tend to $0$.

\emph{(2)$\Rightarrow$(3)} is trivial.
\emph{(3)$\Leftrightarrow$(4).} Adding the two lower inequalities of \eqref{eq:pair} at $(x,y)$ and $(y,x)$ shows
that $g$ is nondecreasing, and adding the two upper ones shows that $g$ is $L$-Lipschitz; at a minimizer $z$, the
upper inequality with $y=z-g(z)/L$ gives $g(z)=0$. So $T=I-g/L$ is nondecreasing and $1$-Lipschitz and fixes the
minimizers. Conversely, given such a $T$, put $L=1$, $g=I-T$ and $f(x)=\int_0^xg$; then
$f(y)-f(x)-g(x)(y-x)=\int_x^y(g(t)-g(x))\,dt\in[0,(y-x)^2/2]$, so $(f,g)$ is a convex $1$-smooth pair, and a fixed
point of $T$ is a minimizer of $f$. Riemann integrals of Lipschitz functions exist in $\RCA$.

\emph{(3)$\Rightarrow$(1).} Over $\RCA$, $\ACA$ is equivalent to the existence of the range of every one-to-one
$h\colon\N\to\N$ \cite[Lemma III.1.3]{Simpson2009SOSOA}. Given $h$, let $y_s=\sum_{i\le s}2^{-h(i)-1}$, a
nondecreasing sequence in $[0,1)$, and consider $f=f_y$ with $L=2$. The pair $(f,f')$ exists in $\RCA$ (the series
converge uniformly on bounded sets with explicit moduli), and $1$ is a minimizer since $f\ge0=f(1)$. Let $x_k$ be
the gradient-descent sequence from $x_0=0$, and $T=I-f'/2$, which is nondecreasing. By (3), $x_k\to x_\infty$.
\begin{itemize}[nosep,leftmargin=1.5em]
\item $Tx_\infty=x_\infty$ by continuity, so $f'(x_\infty)=0$, which forces $y_s\le x_\infty\le1$ for all $s$.
\item If $Tz=z$ and $z\ge0$, then $x_k\le z$ for all $k$, by $\Pi^0_1$ induction: $x_0=0\le z$ and $x_{k+1}=Tx_k\le
Tz=z$.
\item Suppose $y_s\le x_\infty-\eps$ for all $s$. Then $z=x_\infty-\eps$ satisfies $z\ge y_0>0$ and $f'(z)=0$, so
$Tz=z$, and the previous item gives $x_\infty\le x_\infty-\eps$, which is absurd. Hence $y_s\to x_\infty$.
\end{itemize}
Now $m\in\operatorname{ran}(h)$ if and only if $m\in\{h(0),\dots,h(n)\}$ for any $n$ with
$x_\infty-y_n<2^{-m-1}$, because a later value $h(i)=m$ would add $2^{-m-1}$ to the sum. Such an $n$ is found by a
$\Delta^0_1$ search (\cref{app:formal}), so $\operatorname{ran}(h)$ exists.

\emph{Weihrauch.} $\GDL_d\slev\lm$ because the iterates are uniformly computable from the input and converge.
Conversely, given a nondecreasing sequence $(y_s)$ in $[0,1]$, the function $f_y$ is uniformly computable and
gradient descent from $0$ converges to $\sup_sy_s$ by the argument above. So the monotone convergence problem
satisfies $\MCT\slev\GDL_1\slev\GDL_d$, and $\MCT\seqv\lm$ \cite[Fact 11.26]{BrattkaGherardiMarcone2012}.
\end{proof}

\begin{remark}[What the theorem says, and what it does not]\label{rem:A}
\leavevmode
\begin{enumerate}[nosep,label=(\alph*)]
  \item The constructed function has a whole interval $[\alpha,1]$ of minimizers. This is forced: if the minimizer
  is unique, the limit and a rate are computable (\cref{thm:B}).
  \item For a computable increasing sequence with non-computable supremum (a Specker sequence
  \cite{Specker1949}), the iterates have no computable rate of convergence, although
  $f(x_k)-f^\ast\le LD^2/(2k)$ and $\abs{f'(x_k)}\le2LD/(k-1)$ hold as always
  \cite[Remark 4.10]{KohlenbachLopezAcedoNicolae2019}, \cite[Corollary 3.19]{Neumann2015LMCS}. \Cref{fig:specker}
  shows what this looks like: after a late jump of the data, every standard certificate of near-optimality is tiny
  while the iterate is still far from its limit.
  \item The equivalence depends on the coding of real numbers. Freund, Pischke and Uftring
  \cite{FreundPischkeUftring2026Avoiding} code reals by Cauchy sequences \emph{without} a rate; in their setting
  $\RCA$ proves the monotone convergence theorem \cite[Corollary 7.6]{FreundPischkeUftring2026Avoiding}, and they
  discuss when iterates of continuous maps exist \cite[Corollary 7.15]{FreundPischkeUftring2026Avoiding}. We expect,
  but have not checked, that the one-dimensional case of (3) becomes provable in $\RCA$ in their coding.
  The equivalence with $\ACA$ is a statement about the existence of limits \emph{with} a modulus, which is what a
  numerical analyst would call ``knowing the limit''.
  \item The same proofs apply to the proximal point algorithm (which is gradient descent on the Moreau envelope),
  to Krasnosel'ski\u{\i}--Mann iterations of firmly nonexpansive maps, and to projected gradient methods. An
  earlier calibration of the same kind concerns linear averaging: the mean ergodic theorem for nonexpansive linear
  maps on Hilbert space is equivalent to $\ACA$ \cite[Theorem 14.1]{AvigadSimic2006}.
\end{enumerate}
\end{remark}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figs/specker_gd.pdf}
\caption{Gradient descent on the function $f_y$ of \eqref{eq:fy} for data $y_s$ that start with a jump at stage $0$
and receive late jumps at stages
$s=30,300,3000,30000$, computed in $80$-digit arithmetic (\cref{app:experiments}). (a)~The data $y_s$ (plotted
against $s$) and the iterate $x_k$ (plotted against $k$). (b)~The value gap and the gradient obey the uniform bounds and
are below $10^{-4}$ after the first step, yet the iterate stays at distance about $0.12$ from its limit: the jump at
stage $30$ pulls with weight $2^{-30}$, and crossing it alone takes more than $10^9$ steps.}
\label{fig:specker}
\end{figure}

\subsection{The selection principle}\label{subsec:selection}

\Cref{thm:convex-rca,thm:A} look contradictory at first sight: a minimizer of a convex function is cheap to
\emph{have} but expensive to \emph{reach}. The resolution is that a convergent algorithm does more than find a
minimizer: it \emph{selects} one, namely its limit, as a function of the data. In the proof of \cref{thm:A},
gradient descent from $0$ selects the left end point $\alpha$ of $\argmin f_y=[\alpha,1]$, which is the
projection of the starting point onto the solution set, and that end point carries the halting problem. Neumann
proved the general form of this observation for fixed-point iterations on $[0,1]$: computing the projection of a
point onto the fixed-point set of a nonexpansive map, computing the limit of a large class of iterations, and
computing a rate of convergence for them, are all Weihrauch equivalent to $\lm$
\cite[Proposition 3.20]{Neumann2015LMCS}.

Anchored methods make the selection explicit. They converge \emph{strongly}, even in Hilbert space, and their
limit is the projection of the anchor $u$ onto the solution set: the Halpern iteration
$x_{k+1}=\beta_{k+1}u+(1-\beta_{k+1})Tx_k$ with $\beta_k\to0$, $\sum_k\beta_k=\infty$ and
$\sum_k\abs{\beta_{k+1}-\beta_k}<\infty$ (Wittmann's theorem \cite{Wittmann1992}), and Tikhonov regularization
$x_\lambda=\argmin\{f+\frac\lambda2\norm{\cdot-u}^2\}$ as $\lambda\downarrow0$.

\begin{theorem}[Selection; after Neumann]\label{thm:D}
On the class of convex $2$-smooth functions on $\R$ with a minimizer, the following problems are strongly
Weihrauch equivalent to $\lm$: given $f$ and $u$, find $P_{\argmin f}(u)$; find the limit of the Halpern
iteration with $\beta_k=1/(k+1)$, anchor $u$ and starting point $x_0=u$ for $T=I-\frac12f'$; find
$\lim_{\lambda\downarrow0}x_\lambda$, where $x_\lambda=\argmin\{f+\frac\lambda2(\cdot-u)^2\}$ is the Tikhonov path.
Over $\RCA$, the convergence of either of the last two (for all such $f$ and $u$) implies $\ACA$.
\end{theorem}

\begin{proof}
Use $f_y$ with $u=x_0=0$, so that $P_{\argmin f_y}(0)=\alpha=\sup_sy_s$. All three limits are $\alpha$, and the
upper bounds are as in \cref{thm:A}; each point $x_\lambda$ of the Tikhonov path is the unique zero of the
$\lambda$-strongly increasing function $h=f'+\lambda(I-u)$, which is found uniformly by trisection (since
$h(m+\delta)-h(m-\delta)\ge2\lambda\delta$, one of the strict tests $h(m-\delta)<0$, $h(m+\delta)>0$ succeeds), so the
path exists in $\RCA$. For the reverse-mathematical statement we cannot use the classical identification of the limit with
$\alpha$, since $\alpha$ need not exist in $\RCA$; instead we repeat the comparison argument of \cref{thm:A}.
For Halpern with $x_0=u=0$: if $Tz=z\ge0$ then $x_k\le z$ for all $k$, since
$x_{k+1}=(1-\beta_{k+1})Tx_k\le(1-\beta_{k+1})z\le z$; and $\abs{x_{k+1}-Tx_k}\le\beta_{k+1}\abs{Tx_k}\to0$, so a
limit $x_\infty$ is a fixed point. For Tikhonov: $f'+\lambda I$ is increasing and non-negative at every fixed point
$z\ge0$ of $T$, so $0\le x_\lambda\le z\le1$; and $f'(x_\lambda)=-\lambda x_\lambda\to0$, so a limit $x_\infty$ satisfies
$f'(x_\infty)=0$. In both cases the remaining two items in the proof of \cref{thm:A} go through unchanged.
\end{proof}

Together, \cref{thm:convex-rca,thm:A,thm:D} isolate the cost of convergence: it is the cost of the particular
\emph{choice} an algorithm makes. A convergent method defines a map $(f,x_0)\mapsto\lim_kx_k$, which is a
realizer of convex minimization. Finding \emph{some} minimizer is cheap: the multivalued problem $\CMin_1$ is
equivalent to $\IVT$ (\cref{prop:cmin-weihrauch}), and on the hard family $f_y$ the constant choice $1$ is a
minimizer. No single-valued realizer is as cheap as the problem itself (a single-valued map below
$\Cch_{2^\N}$ is computable \cite{BrattkadeBrechtPauly2012}), and the realizers computed by gradient descent in
dimension one and by anchored methods in every dimension select the projection of the starting point or of the anchor
onto the solution set, which is as complex as the halting problem. (In dimension $d\ge2$ the limit of gradient descent
need not be that projection, but the one-dimensional case already embeds.) This is principle P2 of the introduction,
in the precise form that \cref{thm:A,thm:D} prove; whether every limit-computable realizer of convex minimization is
$\lm$-hard is \cref{prob:realizers}. Kohlenbach's recent work on moduli of regularity,
which shows how such moduli compute zeros and, for convex zero sets, the zero of minimal norm
\cite{Kohlenbach2026EPTCS}, is closely related.

\subsection{What restores computability: uniqueness and regularity}\label{subsec:regularity}

There are two classical ways to remove the choice: make the minimizer unique, or make the distance to the
solution set controlled by the objective. In proof mining these are the \emph{modulus of uniqueness}
\cite{Kohlenbach1993Chebycheff} and the \emph{modulus of regularity} \cite{KohlenbachLopezAcedoNicolae2019}; in
optimization they are strong convexity and error bounds (H\"older, \L{}ojasiewicz, Kurdyka--\L{}ojasiewicz,
Hoffman).

\begin{proposition}[Kohlenbach, L\'opez-Acedo, Nicolae; Kohlenbach]\label{thm:B}
Let $(f,g)$ be a convex $L$-smooth pair on $\R^d$ with $S=\argmin f\neq\emptyset$, and $D=\dist(x_0,S)$.
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
  \item If $S=\{x^\ast\}$, then $x^\ast$ and a rate of convergence of \eqref{eq:gd} are computable from
  $(f,g,L,x_0)$, uniformly on the class of such instances.
  \item If $\rho$ is a modulus of regularity, i.e.\ $f(x)-f^\ast<\rho(\eps)$ implies $\dist(x,S)<\eps$
  (a modulus of uniqueness when $S$ is a singleton), then $\norm{x_k-\lim_jx_j}<\eps$ for all
  $k>LD^2/(2\rho(\eps/2))$.
  \item Over $\RCA$, the existence of a modulus of regularity for every Lipschitz $F\colon[0,1]\to\R$ with a zero is
  equivalent to $\ACA$, while the mere regularity statement (without a modulus) is equivalent to $\WKL$; the
  modulus-of-regularity problem is Weihrauch equivalent to $\widehat\LPO\eqv\lm$
  \cite[Fact 3.5]{BrattkaGherardiMarcone2012}, and the modulus-of-uniqueness problem is
  computable \cite{Kohlenbach2019Moduli}. (In $\RCA$ the existence of a modulus of uniqueness needs $\WKL$, as in
  \cref{subsec:uniqueness}: the compactness of $[0,1]$ costs $\WKL$ in $\RCA$, but is free for computable functions in
  the Weihrauch setting.)
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $S$ is bounded and nonempty, all sublevel sets of $f$ are bounded \cite[Corollary 8.7.1]{Rockafellar1970}.
Search for a rational $R$ with $\min\{f(y):\norm{y-x_0}=R\}>f(x_0)$; the condition is $\Sigma^0_1$ and some $R$
satisfies it, and by convexity $\{f\le f(x_0)\}\subseteq\bar B(x_0,R)$. On this ball $x^\ast$ is the unique
point of a co-c.e.\ closed set, hence computable \cite[Corollary 8.9]{BrattkaGherardi2011BSL}. A rate is
$\eps\mapsto$ the first $n$ found with $\norm{x_n-x^\ast}<\eps$; it is valid for all $k\ge n$ because
$\norm{x_k-x^\ast}$ does not increase. (b) is \cite[Theorem 4.1]{KohlenbachLopezAcedoNicolae2019} with the rate
$f(x_k)-f^\ast\le LD^2/(2k)$ of \cref{lem:basic}(c): once $\dist(x_k,S)<\eps/2$, Fej\'er monotonicity gives
$\norm{x_m-P_Sx_k}\le\dist(x_k,S)$ for all $m\ge k$, hence $\norm{x_k-x_\infty}\le2\dist(x_k,S)<\eps$.
\end{proof}

Three comments place this in the optimization landscape.
First, the rate in (a) is computable but not bounded in terms of $L$, $D$ and $\eps$ alone: $f(x)=\mu x^2/2$ shows
that no bound in terms of $L$, $D$
and $\eps$ alone exists. Uniform bounds are exactly what moduli provide: strong convexity with constant $\mu$ is a
modulus of uniqueness $\delta(\eps)=\mu\eps^2/2$; a H\"older error bound $f-f^\ast\ge c\dist(\cdot,S)^p$ is a
modulus of regularity $\rho(\eps)=c\eps^p$; for least squares, Hoffman's bound \cite{Hoffman1952} gives $p=2$.
Kohlenbach, L\'opez-Acedo and Nicolae show that weak sharp minima, metric subregularity and error bounds are all
instances \cite[Section 3]{KohlenbachLopezAcedoNicolae2019}.
Second, uniqueness is not \emph{necessary} for computability of a given instance (a solution interval with
rational end points gives computable limits); the precise statements are the uniform ones in (a) and (c), and the
existential ones in \cref{rem:A}(b).
Third, o-minimal geometry explains why regularity is common in practice. Definable (for instance semialgebraic)
functions satisfy the Kurdyka--\L{}ojasiewicz inequality \cite{Kurdyka1998,BolteDaniilidisLewis2007}, which is a
modulus of regularity in disguise, and this is the basis of the convergence theory of descent methods for tame
problems \cite{AttouchBolteSvaiter2013}. Model theory thus guarantees, for a large class of problems, the
\emph{existence} of exactly the datum that \cref{thm:B}(c) shows to be non-computable in general. It does not make
the datum computable from the data: on the tame family $f_c(x)=\frac c2x^2$, $c\in[0,1]$, with $L=1$ and $x_0=1$,
the limit is $0$ for $c>0$ and $1$ for $c=0$, so even here the limit operator computes $\LPO$.

\subsection{Between convergence and rates: fluctuations and metastability}\label{subsec:fluct}

When no rate of convergence exists, proof mining asks for weaker, finitary information
\cite{Tao2008ETDS,AvigadRute2015,KohlenbachSafarik2014}. A sequence $(x_k)$ has \emph{$N$ $\eps$-fluctuations} if
there are $i_1<j_1\le i_2<j_2\le\dots\le i_N<j_N$ with $\norm{x_{i_l}-x_{j_l}}\ge\eps$ for each $l$. A
\emph{rate of metastability} is a function $\Phi(\eps,F)$ such that for every $\eps>0$ and every
$F\colon\N\to\N$ there is $n\le\Phi(\eps,F)$ with $\norm{x_i-x_j}<\eps$ for all $i,j\in[n,n+F(n)]$.
Metastability is the Kreisel no-counterexample interpretation of the Cauchy property, and by Kohlenbach's
metatheorems it can be extracted from proofs of convergence. A bound on the number of fluctuations is stronger:
it yields a rate of metastability, and it makes the limit \emph{learnable with a bounded number of mind
changes}.

For Fej\'er monotone sequences in totally bounded spaces, which include gradient descent and the proximal point
algorithm in $\R^d$, Kohlenbach, Leu\c{s}tean and Nicolae extracted rates of metastability and bounds on mind
changes governed by the modulus of total boundedness; for plain Fej\'er monotonicity in a ball of radius $b$ in
$\R^d$ the number of mind changes is of order $(8\sqrt d\,b/\eps)^d$ \cite[Theorem 5.1 and Example
2.8]{KohlenbachLeusteanNicolae2018}. The structure of gradient descent gives a bound that is linear in $D/\eps$.
Since the constant $C_d$ below may itself grow exponentially in $d$, the honest gain is that the degree in $D/\eps$
drops from $d$ to $1$; for $D/\eps$ small compared with $d$ the generic bound can be better. Throughout, $C_d$
denotes the constant in the length bound for self-contracted curves recalled below; it depends only on $d$, and for
gradient descent with step $1/L$ an explicit admissible value can be read off from the path-length bound of Gupta,
Balakrishnan and Ramdas \cite{GuptaBalakrishnanRamdas2021}, which is of order $2^{O(d^2)}$. The key fact is
geometric.

\begin{lemma}[Self-contraction \cite{GuptaBalakrishnanRamdas2021,BohmDaniilidis2022Ubiquitous}]\label{lem:selfcontracted}
Let $f$ be convex and $L$-smooth on a Hilbert space and $x_{k+1}=x_k-t_k\nabla f(x_k)$ with $0<t_k\le1/L$. Then
$\norm{x_j-x_k}\le\norm{x_i-x_k}$ for all $i\le j\le k$. The same holds for the proximal point algorithm with any
parameters \cite[Corollary 3.8]{BohmDaniilidis2022Ubiquitous} (see also
\cite{DaniilidisDavidDurandCartagenaLemenant2015}). No minimizer is needed.
\end{lemma}

\begin{proof}
For $m<k$ we have $f(x_k)\le f(x_{m+1})$, so \cref{lem:basic}(b) with $z=x_k$ gives
$\norm{x_{m+1}-x_k}\le\norm{x_m-x_k}$; chain these for $m=i,\dots,j-1$.
\end{proof}

Self-contracted curves were introduced by Daniilidis, Ley and Sabourau \cite{DaniilidisLeySabourau2010}, and
Daniilidis, David, Durand-Cartagena and Lemenant \cite[Theorem 3.3]{DaniilidisDavidDurandCartagenaLemenant2015}
proved, without any continuity assumption, that a bounded self-contracted curve in $\R^d$ has length at most
$C_d$ times its diameter; Gupta, Balakrishnan and Ramdas \cite{GuptaBalakrishnanRamdas2021} and B\"ohm and
Daniilidis \cite{BohmDaniilidis2022Ubiquitous} used this to bound the path length of gradient descent. Read through
the lens of proof mining, the length bound becomes a uniform fluctuation bound, and its failure in infinite
dimensions becomes a lower bound.

The proof of \cref{thm:E}(c) below uses the following observation.

\begin{lemma}[Finite-dimensional reflection]\label{lem:reflection}
Let $f$ be convex and $L$-smooth on a Hilbert space $\Hil$, let $(x_k)$ follow \eqref{eq:gd}, let $z$ be a
minimizer and $K\in\N$, and let $V=\operatorname{span}\{x_0,\dots,x_K,z\}$. Then $f|_V$ is convex and
$L$-smooth on $V\cong\R^{\dim V}$ with gradient $P_V\nabla f$, $z$ minimizes $f|_V$, and gradient descent for
$f|_V$ from $x_0$ produces $x_0,\dots,x_K$.
\end{lemma}

\begin{proof}
For $x,y\in V$, $\ip{\nabla f(x)}{y-x}=\ip{P_V\nabla f(x)}{y-x}$, so \eqref{eq:pair} holds for $(f|_V,P_V\nabla
f)$. The point $z\in V$ minimizes $f$ on $\Hil$, hence on $V$. For $j<K$, $\nabla f(x_j)=L(x_j-x_{j+1})\in V$, so
$P_V\nabla f(x_j)=\nabla f(x_j)$ and the two iterations agree.
\end{proof}

\begin{proposition}[Fluctuations and dimension]\label{thm:E}
Let $f$ be convex and $L$-smooth on $\R^d$ with a minimizer, $D=\dist(x_0,\argmin f)$, and $(x_k)$ given by
\eqref{eq:gd} (or by the proximal point algorithm).
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
  \item For every $\eps>0$, $(x_k)$ has at most $2C_dD/\eps$ $\eps$-fluctuations.
  \item $\Phi(\eps,F)=\iter{\tilde F}{N}(0)$, with $\tilde F(n)=n+F(n)$ and $N=\lfloor2C_dD/\eps\rfloor$, is a
  rate of metastability; it depends on $f$, $L$ and $x_0$ only through $D$.
  \item There is no dimension-free bound: no function $B\colon(0,\infty)\to\N$ satisfies, for all $d$, all convex
  $1$-smooth $f$ on $\R^d$ with a minimizer $z$, all $x_0$ and all $\eps>0$, that \eqref{eq:gd} has at most
  $B(\norm{x_0-z}/\eps)$ $\eps$-fluctuations. Likewise, no rate of metastability depends only on $\norm{x_0-z}$,
  $\eps$ and $F$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Fej\'er monotonicity every $x_k$ lies in $\bar B(z,D)$ for $z=P_{\argmin f}(x_0)$, so the orbit has
diameter at most $2D$, and by \cref{lem:selfcontracted} and \cite{DaniilidisDavidDurandCartagenaLemenant2015} its
length is at most $2C_dD$. If $i_1<j_1\le\dots\le i_N<j_N$ witness $N$ $\eps$-fluctuations, then
$\eps\le\norm{x_{i_l}-x_{j_l}}\le\sum_{i_l\le k<j_l}\norm{x_{k+1}-x_k}$, and these index ranges are disjoint, so
$N\eps\le2C_dD$.

(b) Let $n_0=0$ and $n_{l+1}=\tilde F(n_l)$. If no $n_l$ with $l\le N$ works, each interval $[n_l,n_l+F(n_l)]$
contains $i_l<j_l$ with $\norm{x_{i_l}-x_{j_l}}\ge\eps$, and $j_l\le n_{l+1}\le i_{l+1}$. These are $N+1$
$\eps$-fluctuations, contradicting (a).

(c) Bauschke, Matou\v{s}kov\'a and Reich \cite{BauschkeMatouskovaReich2004Projection}, building on Hundal
\cite{Hundal2004}, give two closed convex sets $K$, $H$ in $\ell^2$ with $0\in K\cap H$ and a point $x_0$ such
that the iterates of the averaged projection $\frac12(P_K+P_H)$ do not converge in norm. Since
$x-P_Cx=\nabla\frac12d_C^2(x)$, we have $\frac12(P_K+P_H)=I-\nabla f$ with $f=\frac14(d_K^2+d_H^2)$, a convex
function with $1$-Lipschitz gradient and $\argmin f=K\cap H\ni0$; so these iterates are \eqref{eq:gd} with $L=1$
(see the proof of \cite[Proposition 4.4]{BohmDaniilidis2022Ubiquitous}). A sequence that is not Cauchy has, for
some $\eps>0$,
infinitely many $\eps$-fluctuations. If $B$ existed, choose $K$ so large that $x_0,\dots,x_K$ contain
$B(\norm{x_0}/\eps)+1$ of them. By \cref{lem:reflection} with $z=0$, these are also the first $K+1$ iterates of
gradient descent for a convex $1$-smooth function on a space of dimension at most $K+2$ with minimizer $0$, a
contradiction. For metastability, suppose $\Phi(\eps,F,b)$ were a dimension-free rate, valid whenever
$\norm{x_0-z}\le b$. For every $\eps$ and $F$, reflect the first
$K=\Phi+\max_{n\le\Phi}F(n)$ iterates of the $\ell^2$ sequence; this shows that $\Phi$ is a rate of metastability for
the $\ell^2$ sequence itself, which is therefore Cauchy, a contradiction.
\end{proof}

That gradient descent in $\ell^2$ can fail to converge in norm, and hence admits no fluctuation bound there,
follows from \cite{BauschkeMatouskovaReich2004Projection} and the proof of
\cite[Proposition 4.4]{BohmDaniilidis2022Ubiquitous}; it is also known that
self-contracted curves in Hilbert space can have infinite length \cite{StepanovTeplitskaya2017}; the restriction to
the span of the iterates is the standard device of performance estimation
\cite{TaylorHendrickxGlineur2017}. \Cref{thm:E}(c) combines them into a finite-dimensional, quantitative statement:
the constant $C_d$ in (a) must tend to infinity, and so must any rate of metastability. An explicit
family shows how the number of fluctuations grows with the dimension.

\begin{proposition}[Staircase]\label{prop:staircase}
For every $d\ge1$ and $\eps>0$ there are a separable convex $1$-smooth function on $\R^d$ with unique minimizer
$0$ and a point $x_0$ with $\norm{x_0}=2\sqrt d\,\eps$ such that gradient descent has at least $d$
$\eps$-fluctuations. Consequently $C_d\ge\sqrt d/2$.
\end{proposition}

\begin{proof}
Let $a=2\eps$, $s_i=a2^{-i}$ and $f(x)=\sum_{i=1}^dh_{s_i}(x_i)$, where $h_s$ is the Huber function with
$h_s'(t)=\max(-s,\min(s,t))$. From $x_0=(a,\dots,a)$, gradient descent moves coordinate $i$ by $s_i$ per step and
reaches $0$ exactly at step $T_i=2^i$. During the steps $k\in[T_{i-1},T_i]$ (with $T_0=2^0=1$) only the
coordinates $j\ge i$ move, each by $a2^{i-1-j}$, so $\norm{x_{T_{i-1}}-x_{T_i}}^2=a^2\sum_{j=i}^d4^{i-1-j}\ge a^2/4$. The $d$
consecutive windows give $d$ $\eps$-fluctuations. Since all coordinates decrease monotonically, the orbit has diameter
exactly $\norm{x_0}=2\sqrt d\,\eps$, so its length is at least $d\eps$ and at most $C_d\cdot2\sqrt d\,\eps$; hence
$C_d\ge\sqrt d/2$.
\end{proof}

The lower bound $C_d\gtrsim\sqrt d$ matches the known lower bound for path lengths of gradient descent; the best
known upper bounds are of the form $2^{O(d\log d)}$ for gradient flow and for gradient descent with steps of order
$1/(L\sqrt d)$, and $2^{O(d^2)}$ for step $1/L$ \cite{GuptaBalakrishnanRamdas2021}. The gap is part of
\cref{prob:threshold}.

\Cref{lem:reflection} is the device behind performance estimation problems
\cite{DroriTeboulle2014,TaylorHendrickxGlineur2017}: the first $K$ steps of a first-order method see only a
$(K+2)$-dimensional space. \Cref{thm:E} thus makes precise, for gradient descent, a phenomenon that the proof-mining
metatheorems explain in general terms (\cref{subsec:logical-form}): bounds extracted from proofs that do not use
compactness of the ambient space are dimension-free, and bounds from proofs that do use it (the
Bolzano--Weierstrass step in \cref{thm:A}, or the length of self-contracted curves) depend on the dimension, here
necessarily. The Halpern iteration, by contrast, converges strongly in Hilbert space by a proof that uses no norm
compactness of the space (only weak sequential compactness or projections, which are available uniformly in every
Hilbert space), and accordingly it has dimension-free rates of metastability
\cite{Kohlenbach2011AdvMath,KohlenbachLeustean2012AdvMath}.

\input{convergence_limits}

%% file: convergence_limits.tex
\subsection{What gradient descent can converge to}\label{subsec:gdlimits}

\Cref{thm:A} is a uniform statement: the limit operator of gradient descent is as hard as $\lm$. Finite path length
has a second, non-uniform consequence, which locates the \emph{values} of this operator precisely. Recall from
\cref{subsec:weihrauch} the left-c.e., right-c.e.\ and d.c.e.\ reals. Ambos-Spies, Weihrauch and Zheng \cite{AmbosSpiesWeihrauchZheng2000WeaklyComputable} showed that the d.c.e.\ reals form a field and are exactly the
limits of computable sequences of rationals with finite total variation; they form a proper subclass of the
limit-computable ($\Delta^0_2$) reals, which are the possible values of $\lm$ on computable inputs.

The following corollary is a direct consequence of known results: part (b) combines self-contraction with the
characterization just quoted, and part (a) is in substance contained in the work of Zheng, Rettinger and Barmpalias
on monotonically computable reals \cite{ZhengRettingerBarmpalias2005hMonotonically} and in Neumann's constructions
\cite[Corollary 3.18]{Neumann2015LMCS}. We state it because it gives a sharp answer to a natural question about
gradient descent that, as far as we know, has not been asked.

\begin{corollary}[The limits of gradient descent]\label{thm:F}
Call an instance $(f,g,L,x_0)$ of \eqref{eq:gd} computable if $f$, $g$ and $x_0$ are computable, $L$ is
rational, and $f$ has a minimizer.
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
  \item In dimension $1$, the limits of gradient descent on computable instances are exactly the reals that are
  left-c.e.\ or right-c.e.
  \item In every dimension $d$, every coordinate of the limit of a computable instance is d.c.e.
  \item In every dimension $d\ge2$, every d.c.e.\ real is the first coordinate of the limit of a computable
  instance.
\end{enumerate}
Every computable instance has a computable minimizer, while the limit may be non-computable.
\end{corollary}

The step size matters in (b): if $L$ is allowed to be a non-computable real, the limit can be far more complex. For
instance, for $f(x)=\frac12((x_1)_+)^2+\frac1{10}((x_1+2x_2)_+)^2$ and $x_0=(1,1)$, every $L$ in $[1+5^{-1/2},8/5]$
is admissible and the limit has first coordinate $\frac25-\frac4{5L}$, which has the Turing degree of $L$.

\begin{proof}
(a) In dimension one $T=I-\frac1Lg$ is nondecreasing, so the iterates are monotone, and a computable monotone
sequence of computable reals has a left-c.e.\ or right-c.e.\ limit. Conversely, let $\alpha$ be left-c.e.\ and
fix rationals $c<\alpha$ and $\lambda>\alpha-c$. Then $\alpha=c+\lambda\sup_sy_s$ for a computable nondecreasing
sequence of rationals $y_s\in[0,1)$. With $f_y$ from \eqref{eq:fy}, the function
$\varphi(u)=\lambda^2f_y((u-c)/\lambda)$ is convex with $2$-Lipschitz derivative, and gradient descent with step
$1/2$ from $u_0=c$ satisfies $u_k=c+\lambda x_k$, where $x_k$ is gradient descent for $f_y$ from $0$. So
$u_k\to c+\lambda\sup_sy_s=\alpha$. Right-c.e.\ reals are handled by $u\mapsto-u$.

(b) By \cref{lem:selfcontracted} and the length bound for self-contracted curves
\cite{DaniilidisDavidDurandCartagenaLemenant2015}, the iterates have finite length. Replacing each coordinate $x_k^{(i)}$ by a rational
$r_k$ with $\abs{r_k-x_k^{(i)}}<2^{-k}$ gives a computable sequence of rationals with finite total variation and
the same limit, so the limit is d.c.e.\ \cite{AmbosSpiesWeihrauchZheng2000WeaklyComputable}.

(c) Write $a=A-B$ with $A,B$ left-c.e. Let $\varphi$ be a one-dimensional instance from (a) with limit $\frac53A$,
and $\psi$ one with limit $-\frac54B$, both with $2$-Lipschitz derivative. The matrix
$Q=\frac15\begin{psmallmatrix}3&4\\4&-3\end{psmallmatrix}$ is orthogonal and $Q^2=I$. Let
$F(x)=\varphi(u)+\psi(v)$, where $(u,v)=Qx$. Then $F$ is convex with $2$-Lipschitz gradient, and since an
orthogonal change of variables commutes with \eqref{eq:gd} and a separable function decouples, gradient descent
for $F$ from $x_0=Q(u_0,v_0)$ converges to $Q(\frac53A,-\frac54B)$, whose first coordinate is
$\frac15(3\cdot\frac53A-4\cdot\frac54B)=A-B$. For $d>2$, add $\frac12\norm{\cdot}^2$ in the remaining coordinates.

Finally, a computable instance with a minimizer has one in some rational box $B$; the restriction of $f$ to $B$ is
a computable convex function whose minimizers are minimizers of $f$, so \cref{prop:cmin-weihrauch} gives a
computable minimizer. The instance from (a) built from a non-computable left-c.e.\ real has a non-computable limit,
while $\argmin f_y\ni1$.
\end{proof}

\Cref{thm:F} separates the two faces of \cref{thm:A}. Uniformly, the limit operator of gradient descent is as hard
as $\lm$; but on computable inputs its values are confined to the d.c.e.\ reals, a class strictly below the
limit-computable ones, and the reason is geometric: self-contracted orbits have finite length. In Hilbert space
orbits need not have finite length, and whether the restriction persists for norm-convergent instances is
\cref{prob:hilbert-limits}. Combined with \cref{thm:E}(a), the corollary also says that for gradient descent in
$\R^d$ the passage from the computable data to the limit costs at most two monotone limits per coordinate, with at
most $2C_dD/\eps$ changes of mind at precision $\eps$.

%% file: proofmining.tex
\section{Proof mining: uniformity as complexity}\label{sec:proofmining}

Reverse mathematics tells us which convergence statements \emph{cannot} come with computable rates.
Proof mining tells us what \emph{can} be extracted anyway, and how. This section is a guide to the parts of
Kohlenbach's program that concern optimization; for full accounts see
\cite{Kohlenbach2008APT,Kohlenbach2019ICM,Kohlenbach2023Kreisel}.

\subsection{The logical form of a complexity bound}\label{subsec:logical-form}

A typical worst-case bound of first-order convex optimization reads: for every Hilbert space $\Hil$, every convex
$L$-smooth $f$ on $\Hil$, every $x_0$ and every minimizer $x^\ast$ with $\norm{x_0-x^\ast}\le D$, and every
$\eps>0$, there is $k$ with $f(x_k)-f(x^\ast)<\eps$; moreover $k\le N(L,D,\eps)$. The first half is a
$\forall\exists$ statement over an abstract Hilbert space. The general logical metatheorems of Kohlenbach and
Gerhardy--Kohlenbach \cite{Kohlenbach2005TAMS,GerhardyKohlenbach2008TAMS} say that whenever such a statement
is proved in a suitable formal system (roughly: classical analysis in all finite types with an abstract Hilbert
space added as a base type, plus dependent choice, but without axioms that make the space compact or separable),
the second half follows automatically, with a bound $N$ that depends only on majorants of the data: here $L$,
$D$ and $\eps$. Three features of optimization practice, long known from the theory of oracle complexity, are thus
\emph{explained} by logic.
\begin{enumerate}[nosep,label=(\roman*)]
  \item \emph{Dimension-freeness.} Bounds do not depend on the dimension, because the abstract space has none.
  \item \emph{Oracle-model uniformity.} Bounds do not depend on $f$ beyond its constants, which is the
  premise of the oracle complexity theory of Nemirovski and Yudin \cite{NemirovskyYudin1983}.
  \item \emph{Independence of the solution.} Bounds depend on $x^\ast$ only through $D$.
\end{enumerate}
The metatheorems also indicate where their uniformity guarantee stops: if the proof uses compactness of the space
(the Bolzano--Weierstrass step in \cref{thm:A}), the extracted bound depends on a modulus of total boundedness, and
if the statement is $\Pi^0_3$ (convergence), the extractable content is a rate of metastability. Metatheorems give
sufficient conditions and cannot by themselves show that a better bound is impossible; \cref{thm:A,thm:E} show that,
for gradient descent, both limits are genuine.

\Cref{lem:reflection} is a complement. Performance estimation problems
\cite{DroriTeboulle2014,TaylorHendrickxGlineur2017} compute exact worst cases of $K$ steps of a first-order method
by optimizing over Gram matrices of size $K+2$; they are exact for every dimension at least $K+2$, because the
iterates of a first-order method span a small subspace. Logically, this is a \emph{finite-dimensional reflection
principle} for first-order methods: if some instance in a Hilbert space violates a property of the first $K$ steps,
then some instance in dimension $K+2$ violates it. Metatheorems explain why bounds are dimension-free; reflection
explains why the worst cases can be computed in finite dimension, and (\cref{thm:E}(c)) why infinite-dimensional
pathologies leave finite-dimensional traces.

\subsection{A case study: rates for Halpern and Krasnosel'ski\u{\i}--Mann iterations}\label{subsec:halpern}

The history of rates for the two basic fixed-point iterations shows how the two communities have interacted.

\emph{Krasnosel'ski\u{\i}--Mann.} For $x_{n+1}=(1-\lambda_n)x_n+\lambda_nTx_n$ with $T$ nonexpansive on a bounded
convex set $C$ of a normed space, Baillon and Bruck \cite{BaillonBruck1996} proved
$\norm{x_n-Tx_n}\le\diam(C)/\sqrt{\pi\lambda(1-\lambda)n}$ for constant $\lambda$, and conjectured a bound of
the form $\kappa\diam(C)/\sqrt{\sum_{i\le n}\lambda_i(1-\lambda_i)}$ for general steps.
Kohlenbach \cite{Kohlenbach2001NFAO,Kohlenbach2003JMAA} extracted from a proof of Borwein, Reich and Shafrir a
rate of asymptotic regularity for general steps that depends on $C$ only through a bound on its diameter and is
independent of $x_0$ and $T$ (exponential in $1/\eps$). For general steps in Banach spaces this was the only known
rate until Cominetti, Soto and Vaisman \cite{CominettiSotoVaisman2014} proved the Baillon--Bruck conjecture
with $\kappa=1/\sqrt\pi$, crediting the uniformity to proof mining; the constant is sharp
\cite{BravoCominetti2018}.

\emph{Halpern.} For $x_{n+1}=\beta_nu+(1-\beta_n)Tx_n$, the first rate of asymptotic regularity was obtained
by proof mining (Leu\c{s}tean \cite{Leustean2007JUCS}, exponential in $1/\eps$), improved to a quadratic rate by
Kohlenbach \cite{Kohlenbach2011AdvMath} and Kohlenbach--Leu\c{s}tean \cite{KohlenbachLeustean2012AdvMath} together with
uniform rates of metastability for the strong convergence. (In this subsection a rate is called linear or quadratic
according to the dependence of the number of iterations on $1/\eps$; a linear rate means $\norm{x_k-Tx_k}=O(1/k)$, not
geometric convergence.) A linear rate was then found by Sabach and Shtern
\cite{SabachShtern2017}, the tight bound $\norm{x_k-Tx_k}\le2\norm{x_0-x^\ast}/(k+1)$ in Hilbert space by Lieder
\cite{Lieder2021} using performance estimation, and the optimal rate over all Mann-type iterations in normed spaces
by Contreras and Cominetti \cite{ContrerasCominetti2023}. Lieder notes explicitly that the first result of this
type came from proof mining; conversely, the Sabach--Shtern lemma was imported back into proof mining to obtain
linear rates in $W$-hyperbolic spaces \cite{ChevalKohlenbachLeustean2023,ChevalLeustean2024MathComp}.

The pattern is instructive. Logical methods reliably deliver \emph{uniformity} and \emph{first} bounds, often in
generality (normed or geodesic spaces, general step sizes) that the optimization literature reaches later.
Optimization methods (potential functions, performance estimation) deliver \emph{optimal constants}. The two are
complementary, and they meet in the dimension-freeness of the bounds: the metatheorems predict it, and
performance estimation exploits it by computing worst cases in dimension $K+2$.

\input{proofmining_fejer}

\subsection{The origins: best approximation}\label{subsec:approx}

Proof mining began, in part, with optimization. Best Chebyshev approximation by polynomials of degree $\le n$
is a convex minimization problem with a unique solution, and the classical uniqueness proofs are ineffective.
Kohlenbach \cite{Kohlenbach1993Chebycheff,Kohlenbach1993NFAO} extracted from them explicit moduli of
uniqueness, which are uniform a priori estimates for the constants of strong unicity, improving the known estimates
of Bridges by a factor $n$ in the exponent; Kohlenbach and Oliva \cite{KohlenbachOliva2003APAL} carried out the
analysis for $L^1$-approximation. In both cases the extracted moduli have the optimal dependence on $\eps$
\cite{Kohlenbach2023Kreisel}. In the language of \cref{thm:B}, these are moduli of uniqueness for specific convex
programs. A modulus of uniqueness $\delta$ turns any rate for the objective values into a rate for the iterates: if
$f(x_k)-f^\ast\le r(k)$ and $r(k)<\delta(\eps)$, then $\norm{x_k-x^\ast}<\eps$; \cref{thm:B}(b) is the special
case of gradient descent.

%% file: proofmining_fejer.tex
\subsection{Fej\'er monotonicity, regularity and metastability}\label{subsec:fejer}

Most convergence proofs in convex optimization have the same skeleton: the iterates are Fej\'er monotone with
respect to the solution set, some residual tends to zero, and a compactness or regularity argument finishes the
proof. Proof mining has analysed this skeleton once and for all. Kohlenbach, Leu\c{s}tean and Nicolae extracted
uniform rates of metastability for (generalized) Fej\'er monotone sequences whenever the convergence proof uses
compactness, covering the proximal point algorithm and iterations of firmly nonexpansive, asymptotically
nonexpansive and strictly pseudo-contractive maps in $W$-hyperbolic spaces \cite{KohlenbachLeusteanNicolae2018}.
Kohlenbach, L\'opez-Acedo and Nicolae showed that a modulus of regularity turns the same skeleton into a rate of
convergence, and conversely that a uniform rate of convergence yields a modulus of regularity
\cite{KohlenbachLopezAcedoNicolae2019}; Pischke extended this to a general notion of Fej\'er monotonicity
\cite{Pischke2025Optim}, and Kohlenbach and Pinto revisited it recently \cite{KohlenbachPinto2026JCA}. In this
light, \cref{thm:B} is the specialization to gradient descent of a general theorem, and \cref{thm:E}
is a case where the specific geometry of an algorithm beats the general bound in its dependence on $D/\eps$: for
gradient descent in $\R^d$ the number of fluctuations is linear in $D/\eps$, whereas the general compactness-based
bound is of order $(8\sqrt d\,D/\eps)^d$.

Proof mining has also produced explicit rates for many specific methods: Halpern-type proximal point algorithms
\cite{Kohlenbach2020JNCA,LeusteanPinto2021COAP,Kohlenbach2022OptimLett}, the proximal point algorithm in uniformly
convex spaces \cite{Kohlenbach2021JCA}, abstract proximal point algorithms \cite{LeusteanNicolaeSipos2018JOGO},
multi-parameter and viscosity schemes \cite{DinisPinto2021JCA,KohlenbachPinto2022JMAA}, inconsistent feasibility
problems \cite{Sipos2022OptimLett}, subgradient methods for equilibrium problems \cite{PischkeKohlenbach2022NumAlg},
set-valued monotone and accretive operators, for which new logical metatheorems were needed
\cite{Pischke2024JML,KohlenbachPischke2023PTRSA}, and continuous-time quasi-Fej\'er monotone dynamical systems such
as gradient flows \cite{FreundPischke2026QuasiFejerDynamical}.

\subsection{Stochastic optimization}\label{subsec:stochastic}

Stochastic approximation is the newest frontier. Its convergence theorems rest on the Robbins--Siegmund theorem for
almost-supermartingales, which implies Doob's convergence theorem and therefore admits no computable rates in
general. Neri and Powell gave a quantitative Robbins--Siegmund theorem with explicit, learnable rates of uniform
(metastable) convergence \cite{NeriPowell2026AAP}, building on their analysis of crossings and fluctuations of
stochastic processes \cite{NeriPowell2025TAMSB}. Neri, Pischke and Powell turned this into an abstract effective
convergence theorem for stochastic approximation, covering Dvoretzky's theorem and stochastic quasi-Fej\'er monotone
sequences \cite{NeriPischkePowell2025abstract}, and into generalized fluctuation bounds under compactness
\cite{NeriPischkePowell2026fluct}. Pischke and Powell obtained linear rates of asymptotic regularity for stochastic
Halpern and Krasnosel'ski\u{\i}--Mann schemes and translated them into oracle complexity bounds
\cite{PischkePowell2026JOTA}; see \cite{NeriPischke2025FMS} for an overview of proof mining in probability theory. The
logical classification of the underlying almost-sure convergence theorems is still open (\cref{prob:stochastic}).

%% file: duality.tex
\section{Duality and certificates}\label{sec:duality}

Duality theorems assert the existence of a \emph{certificate}: a dual solution, a separating hyperplane, a vertex
cover, a cut. They are, formally, existence theorems, and the existence of a certificate behaves like the existence
of an optimal solution: cheap in finite dimensions, expensive when the certificate is an infinite object chosen
among infinitely many candidates.

\subsection{Finite-dimensional duality}\label{subsec:lp}

Finite linear programming is the base case. With real data it is not computable in any uniform sense: solving a
bounded feasible system of linear inequalities, and finding a Nash equilibrium of a bimatrix game, are both Weihrauch
equivalent to $\pr{AoUC}^\ast_{[0,1]}$, the finite parallelization of all-or-unique choice (for linear
inequalities \cite[Theorems 37 and 38]{Pauly2010Nash} with \cite[Proposition 7.60]{BrattkaGherardiPauly2021}; for
Nash equilibria \cite[Corollary 40]{Pauly2010Nash} and \cite[Theorem 8.5]{BrattkaGherardiPauly2021}), and no
Banach--Mazur computable map produces
maximizers of linear programs with computable data \cite{LeeBocheKutyniok2023}. In Bishop's constructive
mathematics, Farkas' lemma as an exclusive alternative is equivalent to $\LPO$ \cite{BergerSvindland2022Farkas}.
Classical reverse mathematics is kinder. We did not find the following statement in the literature.

\begin{theorem}\label{thm:lp-rca}
$\RCA$ proves linear programming strong duality: for all $m,n$ and all real $A\in\R^{m\times n}$, $b\in\R^m$,
$c\in\R^n$, if $\{x\ge0:Ax\le b\}$ and $\{y\ge0:A^\top y\ge c\}$ are nonempty, then there are $x^\ast$ and $y^\ast$
in them with $c^\top x^\ast=b^\top y^\ast$. Consequently $\RCA$ proves von Neumann's minimax theorem for real
matrix games of every size.
\end{theorem}

\begin{proof}[Proof sketch]
\Cref{app:lp} gives the details.
Write the primal in equality form with slack variables, $[A\ I]\,(x,s)=b$. First obtain the signs of the $b_i$ (by
the comprehension step described below) and multiply the rows with $b_i<0$ by $-1$; Phase~I then adds $m$ artificial
variables and minimizes their sum. For each phase let $M$ be the bordered matrix formed by the constraint matrix
of that phase, the right-hand side, and the cost row of that phase. For a basis $B$, every entry of the simplex
tableau, including the reduced costs and the objective value, is a quotient $\mu/\Delta_B$ of minors of $M$, where
$\Delta_B\neq0$ is the basis determinant. Every test that the two-phase simplex method with Bland's rule
\cite{Bland1977} performs is therefore the sign of a minor, or of an expression $\mu_1\mu_2-\mu_3\mu_4$ in minors
(a ratio test, after multiplying out positive denominators; ties are tests ``$=0$''). Let $(v_i)_{i<N}$ be the finite list
of all these reals, for both phases; its length $N$ is bounded by an explicit function of $m$ and $n$.

The only non-constructive step is the following. The reals $v_i$ are computed from the data by explicit
polynomial expressions, so the sequence $(v_i)_{i<N}$ exists in $\RCA$ and ``$v_i>0$'' is $\Sigma^0_1$
uniformly in $i$. By bounded $\Sigma^0_1$ comprehension, which is provable in $\RCA$ \cite[II.3]{Simpson2009SOSOA}, the
finite sets $\{i<N:v_i>0\}$ and $\{i<N:v_i<0\}$ exist, so $\RCA$ has the complete sign pattern $\sigma$ of
$(v_i)$ as a finite object. The simplex method can now be run symbolically on $\sigma$: each tableau is represented
by its basis, and each decision is read off $\sigma$. Because $\sigma$ is the true sign pattern, this symbolic run is
a genuine run of the simplex method on the real data. Bland's anticycling argument is a finite combinatorial argument
about the run, valid in every ordered field and formalizable with $\Sigma^0_1$ induction, so each phase stops after at
most $\binom{n+2m}{m}$ pivots. At the end of Phase~I the optimal value is $0$, since the primal is feasible, and
artificial variables that remain basic at level zero are pivoted out, which is possible because $[A\ I]$ has rank
$m$. Phase~II cannot report unboundedness, since by weak duality any dual feasible $y$ bounds the objective. So it
stops at an optimal basis $B$, where Cramer's rule gives $x^\ast$ and $y^{\ast\top}=c_B^\top B^{-1}$ as explicit
quotients of minors with non-zero denominators. Non-negative reduced costs say that $y^\ast$ is dual feasible, and
$c^\top x^\ast=c_B^\top B^{-1}b=b^\top y^\ast$ is an algebraic identity between explicitly given reals. Nothing
beyond $\Sigma^0_1$ induction and bounded $\Sigma^0_1$ comprehension is used. For the minimax theorem, shift the
payoff matrix by a rational constant that makes all entries positive and use the standard linear programming
formulation of the game; the reduction is uniform in the size.
\end{proof}

The proof makes the three calibrations of finite duality fit together. Reverse mathematics, which has classical
logic, obtains the finitely many signs it needs for free; constructive mathematics must assume them (whence
$\LPO$); and the Weihrauch degree measures how much discontinuous information about signs a uniform algorithm
needs, which is a finite parallelization of a principle strictly below $\LPO$. We expect that the same method,
applied to Lemke--Howson pivoting \cite{LemkeHowson1964} with lexicographic degeneracy resolution, shows that $\RCA$
proves the existence of Nash equilibria of bimatrix games of every size, but we have not written out the details. For
games with three or more players,
whose equilibria can be irrational algebraic numbers of high degree, \cref{prop:tarski} gives the statement for
each fixed format, the uniform statement is provable in $\WKL$ via Brouwer's theorem, and the exact strength is
open (\cref{prob:uniform-n}). Berger and Svindland note that their constructive separation theorem and fundamental
theorem of asset pricing can also be proved in $\RCA$ \cite[Remark 2]{BergerSvindland2016FTAP}.

\subsection{Separation and Hahn--Banach}\label{subsec:separation}

In infinite dimensions, certificates of optimality are continuous linear functionals, and their existence is
the Hahn--Banach theorem. Over $\RCA$, the Hahn--Banach theorem for separable Banach spaces (with
$\norm{\tilde f}\le1$, not $=\norm f$) is equivalent to $\WKL$ \cite{BrownSimpson1986}, and so are the separation of
an open convex set from a disjoint separably closed convex set and the strict separation of two disjoint open
convex sets \cite[Theorem 4.4]{HumphreysSimpson1999}. Strict separation of a compact convex set from a disjoint
separably closed convex set is equivalent to $\ACA$, already in $\R^2$ \cite[Theorem 5.1]{HumphreysSimpson1999}:
the difficulty is not the dimension but the coding: $\RCA$ cannot prove that a set given as the closure of a
sequence is closed in the coded sense, and this is where arithmetical comprehension enters. The existence of the norm of a functional, which is the value of an optimization problem, is
again $\ACA$ \cite[Theorem 13.4]{AvigadSimic2006}. In the Weihrauch lattice the Hahn--Banach theorem is equivalent to
$\WKLp$ \cite{GherardiMarcone2009,BrattkaGherardi2011JSL}, and in Bishop's mathematics it is equivalent to $\LLPO$
\cite{Ishihara1990HahnBanach}.

These results resonate with a familiar experience in convex analysis: duality theorems are cheap when a constraint
qualification provides an interior point (open sets, Slater's condition) and delicate when it does not. We
conjecture that the logical counterpart of this experience is the gap between $\WKL$ and $\ACA$ that the separation
theorems exhibit; making this precise for Lagrange and Fenchel duality is \cref{prob:duality}.

\subsection{Infinite combinatorial optimization}\label{subsec:combinatorial}

Combinatorial optimization on countable structures provides the highest calibrations of all, and the most
instructive. \Cref{tab:combinatorial} collects them.

\begin{table}[t]
\centering
\small
\begin{tabularx}{\linewidth}{@{}Xll@{}}
\toprule
Principle (countable version) & Strength over $\RCA$ & Source \\
\midrule
Matroid basis, decidable dependence (greedy algorithm) & $\RCA$ & \cite{HirstMummert2017} \\
Hall's theorem, bounded marriage problems & $\WKL$ & \cite{Hirst1990} \\
Hall's theorem, each boy knows finitely many girls & $\ACA$ & \cite{Hirst1990} \\
Hall's theorem under the $B$-bounded Hall condition & $\RCA$ (sequential: $\ACA$) & \cite{FujiwaraHiguchiKihara2014} \\
Dilworth's theorem (width $k$), Mirsky's theorem & $\WKL$ & \cite{Hirst1987,CenzerRemmel2005} \\
Stable marriage: highly bounded and effectively listed / listed / ordered & $\WKL$ / $\ACA$ / $\ATR$ & \cite{CenzerRemmel2005} \\
Shortest paths; minimum spanning trees (bounded weight) & $\ACA$ & \cite{CloteHirst1998} \\
Bases of countable vector spaces; e-matroid bases & $\ACA$ & \cite{FriedmanSimpsonSmith1983,HirstMummert2017} \\
Perfect matchings (Steffens), locally finite / bounded & $\ACA$ / $\WKL$ & \cite{FloodJuraLevinMarkkanen2022} \\
K\H{o}nig's duality theorem (bipartite graphs) & $\ATR$ & \cite{AharoniMagidorShore1992,Simpson1994} \\
Extended K\H{o}nig duality; extended Menger theorem & $\PiCA$ & \cite{AharoniMagidorShore1992,Shafer2012} \\
Menger's theorem (countable graphs) & between $\ATR$ and $\mathsf{TLPP}_0$ & \cite{Shafer2012,Towsner2013} \\
\bottomrule
\end{tabularx}
\caption{Reverse mathematics of combinatorial optimization on countable structures.}
\label{tab:combinatorial}
\end{table}

Three features of the table deserve comment. First, the role of a \emph{bounding function} (a function bounding
the neighbours of each vertex, or the preferences of each agent) is exactly the role of compactness in analysis:
with it, existence is $\WKL$; without it, $\ACA$. Second, for matchings the step from $\ACA$ to $\ATR$ happens at
\emph{duality}: Hall's theorem asserts only a matching, while K\H{o}nig's theorem asserts a matching and a cover that
certify each other, and Aharoni, Magidor and Shore built a computable bipartite graph all of whose K\H{o}nig covers
are above every computable iterate of the Turing jump \cite{AharoniMagidorShore1992}. In the Weihrauch lattice,
K\H{o}nig's theorem is arithmetically equivalent to the two-sided problem $\pr{ATR}_2$ \cite[Section 9]{Goh2019KDT}. A
primal--dual pair is a far more rigid object than either half. (Stable marriage reaches $\ATR$ as well, but only in
its ``ordered'' form, which encodes the comparability of well-orderings \cite{CenzerRemmel2005}.) Third,
the greedy algorithm is the combinatorial analogue of convexity: when it applies (matroids with decidable
dependence), existence costs nothing.

Several natural cells are empty: countable max-flow/min-cut \cite{AharoniBergerGeorgakopoulosPerlsteinSpruessel2011},
matroid intersection for countable matroids \cite{Joo2021}, and the exact strength of Menger's theorem, which
is open \cite{Shafer2012,Towsner2013}. Each of them generalizes K\H{o}nig's theorem, so any formalization strong
enough to imply it is at least $\ATR$.

%% file: feasible.tex
\section{The feasible world: bounded arithmetic, TFNP and proof systems}\label{sec:feasible}

Second-order arithmetic measures infinitary content. For finite optimization problems the right yardstick is
complexity, and the logical counterpart is bounded arithmetic, where Cook's program of \emph{bounded reverse
mathematics} pairs complexity classes with weak theories and propositional proof systems
\cite{CN10,Ngu08}. The correspondences in this section are tighter than in second-order arithmetic: they identify
classes of search problems with exactly the existence principles that a theory can prove.

\subsection{Local optimality is the strength of \texorpdfstring{$T^1_2$}{T12}}\label{subsec:pls}

A local search problem asks for a local optimum of a cost function over a neighbourhood structure, both given by
polynomial-time algorithms. Johnson, Papadimitriou and Yannakakis \cite{JPY88} collected these problems into the
class $\PLS$. The principle ``every finite optimization problem has a local optimum'' is a $\forall\Sigma^b_1$
statement provable in Buss's theory $T^1_2$, which has induction for $\NP$ properties, and Buss and Kraj\'i\v{c}ek
proved the converse: the $\Sigma^b_1$-definable multifunctions of $T^1_2$ are exactly the projections of $\PLS$
problems \cite{BK94}; equivalently, the $\NP$ search problems provably total in $T^1_2$ are exactly those reducible
to $\PLS$. Beckmann and Buss extended this up the hierarchy, characterizing, for $1\le i\le k+1$, the
$\Sigma^b_i$-definable multifunctions of $T^{k+1}_2$ by local search over $\Pi^p_k$-definable feasible sets
\cite{BB09}, and
Ko\l{}odziejczyk, Nguyen and Thapen characterized the $\NP$ search problems provably total in the weak second-order
theory $V^1_2$ by an exponentially blown-up local improvement principle \cite{KNT11}. In this precise sense, \emph{local optimality is the
existence principle of $T^1_2$}, just as compactness is the existence principle of $\WKL$. A global optimum, by
contrast, cannot in general be recognized in polynomial time, so, unless $\mathsf P=\NP$, finding one is not an $\NP$
search problem.

Feasible versions of real analysis exist as well. Ferreira's theory $\mathsf{BTFA}$ and its extension by a form of
weak K\H{o}nig's lemma for trees given by bounded formulas have the polynomial-time functions as their provably total
functions \cite{Fer94}, and $\mathsf{BTFA}$ proves the intermediate value theorem, so that its real numbers form a
real closed field \cite{FF02}.

\subsection{Continuous local search and gradient descent}\label{subsec:cls}

The continuous analogue of $\PLS$ is the class $\CLS$ of Daskalakis and Papadimitriou \cite{DP11}, designed to
capture problems solvable by gradient-type local improvement, such as finding stationary points of smooth
functions. Fearnley, Goldberg, Hollender and Savani proved that $\CLS=\PPAD\cap\PLS$, and that finding an
$\eps$-KKT point of a $C^1$ function with Lipschitz gradient on $[0,1]^2$, given by arithmetic circuits, is complete
for this class, as are the problems of finding approximate fixed points of gradient descent
\cite[Theorems 5.1 and 6.1]{FGHS21}. Even KKT points of quadratic programs over $[0,1]^n$ are $\CLS$-complete
\cite{FGHS24}. Two neighbouring results calibrate the surroundings: approximate local min-max points of
nonconvex--nonconcave smooth functions on polytopes are $\PPAD$-complete \cite{DSZ21}, like Brouwer fixed points and
Nash equilibria \cite{Pap94,DGP09,CDT09}; and approximate second-order stationary points are $\PLS$-complete on the
square according to a recent preprint \cite{KPP26}.

The finite and the computable worlds agree in dimension one, where KKT points are found by bisection on the
derivative. In the computable world the analogue of the KKT problem is exact rather than approximate, and in dimension
one it is as easy as finding a zero:
$\KKT_1\seqv\IVT$ (\cref{prop:kkt1}). Whether the exact KKT problem stays strictly below the Brouwer problem in higher
dimensions, as $\CLS$ is believed to stay strictly below $\PPAD$, is \cref{prob:kkt}.

\subsection{Proof systems as optimization methods}\label{subsec:proofsystems}

Most classical $\TFNP$ classes now have characterizations by propositional proof systems in the black-box (query)
model, the main exceptions being $\mathsf{PPP}$ and $\mathsf{UEOPL}$: $\PLS$ corresponds to Resolution (of
polylogarithmic width), $\PPA$ to Nullstellensatz over $\mathbb F_2$, $\PPAD$ to unary Nullstellensatz, $\PPADS$ to
unary Sherali--Adams, and $\mathsf{EOPL}=\PLS\cap\PPAD$ to Reversible Resolution with Terminals, whose power is that of
Resolution and unary Nullstellensatz together \cite{GHJMPRT22,GHJMPRT-CCC22,BKT14,GKRS19}. Since gradient descent is
complete for $\CLS=\PLS\cap\PPAD$ in the white-box model \cite{FGHS21}, Reversible Resolution with Terminals is the
natural proof-system counterpart of gradient descent, with the caveat that the two results live in different models.
In the other direction, optimization algorithms \emph{are} proof systems:
\begin{itemize}[nosep,leftmargin=1.5em]
\item \emph{Cutting planes.} Chv\'atal's closure of a polytope under rounded linear combinations \cite{Chv73} is a
proof system for integer infeasibility \cite{CCT87}. Pudl\'ak proved exponential lower bounds for it by
interpolation with monotone real circuits \cite{Pud97}.
\item \emph{Branch and cut.} The Stabbing Planes system formalizes branch-and-cut \cite{BFIKPPR18}. Dadush and Tiwari
showed that Tseitin formulas have quasi-polynomial cutting-plane refutations and bounded the coefficients needed in
branching proofs \cite{DT20}, and Fleming et al.\ proved the first exponential lower bounds for Stabbing Planes with
bounded coefficients \cite{FGIPRTW21}. The proof system that certifies the dominance reasoning of pseudo-Boolean
optimization solvers simulates the quantified propositional proof system $G_1$ \cite{KT24dominance}.
\item \emph{Sum of squares.} The Positivstellensatz proof system of Grigoriev and Vorobjov \cite{GV01} is the proof
system behind the Lasserre and Parrilo hierarchies for polynomial optimization \cite{Las01,Par03}; its degree lower
bounds \cite{Gri01,Sch08} yield integrality gaps for the sum-of-squares hierarchy, and its bit complexity is subtle
\cite{ODo17,RW17,BS14}.
\end{itemize}

The last item closes a circle with \cref{sec:proofmining}. Artin's solution of Hilbert's 17th problem is
non-constructive; Kreisel's analysis of it, which gave primitive recursive degree bounds, is one of the founding
examples of his program of ``unwinding'' proofs, from which proof mining descends, and Daykin gave another
constructive proof. Lombardi, Perrucci and Roy pushed this line to an elementary recursive bound (a tower of five
exponentials) for the Positivstellensatz \cite{LPR20}, explicitly by turning proofs into certificates. Effective
degree bounds for certificates of positivity are the logical side of a question that is central for sum-of-squares
hierarchies: how high a level is needed to certify a given bound.

Finally, weak theories prove the correctness of classical optimization algorithms. Le and Cook formalized in the
polynomial-time theory $\mathsf{VPV}$ Hall's and Berge's theorems, weak duality for weighted bipartite matching, the
min-max characterization of maximum-weight matchings, and a version of the Hungarian algorithm \cite{LC12};
Fern\'andez and Soltys proved K\H{o}nig's min-max theorem, and with it the finite theorems of Menger, Hall and
Dilworth, in a weak theory of linear algebra \cite{FernandezSoltys2013}. We found no formalization of general linear
programming duality in bounded arithmetic; \cref{thm:lp-rca} suggests that a theory able to reason about
determinants, such as those of Soltys and Cook \cite{SoltysCook2004} or of Tzameret and Cook \cite{TC21}, is the
natural candidate.

%% file: synthesis.tex
\section{Synthesis and open problems}\label{sec:synthesis}

\Cref{tab:atlas} collects the calibrations discussed in this paper in one place.

\input{atlas}

\subsection{Five principles, revisited}

\paragraph{P1. Convexity and tameness substitute for compactness.}
Compactness is what makes general existence theorems cost $\WKL$: the extreme value theorem, Brouwer's fixed point
theorem, the Hahn--Banach theorem. Convexity makes existence cheap again (\cref{thm:convex-rca}), for a reason
that is visible in the proof: a convex function cannot hide a minimizer behind a local maximum, so a
one-dimensional search never has to backtrack. In dimension one this is a complete answer; in higher dimensions
we need a modulus of uniform continuity, and whether convexity provides it in $\RCA$ is open
(\cref{prob:uniform-n}). Tameness makes it cheap for a different reason: fixed-format
semialgebraic statements follow from finitely many algebraic axioms (\cref{prop:tarski}). The same phenomena appear
in Bishop's constructive mathematics, where convexity replaces the fan theorem
\cite{BergerSvindland2016Infima,BergerSvindland2018Fan,BergerSvindland2019UniqueMin}, in Weihrauch complexity, where
convex choice sits strictly below closed choice \cite{LeRouxPauly2015LMCS,KiharaPauly2019TAMC}, and in combinatorial
optimization, where the greedy algorithm makes matroid bases free \cite{HirstMummert2017}.

\paragraph{P2. Selection is the price of convergence.}
\Cref{thm:A,thm:D} show that what costs $\ACA$ is not existence but commitment. The limit of a convergent method
is a realizer of convex minimization, a function of the data and the starting point; finding \emph{some} minimizer
is non-uniformly computable, but the realizers computed by gradient descent in dimension one and by anchored methods
in every dimension select the projection of the starting point or anchor onto the solution set, and this selection is
$\lm$-hard (\cref{thm:A,thm:D}; Neumann \cite{Neumann2015LMCS} proved this for projections and for a large class of
fixed-point iterations). This explains why the strength of convergence theorems does not depend on whether the
algorithm is a descent method, a fixed-point iteration or an anchored scheme: each of them makes a choice of this
kind, at least on one-dimensional instances. The same pattern
appears in existence theorems that ask for an extremal solution: Peano's theorem is $\WKL$, but Osgood's maximal
solution is $\ACA$ \cite{Simpson1984}.

\paragraph{P3. Uniqueness and regularity are computational resources.}
A unique minimizer is computable, and so is a rate (\cref{thm:B}). A modulus of uniqueness or regularity is a
uniform rate. This is Kohlenbach's observation for best approximation \cite{Kohlenbach1993Chebycheff}, and it is
the logical content of the many ``error bound implies convergence rate'' theorems of optimization: the error bound
is a modulus of regularity, and the theorem is its quantitative unwinding. (\Cref{thm:B}(b) applies the modulus once;
the familiar geometric rates come from applying a linear modulus repeatedly along the iteration.) Conversely, a uniform
rate of convergence yields a modulus of regularity \cite{KohlenbachLopezAcedoNicolae2019}, and the existence of such
moduli is equivalent to $\ACA$ \cite{Kohlenbach2019Moduli}; together these show that uniform rates for the iterates
exist exactly under a regularity assumption, which is not available in general. O-minimality explains why
regularity is so often available, though not why it should be computable from the data.

\paragraph{P4. Bounds on values are cheap, convergence of iterates is not.}
Every uniform rate in \cref{lem:basic} follows from finitely many instances of \eqref{eq:pair}: it has a proof that
uses no compactness and no induction beyond $\Pi^0_1$, and the metatheorems guarantee that such a proof yields bounds
depending only on $L$, $D$ and $k$. Convergence of iterates is a $\Pi^0_3$ statement whose proofs use compactness;
metastability is what is left after Kreisel's no-counterexample interpretation, and fluctuation bounds are what is
left when, in addition, the geometry cooperates (\cref{thm:E}). The principle is a heuristic: what makes the values
uniform is the existence of a simple proof of a bound, not the logical form of the convergence statement as such.

\paragraph{P5. Dimension is the price of compactness.}
The rates of \cref{lem:basic} hold in every Hilbert space; the fluctuation and metastability bounds of \cref{thm:E}
depend on $d$ and cannot be made dimension-free. The dividing line is the use of compactness (Bolzano--Weierstrass, or
the length of self-contracted curves) in the convergence proof, which proof mining detects as a dependence on a
modulus of total boundedness. The Halpern iteration converges strongly in Hilbert space by a proof that uses no norm
compactness (only weak sequential compactness or projections, available uniformly in every Hilbert space), and
accordingly it has dimension-free metastability rates
\cite{Kohlenbach2011AdvMath,KohlenbachLeustean2012AdvMath}.

\subsection{Open problems}

\begin{problem}\label{prob:uniform-n}
Does $\RCA$ prove that for every $n$, every convex function on $[0,1]^n$ with a modulus of uniform continuity attains
its minimum? The proof of \cref{thm:convex-rca}(b) is an external induction on $n$. Does $\RCA$ prove that every
continuous convex function on $[0,1]^2$ has a modulus of uniform continuity? Similarly, does $\RCA$ prove, with $n$ and
$d$ as variables, that polynomials of degree $d$ attain their minima on $[0,1]^n$, or that finite games of every size
have Nash equilibria (\cref{prop:tarski})? Does the method of \cref{thm:lp-rca}, applied to Lemke--Howson pivoting,
give bimatrix Nash equilibria of every size in $\RCA$?
\end{problem}

\begin{problem}\label{prob:realizers}
Is every limit-computable single-valued realizer of $\CMin_1$ Weihrauch equivalent to $\lm$? \Cref{thm:A,thm:D}
show this for the projection-type selections computed by gradient descent and anchored methods, while the
multivalued problem $\CMin_1$ itself is only $\IVT$.
\end{problem}

\begin{problem}\label{prob:kkt}
Determine the Weihrauch degree of $\KKT_n$. By \cref{prop:kkt1}, $\KKT_1\seqv\IVT$ and $\KKT_n\lev\BFT_n\seqv\WKLp$
for $n\ge2$. Does every computable $C^1$ function on $[0,1]^2$ have a computable KKT point? A positive answer would make
$\KKT_n$ a natural continuous counterpart of $\CLS=\PPAD\cap\PLS$, sitting strictly below the Brouwer problem. We
found no example of a computable $C^1$ function on the square without a computable KKT point. A counterexample must
be degenerate at its interior KKT points, since non-degenerate zeros of computable vector fields are computable
\cite{GracaZhong2021HyperbolicEquilibria};
co-c.e.\ planar continua without computable points \cite{Kihara2012PlanarContinua} are a possible starting point.
\end{problem}

\begin{problem}\label{prob:threshold}
Let $M_d(R)$ be the largest number of $\eps$-fluctuations of gradient descent on convex $1$-smooth functions on $\R^d$
with $\dist(x_0,\argmin f)\le R\eps$. \Cref{thm:E} and \cref{prop:staircase} give $M_d(2\sqrt d)\ge d$,
$M_d(R)\le2C_dR$ and $\sup_dM_d(R_0)=\infty$ for some $R_0$. Let $c_d^{\mathrm{GD}}$ be the best constant $c$ such that
every gradient-descent orbit (step $1/L$) of a convex $L$-smooth function on $\R^d$ has length at most $c\,D$.
Determine the growth of $c_d^{\mathrm{GD}}$, which lies between $\sqrt d/2$ (\cref{prop:staircase}) and
$2^{O(d^2)}$
\cite{GuptaBalakrishnanRamdas2021}, and the threshold $R^\ast=\inf\{R:\sup_dM_d(R)=\infty\}$.
\end{problem}

\begin{problem}\label{prob:hilbert-limits}
Which reals are coordinates of limits of gradient descent on computable convex $L$-smooth functions on $\ell^2$ when the
iterates converge in norm? Are all limit-computable reals possible? Over $\RCA$, is weak convergence of gradient
descent in separable Hilbert spaces equivalent to $\ACA$? Under the rate-free coding of reals of
\cite{FreundPischkeUftring2026Avoiding}, does $\RCA$ prove convergence of gradient descent in $\R^d$, as the finite-length argument behind
\cref{thm:F}(b) suggests (\cref{rem:A}(c) discusses dimension one)?
\end{problem}

\begin{problem}\label{prob:duality}
Calibrate the duality theorems of convex optimization in separable Banach spaces: Fenchel--Rockafellar duality,
Lagrange duality under Slater's condition, and the existence of subgradients. The separation theorems suggest $\WKL$
when an interior point is available and $\ACA$ otherwise. In the finite world, is linear programming duality provable
in a bounded-arithmetic theory of linear algebra?
\end{problem}

\begin{problem}\label{prob:mining-length}
The generic proof-mined bounds for Fej\'er monotone sequences in $\R^d$ are of order $(\sqrt d\,D/\eps)^d$
\cite{KohlenbachLeusteanNicolae2018}; \cref{thm:E} gives $O_d(D/\eps)$. Is there a logical metatheorem that explains
the improvement, for instance one that treats self-contractedness as a monotonicity principle with linear fluctuation
bounds?
\end{problem}

\begin{problem}\label{prob:menger}
Determine the exact strength of Menger's theorem for countable graphs (between $\ATR$ and $\mathsf{TLPP}_0$
\cite{Shafer2012,Towsner2013}), of max-flow/min-cut for countable networks
\cite{AharoniBergerGeorgakopoulosPerlsteinSpruessel2011} and of matroid intersection for countable matroids
\cite{Joo2021}.
\end{problem}

\begin{problem}\label{prob:stochastic}
Calibrate the almost-sure convergence theorems of stochastic approximation (Robbins--Siegmund, stochastic gradient
descent) in reverse mathematics and Weihrauch complexity, in the spirit of the quantitative results of Neri, Pischke and
Powell \cite{NeriPowell2026AAP,NeriPischkePowell2025abstract}.
\end{problem}

%% file: atlas.tex
\begin{table}[p]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.05}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.155\linewidth}>{\raggedright\arraybackslash}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.205\linewidth}@{}}
\toprule
Principle & Reverse mathematics & Weihrauch & Constructive (BISH) \\
\midrule
\multicolumn{4}{@{}l}{\emph{Existence}}\\
Maximum of a continuous $f$ on $[0,1]$ & $\WKL$ & $\seqv\WKLp$ & positive infimum $\Leftrightarrow\FAN$ \\
Minimum of a convex $f$ on $[0,1]$ / on $[0,1]^n$ with a modulus & $\RCA$ (\ref{thm:convex-rca}) & $\seqv\XC_n$ (\ref{prop:cmin-weihrauch}) & quasi-convex: no $\FAN$ needed \\
Polynomial minimum, fixed format & $\RCA$ (\ref{prop:tarski}) & non-unif.\ computable & \\
Unique minimizer: modulus of uniqueness & $\WKL$ & computable & existence $\Leftrightarrow\FAN$; convex: free \\
Brouwer fixed point, $n\ge2$ & $\WKL$ & $\seqv\WKLp$ & \\
Minimum of an lsc $f$ on $[0,1]$ & $\ACA$ & & \\
Projection onto a closed subspace; norm of a functional & $\ACA$ & & \\
Ekeland: free, continuous $f$, compact space & $\WKL$ & & \\
Ekeland: two of the three weakenings, or compact space alone & $\ACA$ & & \\
Ekeland: free; localized; localized for continuous $f$ & $\PiCA$ & & \\
Caristi for Borel maps & $\mathsf{TLPP}_0$ & & \\
\midrule
\multicolumn{4}{@{}l}{\emph{Convergence}}\\
Rates for $f(x_k)-f^\ast$ and $\nabla f(x_k)$ & $\RCA$ & computable, uniform & constructive \\
Gradient descent, PPA, KM converge (on $\R$) & $\ACA$ (\ref{thm:A}) & limit $\seqv\lm$ & \\
Projection of an anchor onto the solution set (Halpern, Tikhonov) & implies $\ACA$ (\ref{thm:D}) & $\seqv\lm$ & \\
Modulus of regularity exists / regularity & $\ACA$ / $\WKL$ & $\eqv\widehat\LPO\eqv\lm$ & \\
Mean ergodic theorem & $\ACA$ & & \\
Gradient descent in $\R^d$: at most $2C_dD/\eps$ $\eps$-fluctuations (\ref{thm:E}) & (quantitative) & limits on computable instances d.c.e.\ (\ref{thm:F}) & \\
\midrule
\multicolumn{4}{@{}l}{\emph{Duality}}\\
LP duality, minimax (real data, all sizes) & $\RCA$ (\ref{thm:lp-rca}) & linear inequalities: $\eqv\pr{AoUC}^\ast_{[0,1]}$ & Farkas $\Leftrightarrow\LPO$ \\
Nash equilibria, bimatrix / $n$ players & $\le\WKL$ & $\eqv\pr{AoUC}^\ast_{[0,1]}$ / open & existence not constructive \\
Hahn--Banach; separation of open convex sets & $\WKL$ & HB: $\eqv\WKLp$ & HB $\Leftrightarrow\LLPO$; a separation form $\Leftrightarrow$ MP \\
Strict separation from a separably closed set & $\ACA$ & & \\
K\H{o}nig duality (countable bipartite graphs) & $\ATR$ & arithm.\ $\equiv\pr{ATR}_2$ & \\
Menger (countable graphs) & $\ATR\le\cdot\le\mathsf{TLPP}_0$ & & \\
\midrule
\multicolumn{4}{@{}l}{\emph{Feasible world}}\\
\multicolumn{4}{@{}p{\linewidth}@{}}{Local optima: $\PLS$, the $\NP$ search problems provably total in $T^1_2$. Approximate KKT points of smooth functions on the square (given by circuits):
$\CLS=\PPAD\cap\PLS$. Nash, Brouwer, local min-max: $\PPAD$. Exact KKT points on $[0,1]$: $\KKT_1\seqv\IVT$
(\ref{prop:kkt1}).}\\
\bottomrule
\end{tabularx}
\caption{An atlas of the calibrations discussed in this paper. Numbers refer to results of this paper; sources for
the other entries are given in \cref{sec:existence,sec:convergence,sec:duality,sec:feasible}. Empty cells are not
claims of anything; several are open. ``Non-unif.\ computable'' means that computable instances have computable
solutions.}
\label{tab:atlas}
\end{table}

%% file: appendix.tex
\section{Formalization notes}\label{app:formal}

We record the points at which the proofs of \cref{thm:A,thm:D,thm:lp-rca} use facts about $\RCA$ that are
standard but easy to overlook.

\begin{enumerate}[leftmargin=1.5em]
\item \emph{Iterates exist.} By \eqref{eq:pair}, $g$ is $L$-Lipschitz (add the two upper inequalities at $(x,y)$ and
$(y,x)$ and use co-coercivity). So an approximation of $x_{k+1}$ to precision $2^{-n}$ needs only an approximation of
$x_k$ to precision $2^{-n-c}$, for a constant $c$ depending on $L$, and one value of $g$ at a rational point. The
iterates are therefore defined by primitive recursion on a $\Delta^0_1$ table of values of $g$, and no $\Pi^0_2$
induction is needed to show that they exist. ``The gradient-descent sequence converges'' then refers to this sequence.
\item \emph{The function $f_y$.} For $x$ in a bounded interval, the series defining $f_y$ and $f_y'$ converge
uniformly with an explicit modulus (the tail after $s$ terms is at most $2^{-s}$ times a bound on $(y_s-x)^2$), so the
pair $(f_y,f_y')$ exists as a pair of codes of continuous functions in $\RCA$, and \eqref{eq:pair} with $L=2$ holds
because it holds for every partial sum and is preserved under limits.
\item \emph{Comparison arguments.} The statements ``$x_k\le z$ for all $k$'' in the proofs of \cref{thm:A,thm:D} are
$\Pi^0_1$ and are proved by $\Pi^0_1$ induction, which is available in $\RCA$.
\item \emph{The final search.} To decide $m\in\operatorname{ran}(h)$ from $x_\infty$, search for $n$ with
$\hat x-y_n<2^{-m-2}$, where $\hat x$ is the approximation of $x_\infty$ to precision $2^{-m-3}$ supplied by its
code. The search terminates because $y_n\to x_\infty$, and any $n$ found satisfies $x_\infty-y_n<2^{-m-1}$.
\item \emph{Bounded comprehension.} In \cref{thm:lp-rca}, the sign pattern of finitely many reals is obtained by
bounded $\Sigma^0_1$ comprehension, which is provable in $\RCA$ \cite[II.3]{Simpson2009SOSOA}; everything else is
first-order reasoning about finitely many explicitly given reals.
\end{enumerate}

\section{The computations behind \texorpdfstring{\cref{fig:specker}}{Figure 2}}\label{app:experiments}

The instance in \cref{fig:specker} is gradient descent with step $1/2$ from $x_0=0$ on the function $f_y$ of
\eqref{eq:fy}, for the data $y_s=\sum_{r\le s}b_r$, where $b_r=10^{-4}(r+1)^{-3/2}$ plus a jump $2^{-m-1}$ at stages
$r=0,30,300,3000,30000$ with $m=1,3,4,5,6$. The background term keeps $(y_s)$ strictly increasing; the late jumps
imitate the enumeration of small elements of a computably enumerable set. All quantities are computed in $80$-digit
decimal arithmetic. The series for $f_y$ and $f_y'$ are truncated after $210$ terms, which changes them by less than
$10^{-63}$; the limit $x_\infty=\sup_sy_s$ is computed from the data, including the tail of the background term.
Over the $10^5$ steps shown, $f(x_k)-f^\ast$ stays far below the bound $LD^2/(2k)$ of \cref{lem:basic}(c), and the
gradient decays to about $10^{-10}$, while $x_\infty-x_k$ stays at $0.117$. The scripts are available with the
source of this paper.

%% file: appendix_lp.tex
\section{Linear programming duality in \texorpdfstring{$\RCA$}{RCA0}: the details}\label{app:lp}

This appendix expands the proof of \cref{thm:lp-rca}. Throughout we work in $\RCA$; the sizes $m$ and $n$ are
arbitrary natural numbers, possibly non-standard, and the data $A,b,c$ are finite sequences of reals, coded as usual
by a single set. Only $\Sigma^0_1$ induction (equivalently $\Pi^0_1$ induction) and bounded $\Sigma^0_1$
comprehension are used.

\paragraph{Step 1: formal polynomials and their values.}
Integer polynomials in finitely many variables are finite objects, coded by natural numbers. Evaluation at a finite
sequence of reals is defined by primitive recursion on the polynomial, and $\RCA$ proves, by $\Pi^0_1$ induction on
the size of the polynomials involved, that evaluation is a ring homomorphism: the value of $p+q$ is the sum of the
values, and similarly for products. (Each of these is a statement $\forall p,q\,\Pi^0_1$, because equality of reals is
$\Pi^0_1$.) Consequently every identity between integer polynomials that holds formally, i.e.\ that is a
true equality of finite objects after expansion into monomials, transfers to the corresponding identity between reals.
The determinant of an $r\times r$ matrix is the value of the Leibniz polynomial, a sum of $r!$ terms; this is a finite
sum and exists for every $r$. The identities we need are formal identities with the size $r$ as a parameter:
expansion along a row or column, multilinearity, Cramer's rule in the form $\det(B)\,x_B=\big(\det B^{(i\leftarrow
b)}\big)_i$, and the description of the entries of a simplex tableau as quotients of minors of the bordered matrix.
Their usual proofs are combinatorial arguments about finite objects: they are $\Delta_0(\exp)$ identities proved by
bijections and sign-reversing involutions on the symmetric group $S_r$, so $\mathsf{I}\Delta_0+\exp$, which is
contained in $\mathsf{I}\Sigma_1$, the first-order part of $\RCA$, suffices (compare the much finer analysis of linear
algebra in weak theories by Soltys and Cook \cite{SoltysCook2004}). This is also why the textbook proofs of duality
by induction on $m+n$ cannot be used directly: for non-standard sizes such an induction would range over formulas
that quantify over real vectors, i.e.\ over sets, and $\RCA$ has no induction for them. The sign oracle below
replaces that induction by a single application of comprehension.

\paragraph{Step 2: the sign oracle.}
Put the primal problem in equality form with slack variables, $[A\ I]\,(x,s)=b$, $(x,s)\ge0$. Let $\mathcal E$ be the
finite list of integer polynomials in the entries of $(A,b,c)$ consisting of: the entries $b_i$; all minors of the
bordered matrices of Phase~I (constraint matrix with rows multiplied by $\pm1$ and artificial columns, right-hand side,
Phase~I cost row) and of Phase~II (constraint matrix, right-hand side, cost row), for every choice of the row signs;
and all expressions $\mu_1\mu_2-\mu_3\mu_4$ with $\mu_1,\dots,\mu_4$ such minors. The length of $\mathcal E$ is bounded
by an explicit (exponential) function of $m+n$. The values $v_e$ ($e\in\mathcal E$) form a finite sequence of reals,
and ``$v_e>0$'' and ``$v_e<0$'' are $\Sigma^0_1$ uniformly in $e$. By bounded $\Sigma^0_1$ comprehension
\cite[II.3]{Simpson2009SOSOA} the finite sets $\{e:v_e>0\}$ and $\{e:v_e<0\}$ exist, so the sign function
$\sigma\colon\mathcal E\to\{-1,0,1\}$ with $\sigma(e)=\operatorname{sign}(v_e)$ exists as a finite object. This is the
only point at which the proof is not uniform in the data.

\paragraph{Step 3: the symbolic run.}
The two-phase simplex method with Bland's smallest-index rule \cite{Bland1977} is a primitive recursive procedure that
takes $\sigma$ (and $m,n$) as input and manipulates bases, i.e.\ finite sets of column indices. At a basis $B$ every
quantity the method inspects is the sign of a tableau entry, of a reduced cost, or of a difference of two ratios in a
ratio test; by Step~1 each of these signs equals $\sigma(e)$ or $\sigma(e)\sigma(e')$ for explicitly computable
$e,e'\in\mathcal E$ (for ratios, multiply out the positive denominators). Ties are decided by $\sigma(e)=0$, and
Bland's rule breaks them by the smallest index. So the run, a finite sequence of bases $B_0,B_1,\dots$ together with
the outcome, is defined by primitive recursion from $\sigma$. By $\Delta^0_0$ induction (in the parameter $\sigma$) on
$t$, the sign data of $B_t$ certify feasibility: $\sigma(\Delta_{B_t})\neq0$ and $\sigma(\mu_i)\sigma(\Delta_{B_t})\ge0$
for the minors $\mu_i$ that give the basic variables by Cramer's rule; the induction step is the usual verification
that a pivot chosen by the ratio test preserves feasibility, which is an identity between quotients of minors together
with the signs supplied by $\sigma$. Because $\sigma$ agrees with the true signs, each $B_t$ is a basis that is
feasible for the real data.

\paragraph{Step 4: termination.}
Bland's proof that his rule never revisits a basis considers a hypothetical cycle, the largest index that enters
and leaves in it, and two tableaux of the cycle; the identity that the cost row of one tableau is orthogonal to the
direction defined by the entering column of the other, together with the signs forced by the rule, gives a
contradiction. All of this concerns finitely many reals given by quotients of minors and their signs, so it is
available in $\RCA$ by Steps~1 and~3. Hence no basis repeats, and by the finite pigeonhole principle (provable in
$\mathsf{I}\Sigma_1$) each phase stops after at most $\binom{n+2m}{m}$ pivots.

\paragraph{Step 5: Phase I.}
Multiply the rows with $\sigma(b_i)=-1$ by $-1$ and add one artificial variable per row. The artificial basis is
feasible, and Phase~I minimizes the sum of the artificial variables. Phase~I cannot be unbounded, since an improving
ray would make the sum of the non-negative artificial variables negative. Its optimal value is $0$, because the primal
is feasible and the value is a lower bound for the sum of artificials at any feasible point. Artificial variables that
remain basic at level $0$ are pivoted out by degenerate pivots on non-zero entries of their rows in original columns;
such entries exist because $[A\ I]$ has rank $m$, and their non-zeroness is again read off $\sigma$. This yields a
feasible basis of the sign-flipped system, which is also a basis of the original system $[A\ I]$ with the same basic
solution; Phase~II is run on the original, unflipped system, so that the dual vector below is expressed in the
original coordinates.

\paragraph{Step 6: Phase II and the conclusion.}
Phase~II stops either at an optimal basis, where no column can improve the objective, or with an improving column $j$
whose entries are all non-positive. In the second case the column yields a ray $r\ge0$ with $Ar\le0$ along which the objective increases without
bound. This contradicts weak duality: for a dual feasible $y\ge0$ and every primal feasible $x$,
$c^\top x\le y^\top Ax\le y^\top b$, an inequality between finitely many reals. In the first case let $B$ be the final
basis. Cramer's rule gives the basic solution $x^\ast$ and $y^{\ast\top}=c_B^\top B^{-1}$ as explicit quotients of minors;
the optimality condition on the reduced costs says exactly that $A^\top y^\ast\ge c$ (structural columns) and
$y^\ast\ge0$ (slack columns), and $c^\top x^\ast=c_B^\top B^{-1}b=b^\top y^\ast$ is a formal identity.

\paragraph{Step 7: minimax.}
Let $P\in\R^{m\times n}$, $m,n\ge1$, be a payoff matrix (the row player maximizes $p^\top Pq$, the column player
minimizes it). Choose a rational
$t>1+\max_{ij}\abs{P_{ij}}$ (from approximations of the entries) and put $Q=P+t$, which has positive entries. The
linear programs $\max\{\mathbf 1^\top x:Qx\le\mathbf 1,x\ge0\}$ and $\min\{\mathbf 1^\top y:Q^\top y\ge\mathbf 1,
y\ge0\}$ are dual to each other and both feasible ($x=0$, and $y$ a large multiple of $\mathbf 1$), so by Steps~2--6
they have optimal solutions with a common value $\theta$, and $\theta>0$ because $Q^\top y^\ast\ge\mathbf 1$ forces
$y^\ast\neq0$. Then $q=x^\ast/\theta$ and $p=y^\ast/\theta$ are mixed
strategies with $p^\top Q\ge\theta^{-1}\mathbf 1^\top$ and $Qq\le\theta^{-1}\mathbf 1$, so the game $Q$ has value
$\theta^{-1}$ and the game $P$ has value $\theta^{-1}-t$, attained by $p$ and $q$. All steps are uniform in $m$ and $n$.
\qed

\paragraph{Remark.}
Fourier--Motzkin elimination gives an alternative route: one application of bounded $\Sigma^0_1$ comprehension to the
pre-enumerated (doubly exponential) list of the polynomials that Fourier--Motzkin elimination produces yields Farkas'
lemma in $\RCA$, and duality follows by the usual homogenization. It avoids Phase~I and anticycling at the cost of a
larger list.

%% file: main.bbl
\begin{thebibliography}{171}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Aharoni et~al.(1992)Aharoni, Magidor, and
  Shore]{AharoniMagidorShore1992}
Ron Aharoni, Menachem Magidor, and Richard~A. Shore.
\newblock On the strength of {K}{\"o}nig's duality theorem for infinite
  bipartite graphs.
\newblock \emph{Journal of Combinatorial Theory, Series B}, 54\penalty0
  (2):\penalty0 257--290, 1992.
\newblock \doi{10.1016/0095-8956(92)90057-5}.

\bibitem[Aharoni et~al.(2011)Aharoni, Berger, Georgakopoulos, Perlstein, and
  Spr{\"u}ssel]{AharoniBergerGeorgakopoulosPerlsteinSpruessel2011}
Ron Aharoni, Eli Berger, Agelos Georgakopoulos, Amitai Perlstein, and Philipp
  Spr{\"u}ssel.
\newblock The {M}ax-{F}low {M}in-{C}ut theorem for countable networks.
\newblock \emph{Journal of Combinatorial Theory, Series B}, 101\penalty0
  (1):\penalty0 1--17, 2011.
\newblock \doi{10.1016/j.jctb.2010.08.002}.

\bibitem[Ambos-Spies et~al.(2000)Ambos-Spies, Weihrauch, and
  Zheng]{AmbosSpiesWeihrauchZheng2000WeaklyComputable}
Klaus Ambos-Spies, Klaus Weihrauch, and Xizhong Zheng.
\newblock Weakly computable real numbers.
\newblock \emph{Journal of Complexity}, 16\penalty0 (4):\penalty0 676--690,
  2000.
\newblock \doi{10.1006/jcom.2000.0561}.

\bibitem[Attouch et~al.(2013)Attouch, Bolte, and
  Svaiter]{AttouchBolteSvaiter2013}
Hedy Attouch, J{\'e}r{\^o}me Bolte, and Benar~Fux Svaiter.
\newblock Convergence of descent methods for semi-algebraic and tame problems:
  proximal algorithms, forward--backward splitting, and regularized
  {G}auss--{S}eidel methods.
\newblock \emph{Mathematical Programming}, 137\penalty0 (1--2):\penalty0
  91--129, 2013.

\bibitem[Avigad and Rute(2015)]{AvigadRute2015}
Jeremy Avigad and Jason Rute.
\newblock Oscillation and the mean ergodic theorem for uniformly convex
  {B}anach spaces.
\newblock \emph{Ergodic Theory and Dynamical Systems}, 35\penalty0
  (4):\penalty0 1009--1027, 2015.
\newblock \doi{10.1017/etds.2013.90}.

\bibitem[Avigad and Simic(2006)]{AvigadSimic2006}
Jeremy Avigad and Ksenija Simic.
\newblock Fundamental notions of analysis in subsystems of second-order
  arithmetic.
\newblock \emph{Annals of Pure and Applied Logic}, 139\penalty0
  (1--3):\penalty0 138--184, 2006.
\newblock \doi{10.1016/j.apal.2005.03.004}.

\bibitem[Baillon and Bruck(1996)]{BaillonBruck1996}
Jean-Bernard Baillon and Ronald~E. Bruck.
\newblock The rate of asymptotic regularity is {$O(1/\sqrt{n})$}.
\newblock In \emph{Theory and Applications of Nonlinear Operators of Accretive
  and Monotone Type}, volume 178 of \emph{Lecture Notes in Pure and Applied
  Mathematics}, pages 51--81. Dekker, New York, 1996.

\bibitem[Barak and Steurer(2014)]{BS14}
Boaz Barak and David Steurer.
\newblock Sum-of-squares proofs and the quest toward optimal algorithms.
\newblock In \emph{Proceedings of the International Congress of Mathematicians
  (ICM 2014), Seoul}, 2014.

\bibitem[Bauschke et~al.(2004)Bauschke, Matou{\v{s}}kov{\'a}, and
  Reich]{BauschkeMatouskovaReich2004Projection}
Heinz~H. Bauschke, Eva Matou{\v{s}}kov{\'a}, and Simeon Reich.
\newblock Projection and proximal point methods: convergence results and
  counterexamples.
\newblock \emph{Nonlinear Analysis}, 56:\penalty0 715--738, 2004.
\newblock \doi{10.1016/j.na.2003.10.010}.
\newblock URL \url{https://www.math.utoronto.ca/almut/MAT1000/P1P2-2004.pdf}.

\bibitem[Beame et~al.(2018)Beame, Fleming, Impagliazzo, Kolokolova, Pankratov,
  Pitassi, and Robere]{BFIKPPR18}
Paul Beame, Noah Fleming, Russell Impagliazzo, Antonina Kolokolova, Denis
  Pankratov, Toniann Pitassi, and Robert Robere.
\newblock Stabbing planes.
\newblock In \emph{9th Innovations in Theoretical Computer Science Conference
  (ITCS 2018)}, volume~94 of \emph{Leibniz International Proceedings in
  Informatics (LIPIcs)}, pages 10:1--10:20, 2018.
\newblock \doi{10.4230/LIPIcs.ITCS.2018.10}.

\bibitem[Beckmann and Buss(2009)]{BB09}
Arnold Beckmann and Samuel~R. Buss.
\newblock Polynomial local search in the polynomial hierarchy and witnessing in
  fragments of bounded arithmetic.
\newblock \emph{Journal of Mathematical Logic}, 9\penalty0 (1):\penalty0
  103--138, 2009.
\newblock \doi{10.1142/S0219061309000847}.

\bibitem[Berger and Ishihara(2005)]{BergerIshihara2005}
Josef Berger and Hajime Ishihara.
\newblock Brouwer's fan theorem and unique existence in constructive analysis.
\newblock \emph{Mathematical Logic Quarterly}, 51\penalty0 (4):\penalty0
  360--364, 2005.
\newblock \doi{10.1002/malq.200410038}.

\bibitem[Berger and Svindland(2016{\natexlab{a}})]{BergerSvindland2016FTAP}
Josef Berger and Gregor Svindland.
\newblock A separating hyperplane theorem, the fundamental theorem of asset
  pricing, and {Markov's} principle.
\newblock \emph{Annals of Pure and Applied Logic}, 167\penalty0 (11):\penalty0
  1161--1170, 2016{\natexlab{a}}.
\newblock \doi{10.1016/j.apal.2016.05.003}.

\bibitem[Berger and Svindland(2016{\natexlab{b}})]{BergerSvindland2016Infima}
Josef Berger and Gregor Svindland.
\newblock Convexity and constructive infima.
\newblock \emph{Archive for Mathematical Logic}, 55\penalty0 (7--8):\penalty0
  873--881, 2016{\natexlab{b}}.
\newblock \doi{10.1007/s00153-016-0502-y}.

\bibitem[Berger and Svindland(2018)]{BergerSvindland2018Fan}
Josef Berger and Gregor Svindland.
\newblock Brouwer's fan theorem and convexity.
\newblock \emph{Journal of Symbolic Logic}, 83\penalty0 (4):\penalty0
  1363--1375, 2018.
\newblock \doi{10.1017/jsl.2018.49}.

\bibitem[Berger and Svindland(2019)]{BergerSvindland2019UniqueMin}
Josef Berger and Gregor Svindland.
\newblock Convexity and unique minimum points.
\newblock \emph{Archive for Mathematical Logic}, 58\penalty0 (1--2):\penalty0
  27--34, 2019.
\newblock \doi{10.1007/s00153-018-0619-2}.

\bibitem[Berger and Svindland(2022)]{BergerSvindland2022Farkas}
Josef Berger and Gregor Svindland.
\newblock On {Farkas'} lemma and related propositions in {BISH}.
\newblock \emph{Annals of Pure and Applied Logic}, 173\penalty0 (2):\penalty0
  103059, 2022.
\newblock \doi{10.1016/j.apal.2021.103059}.

\bibitem[Berger et~al.(2006)Berger, Bridges, and
  Schuster]{BergerBridgesSchuster2006}
Josef Berger, Douglas Bridges, and Peter Schuster.
\newblock The fan theorem and unique existence of maxima.
\newblock \emph{Journal of Symbolic Logic}, 71\penalty0 (2):\penalty0 713--720,
  2006.
\newblock \doi{10.2178/jsl/1146620167}.

\bibitem[Bland(1977)]{Bland1977}
Robert~G. Bland.
\newblock New finite pivoting rules for the simplex method.
\newblock \emph{Mathematics of Operations Research}, 2\penalty0 (2):\penalty0
  103--107, 1977.

\bibitem[B{\"o}hm and Daniilidis(2022)]{BohmDaniilidis2022Ubiquitous}
Axel B{\"o}hm and Aris Daniilidis.
\newblock Ubiquitous algorithms in convex optimization generate self-contracted
  sequences.
\newblock \emph{Journal of Convex Analysis}, 29:\penalty0 119--128, 2022.

\bibitem[Bolte et~al.(2007)Bolte, Daniilidis, and
  Lewis]{BolteDaniilidisLewis2007}
J{\'e}r{\^o}me Bolte, Aris Daniilidis, and Adrian Lewis.
\newblock The {{\L}}ojasiewicz inequality for nonsmooth subanalytic functions
  with applications to subgradient dynamical systems.
\newblock \emph{SIAM Journal on Optimization}, 17\penalty0 (4):\penalty0
  1205--1223, 2007.

\bibitem[Brattka(2016)]{Brattka2016Historical}
Vasco Brattka.
\newblock Computability and analysis, a historical approach.
\newblock In Arnold Beckmann, Laurent Bienvenu, and Nata{\v{s}}a Jonoska,
  editors, \emph{Pursuit of the Universal (CiE 2016)}, Lecture Notes in
  Computer Science, pages 45--57. Springer, 2016.
\newblock \doi{10.1007/978-3-319-40189-8_5}.

\bibitem[Brattka and Gherardi(2011{\natexlab{a}})]{BrattkaGherardi2011BSL}
Vasco Brattka and Guido Gherardi.
\newblock Effective choice and boundedness principles in computable analysis.
\newblock \emph{The Bulletin of Symbolic Logic}, 17\penalty0 (1):\penalty0
  73--117, 2011{\natexlab{a}}.
\newblock \doi{10.2178/bsl/1294186663}.

\bibitem[Brattka and Gherardi(2011{\natexlab{b}})]{BrattkaGherardi2011JSL}
Vasco Brattka and Guido Gherardi.
\newblock Weihrauch degrees, omniscience principles and weak computability.
\newblock \emph{The Journal of Symbolic Logic}, 76\penalty0 (1):\penalty0
  143--176, 2011{\natexlab{b}}.
\newblock \doi{10.2178/jsl/1294170993}.

\bibitem[Brattka et~al.(2008)Brattka, Hertling, and
  Weihrauch]{BrattkaHertlingWeihrauch2008}
Vasco Brattka, Peter Hertling, and Klaus Weihrauch.
\newblock A tutorial on computable analysis.
\newblock In S.~Barry Cooper, Benedikt L{\"o}we, and Andrea Sorbi, editors,
  \emph{New Computational Paradigms: Changing Conceptions of What is
  Computable}, pages 425--491. Springer, 2008.

\bibitem[Brattka et~al.(2012{\natexlab{a}})Brattka, de~Brecht, and
  Pauly]{BrattkadeBrechtPauly2012}
Vasco Brattka, Matthew de~Brecht, and Arno Pauly.
\newblock Closed choice and a uniform low basis theorem.
\newblock \emph{Annals of Pure and Applied Logic}, 163\penalty0 (8):\penalty0
  986--1008, 2012{\natexlab{a}}.
\newblock \doi{10.1016/j.apal.2011.12.020}.

\bibitem[Brattka et~al.(2012{\natexlab{b}})Brattka, Gherardi, and
  Marcone]{BrattkaGherardiMarcone2012}
Vasco Brattka, Guido Gherardi, and Alberto Marcone.
\newblock The {B}olzano--{W}eierstrass theorem is the jump of weak
  {K}{\H{o}}nig's lemma.
\newblock \emph{Annals of Pure and Applied Logic}, 163\penalty0 (6):\penalty0
  623--655, 2012{\natexlab{b}}.
\newblock \doi{10.1016/j.apal.2011.10.006}.

\bibitem[Brattka et~al.(2019)Brattka, Le~Roux, Miller, and
  Pauly]{BrattkaLeRouxMillerPauly2019}
Vasco Brattka, St{\'e}phane Le~Roux, Joseph~S. Miller, and Arno Pauly.
\newblock Connected choice and the {Brouwer} fixed point theorem.
\newblock \emph{Journal of Mathematical Logic}, 19\penalty0 (1):\penalty0
  1950004, 2019.
\newblock \doi{10.1142/S0219061319500041}.

\bibitem[Brattka et~al.(2021)Brattka, Gherardi, and
  Pauly]{BrattkaGherardiPauly2021}
Vasco Brattka, Guido Gherardi, and Arno Pauly.
\newblock Weihrauch complexity in computable analysis.
\newblock In \emph{Handbook of Computability and Complexity in Analysis},
  Theory and Applications of Computability, pages 367--417. Springer, 2021.
\newblock \doi{10.1007/978-3-030-59234-9_11}.

\bibitem[Bravo and Cominetti(2018)]{BravoCominetti2018}
Mario Bravo and Roberto Cominetti.
\newblock Sharp convergence rates for averaged nonexpansive maps.
\newblock \emph{Israel Journal of Mathematics}, 227\penalty0 (1):\penalty0
  163--188, 2018.
\newblock \doi{10.1007/s11856-018-1723-z}.

\bibitem[Brown and Simpson(1986)]{BrownSimpson1986}
Douglas~K. Brown and Stephen~G. Simpson.
\newblock Which set existence axioms are needed to prove the separable
  {Hahn-Banach} theorem?
\newblock \emph{Annals of Pure and Applied Logic}, 31:\penalty0 123--144, 1986.
\newblock \doi{10.1016/0168-0072(86)90066-7}.

\bibitem[Buss and Kraj{\'\i}{\v{c}}ek(1994)]{BK94}
Samuel~R. Buss and Jan Kraj{\'\i}{\v{c}}ek.
\newblock An application of {B}oolean complexity to separation problems in
  bounded arithmetic.
\newblock \emph{Proceedings of the London Mathematical Society}, s3-69\penalty0
  (1):\penalty0 1--21, 1994.
\newblock \doi{10.1112/plms/s3-69.1.1}.

\bibitem[Buss et~al.(2014)Buss, Ko{\l}odziejczyk, and Thapen]{BKT14}
Samuel~R. Buss, Leszek~Aleksander Ko{\l}odziejczyk, and Neil Thapen.
\newblock Fragments of approximate counting.
\newblock \emph{The Journal of Symbolic Logic}, 79\penalty0 (2):\penalty0
  496--525, 2014.
\newblock \doi{10.1017/jsl.2013.37}.

\bibitem[Cenzer and Remmel(2005)]{CenzerRemmel2005}
Douglas Cenzer and Jeffrey~B. Remmel.
\newblock Proof-theoretic strength of the stable marriage theorem and other
  problems.
\newblock In Stephen~G. Simpson, editor, \emph{Reverse Mathematics 2001},
  volume~21 of \emph{Lecture Notes in Logic}, pages 67--103. Association for
  Symbolic Logic / Cambridge University Press, 2005.
\newblock \doi{10.1017/9781316755846.005}.

\bibitem[Chen et~al.(2009)Chen, Deng, and Teng]{CDT09}
Xi~Chen, Xiaotie Deng, and Shang-Hua Teng.
\newblock Settling the complexity of computing two-player {N}ash equilibria.
\newblock \emph{Journal of the ACM}, 56\penalty0 (3):\penalty0 1--57, 2009.
\newblock \doi{10.1145/1516512.1516516}.

\bibitem[Cheval and Leu{\c{s}}tean(2024)]{ChevalLeustean2024MathComp}
Hora{\c{t}}iu Cheval and Lauren{\c{t}}iu Leu{\c{s}}tean.
\newblock Linear rates of asymptotic regularity for {H}alpern-type iterations.
\newblock \emph{Mathematics of Computation}, 2024.
\newblock \doi{10.1090/mcom/3991}.

\bibitem[Cheval et~al.(2023)Cheval, Kohlenbach, and
  Leu{\c{s}}tean]{ChevalKohlenbachLeustean2023}
Hora{\c{t}}iu Cheval, Ulrich Kohlenbach, and Lauren{\c{t}}iu Leu{\c{s}}tean.
\newblock On modified {H}alpern and {T}ikhonov-{M}ann iterations.
\newblock \emph{Journal of Optimization Theory and Applications}, 197\penalty0
  (1):\penalty0 233--251, 2023.
\newblock \doi{10.1007/s10957-023-02192-6}.

\bibitem[Chv{\'a}tal(1973)]{Chv73}
Va{\v{s}}ek Chv{\'a}tal.
\newblock {E}dmonds polytopes and a hierarchy of combinatorial problems.
\newblock \emph{Discrete Mathematics}, 4\penalty0 (4):\penalty0 305--337, 1973.
\newblock \doi{10.1016/0012-365X(73)90167-2}.

\bibitem[Clote and Hirst(1998)]{CloteHirst1998}
Peter~G. Clote and Jeffry~L. Hirst.
\newblock Reverse mathematics of some topics from algorithmic graph theory.
\newblock \emph{Fundamenta Mathematicae}, 157\penalty0 (1):\penalty0 1--13,
  1998.
\newblock \doi{10.4064/fm-157-1-1-13}.

\bibitem[Cominetti et~al.(2014)Cominetti, Soto, and
  Vaisman]{CominettiSotoVaisman2014}
Roberto Cominetti, Jos{\'e}~A. Soto, and Jos{\'e} Vaisman.
\newblock On the rate of convergence of {K}rasnosel'ski{\u\i}-{M}ann iterations
  and their connection with sums of {B}ernoullis.
\newblock \emph{Israel Journal of Mathematics}, 199\penalty0 (2):\penalty0
  757--772, 2014.
\newblock \doi{10.1007/s11856-013-0045-4}.

\bibitem[Contreras and Cominetti(2023)]{ContrerasCominetti2023}
Juan~Pablo Contreras and Roberto Cominetti.
\newblock Optimal error bounds for non-expansive fixed-point iterations in
  normed spaces.
\newblock \emph{Mathematical Programming}, 199\penalty0 (1-2):\penalty0
  343--374, 2023.
\newblock \doi{10.1007/s10107-022-01830-7}.

\bibitem[Cook and Nguyen(2010)]{CN10}
Stephen Cook and Phuong Nguyen.
\newblock \emph{Logical Foundations of Proof Complexity}.
\newblock Cambridge University Press, 2010.
\newblock ISBN 9780521517294.
\newblock \doi{10.1017/CBO9780511676277}.

\bibitem[Cook et~al.(1987)Cook, Coullard, and Tur{\'a}n]{CCT87}
William~J. Cook, Collette~R. Coullard, and Gy{\"o}rgy Tur{\'a}n.
\newblock On the complexity of cutting-plane proofs.
\newblock \emph{Discrete Applied Mathematics}, 18\penalty0 (1):\penalty0
  25--38, 1987.
\newblock \doi{10.1016/0166-218X(87)90039-4}.

\bibitem[Dadush and Tiwari(2020)]{DT20}
Daniel Dadush and Samarth Tiwari.
\newblock On the complexity of branching proofs.
\newblock In \emph{35th Computational Complexity Conference (CCC 2020)}, volume
  169 of \emph{Leibniz International Proceedings in Informatics (LIPIcs)},
  pages 34:1--34:35, 2020.
\newblock \doi{10.4230/LIPIcs.CCC.2020.34}.

\bibitem[Daniilidis et~al.(2010)Daniilidis, Ley, and
  Sabourau]{DaniilidisLeySabourau2010}
Aris Daniilidis, Olivier Ley, and St{\'e}phane Sabourau.
\newblock Asymptotic behaviour of self-contracted planar curves and gradient
  orbits of convex functions.
\newblock \emph{Journal de Math{\'e}matiques Pures et Appliqu{\'e}es},
  94\penalty0 (2):\penalty0 183--199, 2010.
\newblock \doi{10.1016/j.matpur.2010.03.007}.

\bibitem[Daniilidis et~al.(2015)Daniilidis, David, Durand-Cartagena, and
  Lemenant]{DaniilidisDavidDurandCartagenaLemenant2015}
Aris Daniilidis, Guy David, Estibalitz Durand-Cartagena, and Antoine Lemenant.
\newblock Rectifiability of self-contracted curves in the {E}uclidean space and
  applications.
\newblock \emph{The Journal of Geometric Analysis}, 25\penalty0 (2):\penalty0
  1211--1239, 2015.
\newblock \doi{10.1007/s12220-013-9464-z}.

\bibitem[Daskalakis and Papadimitriou(2011)]{DP11}
Constantinos Daskalakis and Christos Papadimitriou.
\newblock Continuous local search.
\newblock In \emph{Proceedings of the Twenty-Second Annual ACM-SIAM Symposium
  on Discrete Algorithms (SODA 2011)}, pages 790--804, 2011.
\newblock \doi{10.1137/1.9781611973082.62}.

\bibitem[Daskalakis et~al.(2009)Daskalakis, Goldberg, and Papadimitriou]{DGP09}
Constantinos Daskalakis, Paul~W. Goldberg, and Christos~H. Papadimitriou.
\newblock The complexity of computing a {N}ash equilibrium.
\newblock \emph{SIAM Journal on Computing}, 39\penalty0 (1):\penalty0 195--259,
  2009.
\newblock \doi{10.1137/070699652}.

\bibitem[Daskalakis et~al.(2021)Daskalakis, Skoulakis, and Zampetakis]{DSZ21}
Constantinos Daskalakis, Stratis Skoulakis, and Manolis Zampetakis.
\newblock The complexity of constrained min-max optimization.
\newblock In \emph{Proceedings of the 53rd Annual ACM SIGACT Symposium on
  Theory of Computing (STOC 2021)}, pages 1466--1478, 2021.
\newblock \doi{10.1145/3406325.3451125}.

\bibitem[Dinis and Pinto(2021)]{DinisPinto2021JCA}
Bruno Dinis and Pedro Pinto.
\newblock Quantitative results on the multi-parameters proximal point
  algorithm.
\newblock \emph{Journal of Convex Analysis}, 28\penalty0 (3):\penalty0
  729--750, 2021.
\newblock \doi{10.68381/jca28041}.

\bibitem[Drori and Teboulle(2014)]{DroriTeboulle2014}
Yoel Drori and Marc Teboulle.
\newblock Performance of first-order methods for smooth convex minimization: a
  novel approach.
\newblock \emph{Mathematical Programming}, 145\penalty0 (1-2):\penalty0
  451--482, 2014.
\newblock \doi{10.1007/s10107-013-0653-0}.

\bibitem[Dzhafarov and Mummert(2022)]{DzhafarovMummert2022}
Damir~D. Dzhafarov and Carl Mummert.
\newblock \emph{Reverse Mathematics: Problems, Reductions, and Proofs}.
\newblock Theory and Applications of Computability. Springer, 2022.

\bibitem[Ekeland(1974)]{Ekeland1974}
Ivar Ekeland.
\newblock On the variational principle.
\newblock \emph{Journal of Mathematical Analysis and Applications}, 47\penalty0
  (2):\penalty0 324--353, 1974.

\bibitem[Fearnley et~al.(2021)Fearnley, Goldberg, Hollender, and
  Savani]{FGHS21}
John Fearnley, Paul~W. Goldberg, Alexandros Hollender, and Rahul Savani.
\newblock The complexity of gradient descent: {CLS} = {PPAD} $\cap$ {PLS}.
\newblock In \emph{Proceedings of the 53rd Annual ACM SIGACT Symposium on
  Theory of Computing (STOC 2021)}, pages 46--59, 2021.
\newblock \doi{10.1145/3406325.3451052}.

\bibitem[Fearnley et~al.(2024)Fearnley, Goldberg, Hollender, and
  Savani]{FGHS24}
John Fearnley, Paul~W. Goldberg, Alexandros Hollender, and Rahul Savani.
\newblock The complexity of computing {KKT} solutions of quadratic programs.
\newblock In \emph{Proceedings of the 56th Annual ACM Symposium on Theory of
  Computing (STOC 2024)}, pages 892--903, 2024.
\newblock \doi{10.1145/3618260.3649647}.

\bibitem[Fernandes and Ferreira(2002)]{FF02}
Ant{\'o}nio~M. Fernandes and Fernando Ferreira.
\newblock Groundwork for weak analysis.
\newblock \emph{The Journal of Symbolic Logic}, 67\penalty0 (2):\penalty0
  557--578, 2002.
\newblock \doi{10.2178/jsl/1190150098}.

\bibitem[Fern{\'a}ndez and Soltys(2013)]{FernandezSoltys2013}
Ariel~Germ{\'a}n Fern{\'a}ndez and Michael Soltys.
\newblock Feasible combinatorial matrix theory.
\newblock In Krishnendu Chatterjee and Ji{\v{r}}{\'\i} Sgall, editors,
  \emph{Mathematical Foundations of Computer Science 2013 (MFCS)}, Lecture
  Notes in Computer Science, pages 777--788. Springer, 2013.
\newblock \doi{10.1007/978-3-642-40313-2_68}.

\bibitem[Fern{\'a}ndez-Duque et~al.(2020)Fern{\'a}ndez-Duque, Shafer, and
  Yokoyama]{FernandezDuqueShaferYokoyama2020}
David Fern{\'a}ndez-Duque, Paul Shafer, and Keita Yokoyama.
\newblock Ekeland's variational principle in weak and strong systems of
  arithmetic.
\newblock \emph{Selecta Mathematica (N.S.)}, 26\penalty0 (5):\penalty0 Art. 68,
  2020.
\newblock \doi{10.1007/s00029-020-00597-z}.

\bibitem[Fern{\'a}ndez-Duque et~al.(2023)Fern{\'a}ndez-Duque, Shafer, Towsner,
  and Yokoyama]{FernandezDuqueShaferTowsnerYokoyama2023}
David Fern{\'a}ndez-Duque, Paul Shafer, Henry Towsner, and Keita Yokoyama.
\newblock Metric fixed point theory and partial impredicativity.
\newblock \emph{Philosophical Transactions of the Royal Society A},
  381\penalty0 (2248):\penalty0 20220012, 2023.
\newblock \doi{10.1098/rsta.2022.0012}.

\bibitem[Ferreira(1994)]{Fer94}
Fernando Ferreira.
\newblock A feasible theory for analysis.
\newblock \emph{The Journal of Symbolic Logic}, 59\penalty0 (3):\penalty0
  1001--1011, 1994.
\newblock \doi{10.2307/2275924}.

\bibitem[Fleming et~al.(2021)Fleming, G{\"o}{\"o}s, Impagliazzo, Pitassi,
  Robere, Tan, and Wigderson]{FGIPRTW21}
Noah Fleming, Mika G{\"o}{\"o}s, Russell Impagliazzo, Toniann Pitassi, Robert
  Robere, Li-Yang Tan, and Avi Wigderson.
\newblock On the power and limitations of branch and cut.
\newblock In \emph{36th Computational Complexity Conference (CCC 2021)}, volume
  200 of \emph{Leibniz International Proceedings in Informatics (LIPIcs)},
  pages 6:1--6:30, 2021.
\newblock \doi{10.4230/LIPIcs.CCC.2021.6}.

\bibitem[Flood et~al.(2022)Flood, Jura, Levin, and
  Markkanen]{FloodJuraLevinMarkkanen2022}
Stephen Flood, Matthew Jura, Oscar Levin, and Tyler Markkanen.
\newblock The computational strength of matchings in countable graphs.
\newblock \emph{Annals of Pure and Applied Logic}, 173\penalty0 (8):\penalty0
  103133, 2022.
\newblock \doi{10.1016/j.apal.2022.103133}.

\bibitem[Freund and Pischke(2026)]{FreundPischke2026QuasiFejerDynamical}
Anton Freund and Nicholas Pischke.
\newblock Effective rates for continuous-time quasi-{F}ej{\'e}r monotone
  dynamical systems, 2026.

\bibitem[Freund et~al.(2026)Freund, Pischke, and
  Uftring]{FreundPischkeUftring2026Avoiding}
Anton Freund, Nicholas Pischke, and Patrick Uftring.
\newblock Avoiding logical strength in real analysis, 2026.

\bibitem[Friedman(1975)]{Friedman1975}
Harvey Friedman.
\newblock Some systems of second order arithmetic and their use.
\newblock In \emph{Proceedings of the International Congress of Mathematicians
  (Vancouver, 1974)}, volume~1, pages 235--242. Canadian Mathematical Congress,
  1975.

\bibitem[Friedman(2009)]{Friedman2009FOMConstructiveAnalysis}
Harvey Friedman.
\newblock [{FOM}] constructive analysis.
\newblock Foundations of Mathematics (FOM) mailing list, 13 May 2009, 2009.
\newblock URL
  \url{https://web.archive.org/web/2020/https://cs.nyu.edu/pipermail/fom/2009-May/013613.html}.

\bibitem[Friedman et~al.(1983)Friedman, Simpson, and
  Smith]{FriedmanSimpsonSmith1983}
Harvey~M. Friedman, Stephen~G. Simpson, and Rick~L. Smith.
\newblock Countable algebra and set existence axioms.
\newblock \emph{Annals of Pure and Applied Logic}, 25\penalty0 (2):\penalty0
  141--181, 1983.
\newblock \doi{10.1016/0168-0072(83)90012-X}.

\bibitem[Fujiwara et~al.(2014)Fujiwara, Higuchi, and
  Kihara]{FujiwaraHiguchiKihara2014}
Makoto Fujiwara, Kojiro Higuchi, and Takayuki Kihara.
\newblock On the strength of marriage theorems and uniformity.
\newblock \emph{Mathematical Logic Quarterly}, 60\penalty0 (3):\penalty0
  136--153, 2014.
\newblock \doi{10.1002/malq.201300021}.

\bibitem[Gerhardy and Kohlenbach(2008)]{GerhardyKohlenbach2008TAMS}
Philipp Gerhardy and Ulrich Kohlenbach.
\newblock General logical metatheorems for functional analysis.
\newblock \emph{Transactions of the American Mathematical Society},
  360\penalty0 (5):\penalty0 2615--2660, 2008.
\newblock \doi{10.1090/S0002-9947-07-04429-7}.

\bibitem[Gherardi and Marcone(2009)]{GherardiMarcone2009}
Guido Gherardi and Alberto Marcone.
\newblock How incomputable is the separable {Hahn-Banach} theorem?
\newblock \emph{Notre Dame Journal of Formal Logic}, 50\penalty0 (4):\penalty0
  393--425, 2009.
\newblock \doi{10.1215/00294527-2009-018}.

\bibitem[Goh(2019)]{Goh2019KDT}
Jun~Le Goh.
\newblock Some computability-theoretic reductions between principles around
  {$\mathsf{ATR}_0$}, 2019.

\bibitem[G{\"o}{\"o}s et~al.(2019)G{\"o}{\"o}s, Kamath, Robere, and
  Sokolov]{GKRS19}
Mika G{\"o}{\"o}s, Pritish Kamath, Robert Robere, and Dmitry Sokolov.
\newblock Adventures in monotone complexity and {TFNP}.
\newblock In \emph{10th Innovations in Theoretical Computer Science Conference
  (ITCS 2019)}, volume 124 of \emph{Leibniz International Proceedings in
  Informatics (LIPIcs)}, pages 38:1--38:19, 2019.
\newblock \doi{10.4230/LIPIcs.ITCS.2019.38}.

\bibitem[G{\"o}{\"o}s et~al.(2022{\natexlab{a}})G{\"o}{\"o}s, Hollender, Jain,
  Maystre, Pires, Robere, and Tao]{GHJMPRT-CCC22}
Mika G{\"o}{\"o}s, Alexandros Hollender, Siddhartha Jain, Gilbert Maystre,
  William Pires, Robert Robere, and Ran Tao.
\newblock Further collapses in {TFNP}.
\newblock In \emph{37th Computational Complexity Conference (CCC 2022)}, volume
  234 of \emph{Leibniz International Proceedings in Informatics (LIPIcs)},
  pages 33:1--33:15, 2022{\natexlab{a}}.
\newblock \doi{10.4230/LIPIcs.CCC.2022.33}.

\bibitem[G{\"o}{\"o}s et~al.(2022{\natexlab{b}})G{\"o}{\"o}s, Hollender, Jain,
  Maystre, Pires, Robere, and Tao]{GHJMPRT22}
Mika G{\"o}{\"o}s, Alexandros Hollender, Siddhartha Jain, Gilbert Maystre,
  William Pires, Robert Robere, and Ran Tao.
\newblock Separations in proof complexity and {TFNP}.
\newblock In \emph{2022 IEEE 63rd Annual Symposium on Foundations of Computer
  Science (FOCS)}, pages 1150--1161, 2022{\natexlab{b}}.
\newblock \doi{10.1109/FOCS54457.2022.00111}.

\bibitem[Gra{\c{c}}a and Zhong(2021)]{GracaZhong2021HyperbolicEquilibria}
Daniel~S. Gra{\c{c}}a and Ning Zhong.
\newblock The set of hyperbolic equilibria and of invertible zeros on the unit
  ball is computable.
\newblock \emph{Theoretical Computer Science}, 895:\penalty0 48--54, 2021.
\newblock \doi{10.1016/j.tcs.2021.09.028}.

\bibitem[Grigoriev(2001)]{Gri01}
Dima Grigoriev.
\newblock Linear lower bound on degrees of {P}ositivstellensatz calculus proofs
  for the parity.
\newblock \emph{Theoretical Computer Science}, 259\penalty0 (1--2):\penalty0
  613--622, 2001.
\newblock \doi{10.1016/S0304-3975(00)00157-2}.

\bibitem[Grigoriev and Vorobjov(2001)]{GV01}
Dima Grigoriev and Nicolai Vorobjov.
\newblock Complexity of {N}ull- and {P}ositivstellensatz proofs.
\newblock \emph{Annals of Pure and Applied Logic}, 113\penalty0
  (1--3):\penalty0 153--160, 2001.
\newblock \doi{10.1016/S0168-0072(01)00055-0}.

\bibitem[Gupta et~al.(2021)Gupta, Balakrishnan, and
  Ramdas]{GuptaBalakrishnanRamdas2021}
Chirag Gupta, Sivaraman Balakrishnan, and Aaditya Ramdas.
\newblock Path length bounds for gradient descent and flow.
\newblock \emph{Journal of Machine Learning Research}, 22\penalty0
  (68):\penalty0 1--63, 2021.
\newblock URL \url{https://jmlr.org/papers/v22/19-979.html}.

\bibitem[Hardin and Velleman(2001)]{HardinVelleman2001MVT}
Christopher~S. Hardin and Daniel~J. Velleman.
\newblock The mean value theorem in second order arithmetic.
\newblock \emph{Journal of Symbolic Logic}, 66\penalty0 (3):\penalty0
  1353--1358, 2001.
\newblock \doi{10.2307/2695111}.

\bibitem[Hirschfeldt(2014)]{Hirschfeldt2014}
Denis~R. Hirschfeldt.
\newblock \emph{Slicing the Truth: On the Computable and Reverse Mathematics of
  Combinatorial Principles}, volume~28 of \emph{Lecture Notes Series, Institute
  for Mathematical Sciences, National University of Singapore}.
\newblock World Scientific, 2014.

\bibitem[Hirst(1987)]{Hirst1987}
Jeffry~L. Hirst.
\newblock \emph{Combinatorics in Subsystems of Second Order Arithmetic}.
\newblock PhD thesis, The Pennsylvania State University, 1987.

\bibitem[Hirst(1990)]{Hirst1990}
Jeffry~L. Hirst.
\newblock Marriage theorems and reverse mathematics.
\newblock In \emph{Logic and Computation (Pittsburgh, PA, 1987)}, volume 106 of
  \emph{Contemporary Mathematics}, pages 181--196. American Mathematical
  Society, Providence, RI, 1990.
\newblock \doi{10.1090/conm/106/1057822}.

\bibitem[Hirst and Mummert(2017)]{HirstMummert2017}
Jeffry~L. Hirst and Carl Mummert.
\newblock Reverse mathematics of matroids.
\newblock In Adam Day, Michael Fellows, Noam Greenberg, Bakhadyr Khoussainov,
  Alexander Melnikov, and Frances Rosamond, editors, \emph{Computability and
  Complexity: Essays Dedicated to Rodney G. Downey on the Occasion of His 60th
  Birthday}, volume 10010 of \emph{Lecture Notes in Computer Science}, pages
  143--159. Springer, 2017.
\newblock \doi{10.1007/978-3-319-50062-1_12}.

\bibitem[Hoffman(1952)]{Hoffman1952}
Alan~J. Hoffman.
\newblock On approximate solutions of systems of linear inequalities.
\newblock \emph{Journal of Research of the National Bureau of Standards},
  49\penalty0 (4):\penalty0 263--265, 1952.

\bibitem[Humphreys and Simpson(1999)]{HumphreysSimpson1999}
A.~James Humphreys and Stephen~G. Simpson.
\newblock Separation and weak {K}{\"o}nig's lemma.
\newblock \emph{Journal of Symbolic Logic}, 64\penalty0 (1):\penalty0 268--278,
  1999.
\newblock \doi{10.2307/2586763}.

\bibitem[Hundal(2004)]{Hundal2004}
Hein~S. Hundal.
\newblock An alternating projection that does not converge in norm.
\newblock \emph{Nonlinear Analysis: Theory, Methods \& Applications},
  57\penalty0 (1):\penalty0 35--61, 2004.
\newblock \doi{10.1016/j.na.2003.11.004}.

\bibitem[Ishihara(1990)]{Ishihara1990HahnBanach}
Hajime Ishihara.
\newblock An omniscience principle, the {K}{\"o}nig lemma and the {Hahn-Banach}
  theorem.
\newblock \emph{Zeitschrift f{\"u}r Mathematische Logik und Grundlagen der
  Mathematik (Mathematical Logic Quarterly)}, 36\penalty0 (3):\penalty0
  237--240, 1990.
\newblock \doi{10.1002/malq.19900360307}.

\bibitem[Johnson et~al.(1988)Johnson, Papadimitriou, and Yannakakis]{JPY88}
David~S. Johnson, Christos~H. Papadimitriou, and Mihalis Yannakakis.
\newblock How easy is local search?
\newblock \emph{Journal of Computer and System Sciences}, 37\penalty0
  (1):\penalty0 79--100, 1988.
\newblock \doi{10.1016/0022-0000(88)90046-3}.

\bibitem[Jo{\'o}(2021)]{Joo2021}
Attila Jo{\'o}.
\newblock Proof of {N}ash-{W}illiams' intersection conjecture for countable
  matroids.
\newblock \emph{Advances in Mathematics}, 380:\penalty0 107608, 2021.
\newblock \doi{10.1016/j.aim.2021.107608}.

\bibitem[Julian and Richman(1984)]{JulianRichman1984}
William Julian and Fred Richman.
\newblock A uniformly continuous function on [0,1] that is everywhere different
  from its infimum.
\newblock \emph{Pacific Journal of Mathematics}, 111\penalty0 (2):\penalty0
  333--340, 1984.
\newblock \doi{10.2140/pjm.1984.111.333}.

\bibitem[Kihara(2012)]{Kihara2012PlanarContinua}
Takayuki Kihara.
\newblock Incomputability of simply connected planar continua.
\newblock \emph{Computability}, 1\penalty0 (2):\penalty0 131--152, 2012.
\newblock \doi{10.3233/COM-12012}.

\bibitem[Kihara and Pauly(2019)]{KiharaPauly2019TAMC}
Takayuki Kihara and Arno Pauly.
\newblock Finite choice, convex choice and sorting.
\newblock In T.~V. Gopal and Junzo Watada, editors, \emph{Theory and
  Applications of Models of Computation (TAMC 2019)}, volume 11436 of
  \emph{Lecture Notes in Computer Science}, pages 378--393. Springer, 2019.
\newblock \doi{10.1007/978-3-030-14812-6_23}.

\bibitem[Kohlenbach(1993{\natexlab{a}})]{Kohlenbach1993Chebycheff}
Ulrich Kohlenbach.
\newblock Effective moduli from ineffective uniqueness proofs. {An} unwinding
  of de {La Vall{\'e}e Poussin's} proof for {Chebycheff} approximation.
\newblock \emph{Annals of Pure and Applied Logic}, 64\penalty0 (1):\penalty0
  27--94, 1993{\natexlab{a}}.
\newblock \doi{10.1016/0168-0072(93)90213-W}.

\bibitem[Kohlenbach(1993{\natexlab{b}})]{Kohlenbach1993NFAO}
Ulrich Kohlenbach.
\newblock New effective moduli of uniqueness and uniform a priori estimates for
  constants of strong unicity by logical analysis of known proofs in best
  approximation theory.
\newblock \emph{Numerical Functional Analysis and Optimization}, 14\penalty0
  (5-6):\penalty0 581--606, 1993{\natexlab{b}}.
\newblock \doi{10.1080/01630569308816541}.

\bibitem[Kohlenbach(2001)]{Kohlenbach2001NFAO}
Ulrich Kohlenbach.
\newblock A quantitative version of a theorem due to
  {B}orwein-{R}eich-{S}hafrir.
\newblock \emph{Numerical Functional Analysis and Optimization}, 22\penalty0
  (5-6):\penalty0 641--656, 2001.
\newblock \doi{10.1081/NFA-100105311}.

\bibitem[Kohlenbach(2003)]{Kohlenbach2003JMAA}
Ulrich Kohlenbach.
\newblock Uniform asymptotic regularity for {M}ann iterates.
\newblock \emph{Journal of Mathematical Analysis and Applications},
  279\penalty0 (2):\penalty0 531--544, 2003.
\newblock \doi{10.1016/S0022-247X(03)00028-3}.

\bibitem[Kohlenbach(2005)]{Kohlenbach2005TAMS}
Ulrich Kohlenbach.
\newblock Some logical metatheorems with applications in functional analysis.
\newblock \emph{Transactions of the American Mathematical Society},
  357\penalty0 (1):\penalty0 89--128, 2005.
\newblock \doi{10.1090/S0002-9947-04-03515-9}.

\bibitem[Kohlenbach(2008)]{Kohlenbach2008APT}
Ulrich Kohlenbach.
\newblock \emph{Applied Proof Theory: Proof Interpretations and their Use in
  Mathematics}.
\newblock Springer Monographs in Mathematics. Springer, Berlin, Heidelberg,
  2008.
\newblock ISBN 978-3-540-77532-4.
\newblock \doi{10.1007/978-3-540-77533-1}.

\bibitem[Kohlenbach(2011)]{Kohlenbach2011AdvMath}
Ulrich Kohlenbach.
\newblock On quantitative versions of theorems due to {F}.{E}. {B}rowder and
  {R}. {W}ittmann.
\newblock \emph{Advances in Mathematics}, 226\penalty0 (3):\penalty0
  2764--2795, 2011.
\newblock \doi{10.1016/j.aim.2010.10.002}.

\bibitem[Kohlenbach(2019{\natexlab{a}})]{Kohlenbach2019ICM}
Ulrich Kohlenbach.
\newblock Proof-theoretic methods in nonlinear analysis.
\newblock In \emph{Proceedings of the International Congress of Mathematicians
  (ICM 2018), Rio de Janeiro, Vol. 2}, pages 61--82. World Scientific,
  2019{\natexlab{a}}.
\newblock \doi{10.1142/9789813272880_0045}.

\bibitem[Kohlenbach(2019{\natexlab{b}})]{Kohlenbach2019Moduli}
Ulrich Kohlenbach.
\newblock On the reverse mathematics and {Weihrauch} complexity of moduli of
  regularity and uniqueness.
\newblock \emph{Computability}, 8\penalty0 (3--4):\penalty0 377--387,
  2019{\natexlab{b}}.
\newblock \doi{10.3233/COM-180097}.

\bibitem[Kohlenbach(2020)]{Kohlenbach2020JNCA}
Ulrich Kohlenbach.
\newblock Quantitative analysis of a {H}alpern-type proximal point algorithm
  for accretive operators in {B}anach spaces.
\newblock \emph{Journal of Nonlinear and Convex Analysis}, 21:\penalty0
  2125--2138, 2020.

\bibitem[Kohlenbach(2021)]{Kohlenbach2021JCA}
Ulrich Kohlenbach.
\newblock Quantitative results on the proximal point algorithm in uniformly
  convex {B}anach spaces.
\newblock \emph{Journal of Convex Analysis}, 28\penalty0 (1):\penalty0 11--18,
  2021.
\newblock \doi{10.68381/jca28002}.

\bibitem[Kohlenbach(2022)]{Kohlenbach2022OptimLett}
Ulrich Kohlenbach.
\newblock On the proximal point algorithm and its {H}alpern-type variant for
  generalized monotone operators in {H}ilbert space.
\newblock \emph{Optimization Letters}, 16\penalty0 (2):\penalty0 611--621,
  2022.
\newblock \doi{10.1007/s11590-021-01738-9}.

\bibitem[Kohlenbach(2023)]{Kohlenbach2023Kreisel}
Ulrich Kohlenbach.
\newblock Kreisel's ``shift of emphasis'' and contemporary proof mining.
\newblock \emph{Studies in Logic}, 16\penalty0 (3):\penalty0 1--35, 2023.

\bibitem[Kohlenbach(2026)]{Kohlenbach2026EPTCS}
Ulrich Kohlenbach.
\newblock On the computational content of moduli of regularity and their
  logical strength.
\newblock In \emph{Proceedings LTT 2026}, volume 441 of \emph{Electronic
  Proceedings in Theoretical Computer Science}, pages 185--196, 2026.
\newblock \doi{10.4204/EPTCS.441.11}.

\bibitem[Kohlenbach and Leu{\c{s}}tean(2012)]{KohlenbachLeustean2012AdvMath}
Ulrich Kohlenbach and Lauren{\c{t}}iu Leu{\c{s}}tean.
\newblock Effective metastability of {H}alpern iterates in {CAT}(0) spaces.
\newblock \emph{Advances in Mathematics}, 231\penalty0 (5):\penalty0
  2526--2556, 2012.
\newblock \doi{10.1016/j.aim.2012.06.028}.

\bibitem[Kohlenbach and Oliva(2003)]{KohlenbachOliva2003APAL}
Ulrich Kohlenbach and Paulo Oliva.
\newblock Proof mining in {$L_1$}-approximation.
\newblock \emph{Annals of Pure and Applied Logic}, 121\penalty0 (1):\penalty0
  1--38, 2003.
\newblock \doi{10.1016/S0168-0072(02)00081-7}.

\bibitem[Kohlenbach and Pinto(2022)]{KohlenbachPinto2022JMAA}
Ulrich Kohlenbach and Pedro Pinto.
\newblock Quantitative translations for viscosity approximation methods in
  hyperbolic spaces.
\newblock \emph{Journal of Mathematical Analysis and Applications},
  507\penalty0 (2):\penalty0 125823, 2022.
\newblock \doi{10.1016/j.jmaa.2021.125823}.

\bibitem[Kohlenbach and Pinto(2026)]{KohlenbachPinto2026JCA}
Ulrich Kohlenbach and Pedro Pinto.
\newblock Fej{\'e}r monotone sequences revisited.
\newblock \emph{Journal of Convex Analysis}, 33\penalty0 (1-2):\penalty0
  75--90, 2026.
\newblock \doi{10.68381/jca33005}.

\bibitem[Kohlenbach and Pischke(2023)]{KohlenbachPischke2023PTRSA}
Ulrich Kohlenbach and Nicholas Pischke.
\newblock Proof theory and non-smooth analysis.
\newblock \emph{Philosophical Transactions of the Royal Society A:
  Mathematical, Physical and Engineering Sciences}, 381\penalty0
  (2248):\penalty0 20220015, 2023.
\newblock \doi{10.1098/rsta.2022.0015}.

\bibitem[Kohlenbach and Safarik(2014)]{KohlenbachSafarik2014}
Ulrich Kohlenbach and Pavol Safarik.
\newblock Fluctuations, effective learnability and metastability in analysis.
\newblock \emph{Annals of Pure and Applied Logic}, 165\penalty0 (1):\penalty0
  266--304, 2014.
\newblock \doi{10.1016/j.apal.2013.07.014}.
\newblock URL
  \url{https://www2.mathematik.tu-darmstadt.de/~kohlenbach/mind_ps_revised.pdf}.

\bibitem[Kohlenbach et~al.(2018)Kohlenbach, Leu{\c{s}}tean, and
  Nicolae]{KohlenbachLeusteanNicolae2018}
Ulrich Kohlenbach, Lauren{\c{t}}iu Leu{\c{s}}tean, and Adriana Nicolae.
\newblock Quantitative results on {F}ej{\'e}r monotone sequences.
\newblock \emph{Communications in Contemporary Mathematics}, 20\penalty0
  (2):\penalty0 1750015, 2018.
\newblock \doi{10.1142/S0219199717500158}.

\bibitem[Kohlenbach et~al.(2019)Kohlenbach, L{\'o}pez-Acedo, and
  Nicolae]{KohlenbachLopezAcedoNicolae2019}
Ulrich Kohlenbach, Genaro L{\'o}pez-Acedo, and Adriana Nicolae.
\newblock Moduli of regularity and rates of convergence for {Fej{\'e}r}
  monotone sequences.
\newblock \emph{Israel Journal of Mathematics}, 232\penalty0 (1):\penalty0
  261--297, 2019.
\newblock \doi{10.1007/s11856-019-1870-x}.

\bibitem[Ko{\l}odziejczyk and Thapen(2024)]{KT24dominance}
Leszek~Aleksander Ko{\l}odziejczyk and Neil Thapen.
\newblock The strength of the dominance rule, 2024.

\bibitem[Ko{\l}odziejczyk et~al.(2011)Ko{\l}odziejczyk, Nguyen, and
  Thapen]{KNT11}
Leszek~Aleksander Ko{\l}odziejczyk, Phuong Nguyen, and Neil Thapen.
\newblock The provably total {NP} search problems of weak second order bounded
  arithmetic.
\newblock \emph{Annals of Pure and Applied Logic}, 162\penalty0 (6):\penalty0
  419--446, 2011.
\newblock \doi{10.1016/j.apal.2010.12.002}.

\bibitem[Kontogiannis et~al.(2026)Kontogiannis, Panageas, and Pollatos]{KPP26}
Andreas Kontogiannis, Ioannis Panageas, and Vasilis Pollatos.
\newblock The computational complexity of avoiding strict saddle points in
  constrained optimization, 2026.

\bibitem[Kurdyka(1998)]{Kurdyka1998}
Krzysztof Kurdyka.
\newblock On gradients of functions definable in o-minimal structures.
\newblock \emph{Annales de l'Institut Fourier}, 48\penalty0 (3):\penalty0
  769--783, 1998.

\bibitem[Lasserre(2001)]{Las01}
Jean~B. Lasserre.
\newblock Global optimization with polynomials and the problem of moments.
\newblock \emph{SIAM Journal on Optimization}, 11\penalty0 (3):\penalty0
  796--817, 2001.
\newblock \doi{10.1137/S1052623400366802}.

\bibitem[Le and Cook(2012)]{LC12}
Dai Tri~Man Le and Stephen~A. Cook.
\newblock Formalizing randomized matching algorithms.
\newblock \emph{Logical Methods in Computer Science}, 8\penalty0 (3), 2012.
\newblock \doi{10.2168/LMCS-8(3:5)2012}.

\bibitem[Le~Roux and Pauly(2015)]{LeRouxPauly2015LMCS}
St{\'e}phane Le~Roux and Arno Pauly.
\newblock Finite choice, convex choice and finding roots.
\newblock \emph{Logical Methods in Computer Science}, 11\penalty0 (4):\penalty0
  Paper 6, 2015.
\newblock \doi{10.2168/LMCS-11(4:6)2015}.

\bibitem[Le~Roux and Ziegler(2008)]{LeRouxZiegler2008}
St{\'e}phane Le~Roux and Martin Ziegler.
\newblock Singular coverings and non-uniform notions of closed set
  computability.
\newblock \emph{Mathematical Logic Quarterly}, 54\penalty0 (5):\penalty0
  545--560, 2008.
\newblock \doi{10.1002/malq.200610058}.

\bibitem[Lee et~al.(2023)Lee, Boche, and Kutyniok]{LeeBocheKutyniok2023}
Yunseok Lee, Holger Boche, and Gitta Kutyniok.
\newblock Computability of optimizers, 2023.

\bibitem[Lemke and Howson(1964)]{LemkeHowson1964}
Carlton~E. Lemke and Joseph~T. Howson, Jr.
\newblock Equilibrium points of bimatrix games.
\newblock \emph{Journal of the Society for Industrial and Applied Mathematics},
  12\penalty0 (2):\penalty0 413--423, 1964.

\bibitem[Leu{\c{s}}tean(2007)]{Leustean2007JUCS}
Lauren{\c{t}}iu Leu{\c{s}}tean.
\newblock Rates of asymptotic regularity for {H}alpern iterations of
  nonexpansive mappings.
\newblock \emph{Journal of Universal Computer Science}, 13\penalty0
  (11):\penalty0 1680--1691, 2007.
\newblock \doi{10.3217/jucs-013-11-1680}.

\bibitem[Leu{\c{s}}tean and Pinto(2021)]{LeusteanPinto2021COAP}
Lauren{\c{t}}iu Leu{\c{s}}tean and Pedro Pinto.
\newblock Quantitative results on a {H}alpern-type proximal point algorithm.
\newblock \emph{Computational Optimization and Applications}, 79\penalty0
  (1):\penalty0 101--125, 2021.
\newblock \doi{10.1007/s10589-021-00263-w}.

\bibitem[Leu{\c{s}}tean et~al.(2018)Leu{\c{s}}tean, Nicolae, and
  Sipo{\c{s}}]{LeusteanNicolaeSipos2018JOGO}
Lauren{\c{t}}iu Leu{\c{s}}tean, Adriana Nicolae, and Andrei Sipo{\c{s}}.
\newblock An abstract proximal point algorithm.
\newblock \emph{Journal of Global Optimization}, 72\penalty0 (3):\penalty0
  553--577, 2018.
\newblock \doi{10.1007/s10898-018-0655-9}.

\bibitem[Lieder(2021)]{Lieder2021}
Felix Lieder.
\newblock On the convergence rate of the {H}alpern-iteration.
\newblock \emph{Optimization Letters}, 15\penalty0 (2):\penalty0 405--418,
  2021.
\newblock \doi{10.1007/s11590-020-01617-9}.

\bibitem[Lombardi et~al.(2020)Lombardi, Perrucci, and Roy]{LPR20}
Henri Lombardi, Daniel Perrucci, and Marie-Fran{\c{c}}oise Roy.
\newblock An elementary recursive bound for effective {P}ositivstellensatz and
  {H}ilbert's 17th problem.
\newblock \emph{Memoirs of the American Mathematical Society}, 263\penalty0
  (1277), 2020.
\newblock \doi{10.1090/memo/1277}.

\bibitem[Nemirovsky and Yudin(1983)]{NemirovskyYudin1983}
Arkadi~S. Nemirovsky and David~B. Yudin.
\newblock \emph{Problem Complexity and Method Efficiency in Optimization}.
\newblock Wiley-Interscience Series in Discrete Mathematics. Wiley, Chichester,
  New York, 1983.
\newblock ISBN 0471103454.

\bibitem[Neri and Pischke(2025)]{NeriPischke2025FMS}
Morenikeji Neri and Nicholas Pischke.
\newblock Proof mining and probability theory.
\newblock \emph{Forum of Mathematics, Sigma}, 13:\penalty0 e187, 2025.
\newblock \doi{10.1017/fms.2025.10138}.

\bibitem[Neri and Powell(2025)]{NeriPowell2025TAMSB}
Morenikeji Neri and Thomas Powell.
\newblock On quantitative convergence for stochastic processes: Crossings,
  fluctuations and martingales.
\newblock \emph{Transactions of the American Mathematical Society, Series B},
  12:\penalty0 974--1019, 2025.
\newblock \doi{10.1090/btran/229}.

\bibitem[Neri and Powell(2026)]{NeriPowell2026AAP}
Morenikeji Neri and Thomas Powell.
\newblock A quantitative {R}obbins-{S}iegmund theorem.
\newblock \emph{The Annals of Applied Probability}, 36\penalty0 (1):\penalty0
  636--651, 2026.
\newblock \doi{10.1214/25-AAP2242}.

\bibitem[Neri et~al.(2025)Neri, Pischke, and
  Powell]{NeriPischkePowell2025abstract}
Morenikeji Neri, Nicholas Pischke, and Thomas Powell.
\newblock An abstract effective convergence theorem for stochastic processes,
  with applications to stochastic approximation, 2025.

\bibitem[Neri et~al.(2026)Neri, Pischke, and
  Powell]{NeriPischkePowell2026fluct}
Morenikeji Neri, Nicholas Pischke, and Thomas Powell.
\newblock Generalized fluctuation bounds for stochastic algorithms in the
  presence of compactness, 2026.

\bibitem[Nesterov(2004)]{Nesterov2004}
Yurii Nesterov.
\newblock \emph{Introductory Lectures on Convex Optimization: A Basic Course}.
\newblock Kluwer Academic Publishers, 2004.

\bibitem[Neumann(2015)]{Neumann2015LMCS}
Eike Neumann.
\newblock Computational problems in metric fixed point theory and their
  {W}eihrauch degrees.
\newblock \emph{Logical Methods in Computer Science}, 11\penalty0 (4):\penalty0
  Paper 20, 2015.
\newblock \doi{10.2168/LMCS-11(4:20)2015}.

\bibitem[Nguyen(2008)]{Ngu08}
Phuong~The Nguyen.
\newblock \emph{Bounded Reverse Mathematics}.
\newblock PhD thesis, University of Toronto, Graduate Department of Computer
  Science, 2008.
\newblock URL
  \url{https://eccc.weizmann.ac.il/static/books/Bounded_Reverse_Mathematics}.

\bibitem[O'Donnell(2017)]{ODo17}
Ryan O'Donnell.
\newblock {SOS} is not obviously automatizable, even approximately.
\newblock In \emph{8th Innovations in Theoretical Computer Science Conference
  (ITCS 2017)}, volume~67 of \emph{Leibniz International Proceedings in
  Informatics (LIPIcs)}, pages 59:1--59:10, 2017.
\newblock \doi{10.4230/LIPIcs.ITCS.2017.59}.

\bibitem[Papadimitriou(1994)]{Pap94}
Christos~H. Papadimitriou.
\newblock On the complexity of the parity argument and other inefficient proofs
  of existence.
\newblock \emph{Journal of Computer and System Sciences}, 48\penalty0
  (3):\penalty0 498--532, 1994.
\newblock \doi{10.1016/S0022-0000(05)80063-7}.

\bibitem[Parrilo(2003)]{Par03}
Pablo~A. Parrilo.
\newblock Semidefinite programming relaxations for semialgebraic problems.
\newblock \emph{Mathematical Programming}, 96\penalty0 (2):\penalty0 293--320,
  2003.
\newblock \doi{10.1007/s10107-003-0387-5}.

\bibitem[Pauly(2010)]{Pauly2010Nash}
Arno Pauly.
\newblock How incomputable is finding {Nash} equilibria?
\newblock \emph{Journal of Universal Computer Science}, 16\penalty0
  (18):\penalty0 2686--2710, 2010.
\newblock \doi{10.3217/jucs-016-18-2686}.

\bibitem[Peng et~al.(2023)Peng, Peng, and Yamazaki]{PengPengYamazaki2023}
NingNing Peng, Weiguang Peng, and Takeshi Yamazaki.
\newblock Mixed {N}ash equilibria for continuous games and reverse mathematics.
\newblock \emph{Quaestiones Mathematicae}, 46\penalty0 (4):\penalty0 621--632,
  2023.
\newblock \doi{10.2989/16073606.2022.2035448}.

\bibitem[Peng and Yamazaki(2017)]{PengYamazaki2017}
Weiguang Peng and Takeshi Yamazaki.
\newblock Two kinds of fixed point theorems and reverse mathematics.
\newblock \emph{Mathematical Logic Quarterly}, 63\penalty0 (5):\penalty0
  454--461, 2017.
\newblock \doi{10.1002/malq.201600096}.

\bibitem[Pischke(2024)]{Pischke2024JML}
Nicholas Pischke.
\newblock Logical metatheorems for accretive and (generalized) monotone
  set-valued operators.
\newblock \emph{Journal of Mathematical Logic}, 24\penalty0 (2):\penalty0
  2350008, 2024.
\newblock \doi{10.1142/S0219061323500083}.

\bibitem[Pischke(2025)]{Pischke2025Optim}
Nicholas Pischke.
\newblock Generalized {F}ej{\'e}r monotone sequences and their finitary
  content.
\newblock \emph{Optimization}, 74\penalty0 (14):\penalty0 3771--3838, 2025.
\newblock \doi{10.1080/02331934.2024.2390114}.

\bibitem[Pischke and Kohlenbach(2022)]{PischkeKohlenbach2022NumAlg}
Nicholas Pischke and Ulrich Kohlenbach.
\newblock Quantitative analysis of a subgradient-type method for equilibrium
  problems.
\newblock \emph{Numerical Algorithms}, 90\penalty0 (1):\penalty0 197--219,
  2022.
\newblock \doi{10.1007/s11075-021-01184-9}.

\bibitem[Pischke and Powell(2026)]{PischkePowell2026JOTA}
Nicholas Pischke and Thomas Powell.
\newblock Asymptotic regularity of a generalised stochastic {H}alpern scheme.
\newblock \emph{Journal of Optimization Theory and Applications}, 210\penalty0
  (1):\penalty0 3, 2026.
\newblock \doi{10.1007/s10957-026-03032-z}.

\bibitem[Pudl{\'a}k(1997)]{Pud97}
Pavel Pudl{\'a}k.
\newblock Lower bounds for resolution and cutting plane proofs and monotone
  computations.
\newblock \emph{The Journal of Symbolic Logic}, 62\penalty0 (3):\penalty0
  981--998, 1997.
\newblock \doi{10.2307/2275583}.

\bibitem[Raghavendra and Weitz(2017)]{RW17}
Prasad Raghavendra and Benjamin Weitz.
\newblock On the bit complexity of sum-of-squares proofs.
\newblock In \emph{44th International Colloquium on Automata, Languages, and
  Programming (ICALP 2017)}, volume~80 of \emph{Leibniz International
  Proceedings in Informatics (LIPIcs)}, pages 80:1--80:13, 2017.
\newblock \doi{10.4230/LIPIcs.ICALP.2017.80}.

\bibitem[Rockafellar(1970)]{Rockafellar1970}
R.~Tyrrell Rockafellar.
\newblock \emph{Convex Analysis}.
\newblock Princeton University Press, 1970.

\bibitem[Sabach and Shtern(2017)]{SabachShtern2017}
Shoham Sabach and Shimrit Shtern.
\newblock A first order method for solving convex bilevel optimization
  problems.
\newblock \emph{SIAM Journal on Optimization}, 27\penalty0 (2):\penalty0
  640--660, 2017.
\newblock \doi{10.1137/16M105592X}.

\bibitem[Schoenebeck(2008)]{Sch08}
Grant Schoenebeck.
\newblock Linear level {L}asserre lower bounds for certain $k$-{CSP}s.
\newblock In \emph{2008 49th Annual IEEE Symposium on Foundations of Computer
  Science (FOCS)}, pages 593--602, 2008.
\newblock \doi{10.1109/FOCS.2008.74}.

\bibitem[Shafer(2012)]{Shafer2012}
Paul Shafer.
\newblock Menger's theorem in {$\Pi^1_1\text{-}\mathsf{CA}_0$}.
\newblock \emph{Archive for Mathematical Logic}, 51\penalty0 (3--4):\penalty0
  407--423, 2012.
\newblock \doi{10.1007/s00153-012-0269-8}.

\bibitem[Shioji and Tanaka(1990)]{ShiojiTanaka1990}
Naoki Shioji and Kazuyuki Tanaka.
\newblock Fixed point theory in weak second-order arithmetic.
\newblock \emph{Annals of Pure and Applied Logic}, 47\penalty0 (2):\penalty0
  167--188, 1990.
\newblock \doi{10.1016/0168-0072(90)90068-D}.

\bibitem[Simpson(1984)]{Simpson1984}
Stephen~G. Simpson.
\newblock Which set existence axioms are needed to prove the {Cauchy/Peano}
  theorem for ordinary differential equations?
\newblock \emph{Journal of Symbolic Logic}, 49\penalty0 (3):\penalty0 783--802,
  1984.
\newblock \doi{10.2307/2274131}.

\bibitem[Simpson(1994)]{Simpson1994}
Stephen~G. Simpson.
\newblock On the strength of {K}{\"o}nig's duality theorem for countable
  bipartite graphs.
\newblock \emph{Journal of Symbolic Logic}, 59\penalty0 (1):\penalty0 113--123,
  1994.
\newblock \doi{10.2307/2275254}.

\bibitem[Simpson(2009)]{Simpson2009SOSOA}
Stephen~G. Simpson.
\newblock \emph{Subsystems of Second Order Arithmetic}.
\newblock Perspectives in Logic. Cambridge University Press / Association for
  Symbolic Logic, 2 edition, 2009.
\newblock ISBN 978-0-521-88439-6.
\newblock \doi{10.1017/CBO9780511581007}.

\bibitem[Sipo{\c{s}}(2022)]{Sipos2022OptimLett}
Andrei Sipo{\c{s}}.
\newblock Quantitative inconsistent feasibility for averaged mappings.
\newblock \emph{Optimization Letters}, 16\penalty0 (6):\penalty0 1915--1925,
  2022.
\newblock \doi{10.1007/s11590-021-01812-2}.

\bibitem[Soltys and Cook(2004)]{SoltysCook2004}
Michael Soltys and Stephen Cook.
\newblock The proof complexity of linear algebra.
\newblock \emph{Annals of Pure and Applied Logic}, 130\penalty0
  (1--3):\penalty0 277--323, 2004.
\newblock \doi{10.1016/j.apal.2003.10.018}.

\bibitem[Specker(1949)]{Specker1949}
Ernst Specker.
\newblock Nicht konstruktiv beweisbare {S}{\"a}tze der {A}nalysis.
\newblock \emph{The Journal of Symbolic Logic}, 14\penalty0 (3):\penalty0
  145--158, 1949.
\newblock \doi{10.2307/2267043}.

\bibitem[Specker(1959)]{Specker1959}
Ernst Specker.
\newblock Der {S}atz vom {M}aximum in der rekursiven {A}nalysis.
\newblock In Arend Heyting, editor, \emph{Constructivity in Mathematics (Proc.
  Colloq. Amsterdam 1957)}, Studies in Logic and the Foundations of
  Mathematics, pages 254--265. North-Holland, Amsterdam, 1959.

\bibitem[Stepanov and Teplitskaya(2017)]{StepanovTeplitskaya2017}
Eugene Stepanov and Yana Teplitskaya.
\newblock Self-contracted curves have finite length.
\newblock \emph{Journal of the London Mathematical Society}, 96\penalty0
  (2):\penalty0 455--481, 2017.
\newblock \doi{10.1112/jlms.12068}.

\bibitem[Tao(2008)]{Tao2008ETDS}
Terence Tao.
\newblock Norm convergence of multiple ergodic averages for commuting
  transformations.
\newblock \emph{Ergodic Theory and Dynamical Systems}, 28\penalty0
  (2):\penalty0 657--688, 2008.
\newblock \doi{10.1017/S0143385708000011}.

\bibitem[Tarski(1951)]{Tarski1951}
Alfred Tarski.
\newblock \emph{A Decision Method for Elementary Algebra and Geometry}.
\newblock University of California Press, 2 edition, 1951.

\bibitem[Taylor et~al.(2017)Taylor, Hendrickx, and
  Glineur]{TaylorHendrickxGlineur2017}
Adrien~B. Taylor, Julien~M. Hendrickx, and Fran{\c{c}}ois Glineur.
\newblock Smooth strongly convex interpolation and exact worst-case performance
  of first-order methods.
\newblock \emph{Mathematical Programming}, 161\penalty0 (1-2):\penalty0
  307--345, 2017.
\newblock \doi{10.1007/s10107-016-1009-3}.

\bibitem[Towsner(2013)]{Towsner2013}
Henry Towsner.
\newblock Partial impredicativity in reverse mathematics.
\newblock \emph{Journal of Symbolic Logic}, 78\penalty0 (2):\penalty0 459--488,
  2013.
\newblock \doi{10.2178/jsl.7802070}.

\bibitem[Tzameret and Cook(2021)]{TC21}
Iddo Tzameret and Stephen~A. Cook.
\newblock Uniform, integral, and feasible proofs for the determinant
  identities.
\newblock \emph{Journal of the ACM}, 68\penalty0 (2):\penalty0 1--80, 2021.
\newblock \doi{10.1145/3431922}.

\bibitem[Weihrauch(2000)]{Weihrauch2000}
Klaus Weihrauch.
\newblock \emph{Computable Analysis: An Introduction}.
\newblock Texts in Theoretical Computer Science. An EATCS Series. Springer,
  Berlin, 2000.
\newblock \doi{10.1007/978-3-642-56999-9}.

\bibitem[Wittmann(1992)]{Wittmann1992}
Rainer Wittmann.
\newblock Approximation of fixed points of nonexpansive mappings.
\newblock \emph{Archiv der Mathematik}, 58\penalty0 (5):\penalty0 486--491,
  1992.

\bibitem[Zheng et~al.(2005)Zheng, Rettinger, and
  Barmpalias]{ZhengRettingerBarmpalias2005hMonotonically}
Xizhong Zheng, Robert Rettinger, and George Barmpalias.
\newblock h-monotonically computable real numbers.
\newblock \emph{Mathematical Logic Quarterly}, 51\penalty0 (2):\penalty0
  157--170, 2005.
\newblock \doi{10.1002/malq.200410016}.

\end{thebibliography}
